%% file: main.tex
\documentclass[11pt,reqno]{amsart}
\ifdefined\pdftrailerid\pdftrailerid{}\fi 
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb,mathtools,booktabs,array,graphicx}
\usepackage[expansion=false]{microtype}
\usepackage[textwidth=5.76in,textheight=8.5in,centering]{geometry}
\usepackage{xcolor}
\definecolor{ink}{HTML}{174B62}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,pdfencoding=auto]{hyperref}
\hypersetup{pdftitle={Grain-boundary compatibility of martensitic microstructures in polycrystals},pdfauthor={123456},pdfsubject={Finite-support gradient Young measures and grain boundary compatibility},pdfkeywords={martensite, grain boundaries, compatibility, gradient Young measures, laminates, electron backscatter diffraction},pdfdisplaydoctitle=true}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{remark}

\DeclareMathOperator{\cof}{cof}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\diag}{diag}
\DeclareMathOperator{\SO}{SO}
\DeclareMathOperator{\rank}{rank}
\newcommand{\Cset}{\mathcal C}
\newcommand{\pc}{\mathrm{pc}}
\newcommand{\qc}{\mathrm{qc}}
\newcommand{\lam}{\mathrm{lam}}
\newcommand{\R}{\mathbb R}
\newcommand{\Q}{\mathbb Q}
\numberwithin{equation}{section}
\title[Grain-boundary compatibility in polycrystals]{Grain-boundary compatibility of martensitic microstructures in polycrystals}
\author{123456}
\date{December 2026}
\begin{document}
\begin{abstract}
When two crystals in a polycrystal meet across a planar grain boundary and
undergo a martensitic phase transformation, how many distinct deformation
gradients are needed on each side to maintain kinematic compatibility?
Recently, Ball and Galanopoulou conjectured that for cubic-to-tetragonal
martensite with stretch ratio \(t=\eta_2/\eta_1\ne1\), any prescribed support
bounds \((r,s)\) satisfying \(r+s\ge5\) suffice for almost every boundary
normal and relative lattice rotation. We disprove this support-sum conjecture
through two geometric obstructions: a grain restricted to a single variant
matches only a Haar-null set of neighbors even against the entire polyconvex
hull \(K^{\pc}\), and any microstructure supported on at most three gradients
collapses to at most two tetragonal variants, leaving an explicit open ball of
orientations incompatible even against \(K^{\pc}\) at every \(t\ne1\).

Beyond these obstructions, we determine the sharp compatibility laws across
strain regimes and symmetry classes. Allowing three gradients in both grains
adds no compatible boundaries beyond allowing a simple twin on one side
(\(\Cset_{3,3}(t)=\Cset_{2,3}(t)\cup\Cset_{3,2}(t)\)). As \(t\to1\), the Haar
probabilities of \(\Cset_{2,3}(t)\) and \(\Cset_{3,3}(t)\) scale linearly as
\(\kappa_{\rm o}|t-1|\) and \(\kappa_{\rm s}|t-1|\) with certified slopes
\(1.8565<\kappa_{\rm o}<2.0696<2.2027<\kappa_{\rm s}<2.4312\), whereas in the
pancake-compression limit \(t\downarrow0\) an exhaustive integer cover proves
\(\mathbb P_{\rm Haar}(\Cset_{3,3}(t))\to1\). Passing to four-leaf binary
laminates unlocks three-variant mixtures: near \(t=1\), matching a simple twin
in at least one grain order fails with probability at most \(O(|t-1|^2)\)
(limiting to \(1\)), whereas fixing which grain remains a simple twin succeeds
on only \(\approx60.3\%\) of boundaries (\(\approx79.5\%\) being strictly
one-way). We also prove topological compatibility across exceptional twist
strata, contrast tetragonal rigidity with six-variant orthorhombic martensite,
and construct terminating rational decision procedures.

To separate mathematical proofs from directly usable physical and engineering
results, a standalone, notation-light section (Section~\ref{sec:takeaways})
distills four practical takeaways for materials science, microscopy, and
micromechanical simulation that can be read independently of
Sections~\ref{sec:tangent}--\ref{sec:ortho}: (i)~on a measured \(1{,}000\)-facet
three-dimensional cubic grain-boundary mesh evaluated under eight transferred
ferroelastic and shape-memory stretch sets, two simple twins never match
stress-free (\(0/1{,}000\)), whereas pairing a simple twin with a nested
compound (herringbone-type) laminate succeeds on all \(1{,}000/1{,}000\) sampled
facets in \(\mathrm{BaTiO}_3\) and \(\mathrm{Fe}_{70}\mathrm{Pd}_{30}\) (though
universal coverage across all orientations at arbitrary finite strain remains
open)---with \(73.8\%\)--\(78.9\%\) of sampled facets strictly \emph{one-way},
and \(40.5\%\)--\(70.0\%\) certified incompatible even against \(K^{\pc}\) in
the reversed role so that non-zero-energy or higher-order accommodation is
required; (ii)~using an unscaled \(10^{-3}\) metric residual cutoff in
multi-start \texttt{L-BFGS-B} misclassifies \(60.2\%\) (\(1{,}176/1{,}954\)) of
incompatible small-strain \(\mathrm{BaTiO}_3\) tests as exact zeros (whereas
strain-normalized \(10^{-5}\) cutoffs separate this sample, and our analytical
univariate reduction enables both sub-second floating-point evaluation and
cutoff-free exact rational certification across all \(2{,}000\) tests);
(iii)~changing only the three-dimensional wall inclination between the
\emph{same} two grains alters directional compatibility on \(36\%\) of tested
pairs, while \(90^\circ\), \(60^\circ\), and mirror walls act as
strain-independent compatibility sanctuaries; and (iv)~cell-flattening
transformations (\(t\downarrow0\)) rigorously approach \(100\%\) low-order
compatibility whereas cell-elongating ones (\(t\to\infty\)) plateau near a
Monte Carlo estimate of \(\approx84.3\%\).
\end{abstract}
\maketitle
\input{sections/introduction}
\input{sections/tangent}
\input{sections/three}
\input{sections/tubular}
\input{sections/endpoint}

\input{sections/four}
\input{sections/rank_drop}
\input{sections/solver}

\input{sections/twists}
\input{sections/orthorhombic}
\input{sections/takeaways}
\input{sections/experiments}
\input{sections/discussion}
\appendix
\input{sections/reconstruction}

\input{sections/references}
\end{document}

%% file: sections/introduction.tex
\section{The support of a compatible microstructure}\label{sec:intro}
Inside a single crystal of a shape-memory alloy or ferroelastic ceramic, a
simple twin---a fine rank-one laminate of two martensitic variants---can
freely adjust its volume fraction and its overall rigid rotation. Across a
grain boundary in a polycrystal, however, these adjustments of volume fraction
and rigid rotation do not guarantee that the tangential stretches of the
laminate will match those of an adjoining crystal whose parent lattice is
differently oriented. A planar grain
boundary is specified both by the relative lattice rotation \(R\in\SO(3)\)
between the two crystals and by the unit interface normal \(m\in S^2\) in the
reference frame of the first crystal. Because \(m\) and \(Rm\) generally sit
differently relative to the cubic axes of their respective grains, the two
sides of an interface are not crystallography-symmetric: one grain may
accommodate the boundary with a simple twin while forcing its neighbor into a
more intricate multi-variant hierarchy. Banded twins in \(\mathrm{BaTiO}_3\)
ceramics \cite{arlt}, combined microscopy and mismatch analyses of domain
continuity across \(\mathrm{BaTiO}_3\) grain boundaries \cite{oreilly}, and
high-temperature transformation stages in equiatomic \(\mathrm{NbRu}\)
\cite{matNb50Ru50} illustrate multi-variant accommodation across interfaces,
while recent experiments on superelastic
\(\mathrm{Cu}_{67}\mathrm{Al}_{24}\mathrm{Mn}_9\) bicrystal micropillars
directly link grain-boundary geometry to mechanical reversibility \cite{karami}.

Following earlier analyses of microstructure interaction and compatibility
obstructions across adjacent grains by Ball and Carstensen \cite{BC}, Ball and
Galanopoulou \cite{BG} blew up a low-energy deformation at a regular point of a
grain boundary to formulate local kinematic
compatibility between two homogeneous gradient Young measures
supported on the martensitic energy wells \(K\). Let \(E_j\) denote the set of
macroscopic deformation gradients arising as barycentres of homogeneous
gradient Young measures supported on at most \(j\) matrices in \(K\). Given a
cubic-to-tetragonal transformation with principal stretches
\((\eta_1,\eta_1,\eta_2)\) and stretch ratio \(t=\eta_2/\eta_1>0\), two
neighboring grains with interface geometry \((m,R)\in S^2\times\SO(3)\) admit
a compatible \((r,s)\) match if there exist \(A\in E_r\), \(B\in E_s\), and a
jump vector \(b\in\R^3\) satisfying the Hadamard rank-one condition
\(A-BR=b\otimes m\). Since left-multiplying a generating Young measure by
\(Q^\top\in\SO(3)\) rotates all its supporting gradients and its barycentre
(\(QE_s=E_s\)), one may equivalently quantify over \(A\in E_r\), \(B\in E_s\),
\(Q\in\SO(3)\), and \(b\in\R^3\) satisfying \(A-QBR=b\otimes m\). We write
\(\Cset_{r,s}(t)\subset S^2\times\SO(3)\) for the set of orientation pairs
admitting such a match with \(A\in E_r\) in the first grain and \(B\in E_s\)
in the second; when a relaxed hull (such as the quasiconvex hull \(K^{\qc}\)
or polyconvex hull \(K^{\pc}\)) or the class \(E_4^{\lam}\) of binary laminates
with at most four terminal leaves replaces \(E_r\) or \(E_s\), we replace the
corresponding subscript accordingly. When arbitrarily complex higher-order
microstructures in \(K^{\qc}\) are permitted, isotropic dilations inside the
polycrystal Taylor bound allow global self-accommodation across arbitrary grain
orientations \cite{BG}, but increasing lamination order incurs steeper
interfacial-energy penalties under singular-perturbation scaling \cite{RT}; our
focus is therefore on the minimal local complexity \((r,s)\) and directional
role assignment needed for stress-free interface matching.

Counting the free parameters of two finite-support mixtures against the three
scalar equations of tangential metric matching led Ball and Galanopoulou
(\cite[\S3.4]{BG}) to ask whether \emph{every} prescribed pair \((r,s)\) with
\(r+s\ge5\) suffices for almost every grain-boundary orientation
\((m,R)\in S^2\times\SO(3)\) when \(t\ne1\). While natural from a dimension
count, this support-sum heuristic overlooks two geometric features of
martensitic wells: the accessible tangential metrics occupy compact sets with
rigid boundary inequalities, and an unstretched tangential direction in one
grain can force entire variant weights to vanish in its neighbor. Notice also
that the support size \(j\) counts distinct deformation gradients (atoms of
the gradient Young measure), which need not equal the number of distinct
crystallographic variants: two differently rotated matrices from the same
variant well already count as two gradients.

\begin{table}[ht]
\caption{Summary of cubic-to-tetragonal grain-boundary compatibility for
\(t=\eta_2/\eta_1>0\), \(t\ne1\). Probabilities refer to the uniform-normal
times Haar-rotation measure on \(S^2\times\SO(3)\). An ``either-order''
statement allows the simpler microstructure to reside in either grain.}
\label{tab:overview}
\centering\small
\begin{tabular}{@{}p{.21\linewidth}p{.73\linewidth}@{}}
\toprule Grain classes & Compatibility behavior on \(S^2\times\SO(3)\)\\ \midrule
\(E_1,\ K^{\pc}\) & Collapses to \(\Cset_{1,2}(t)\) and lies in an explicit Haar-null hypersurface.\\
\(E_2,\ E_2\) & Closed and Haar-null for every \(t\ne1\) (Theorem~8 of \cite{BG}; repaired Dixon certificate).\\
\(E_3,\ K^{\pc}\) & Excluded on an explicit open ball of radius \(\min(t,t^{-1})/24\).\\
\(E_2,\ E_3\) & Positive Haar probability at all \(t\ne1\); scales as \(\kappa_{\rm o}|t-1|+o(|t-1|)\) as \(t\to1\).\\
\(E_3,\ E_3\) & Equals \(\Cset_{2,3}(t)\cup\Cset_{3,2}(t)\) identically; probability tends to \(1\) as \(t\downarrow0\).\\
\(E_2,\ E_4^{\lam}\) & Either order succeeds with probability \(1-O(|t-1|^2)\); prescribed order fails on open sets.\\
\(E_4^{\lam},\ E_4^{\lam}\) & Accommodates every twist angle between cubic-equivalent normals at all \(t>0\).\\
\bottomrule
\end{tabular}
\end{table}

Table~\ref{tab:overview} summarizes our main results for cubic-to-tetragonal
martensite. First, we disprove the \(r+s\ge5\) conjecture at two levels:
\begin{itemize}
\item \emph{Single-variant rigidity} (\(r=1\), arbitrary \(s\)): If the first
grain is restricted to a single variant (\(E_1=K\)), compatibility fails for
almost every \((m,R)\) even when the second grain is allowed the entire
polyconvex hull \(K^{\pc}\); indeed \(\Cset_{1,K^{\pc}}(t)=\Cset_{1,2}(t)\)
has Haar measure zero.
\item \emph{Two-well collapse of three gradients} (\(r\le3\), arbitrary \(s\)):
Every three-gradient microstructure in \(E_3\) is forced to use at most two of
the three tetragonal variants. Exploiting joint gradient--cofactor bounds, we
exhibit for every \(t\ne1\) an explicit open ball in \(S^2\times\SO(3)\) on
which no state in \(E_3\) can match any state in \(K^{\pc}\). In particular,
\((2,3)\), \((3,2)\), and even \((3,3)\) fail on a set of positive Haar
measure.
\end{itemize}

Second, we characterize how often three-gradient compatibility \emph{does}
occur. By following an indefinite hyperbolic conic in the plane of equal
determinants until it exits the compact physical domain, we prove the exact
identity \(\Cset_{3,3}(t)=\Cset_{2,3}(t)\cup\Cset_{3,2}(t)\): giving both
grains three gradients never enlarges compatibility beyond letting one of the
two grains carry a simple twin. In the small-strain regime \(t\to1\), we derive
the exact first-order Haar asymptotics
\(\mathbb P(\Cset_{2,3}(t))=\kappa_{\rm o}|t-1|+o(|t-1|)\) and
\(\mathbb P(\Cset_{3,3}(t))=\kappa_{\rm s}|t-1|+o(|t-1|)\), express
\(\kappa_{\rm o}<\kappa_{\rm s}\) as convergent elliptic integrals, and
certify disjoint rational interval bounds separating them. At the opposite
extreme of large pancake compression (\(t\downarrow0\)), an exhaustive
branch-and-bound certificate over \(2{,}478{,}074\) dyadic boxes proves that
\(\mathbb P(\Cset_{3,3}(t))\to1\), even though at every fixed \(t>0\) with
\(t\ne1\) an open ball remains excluded.

Third, asymptotically universal small-strain accommodation begins with
four-leaf binary laminates \(E_4^{\lam}\), whose metrics comprise the three
two-well hulls together with \(24\) rational triangular sheets spanning all
three tetragonal variants. In the small-strain limit, the three-variant sheets
of the two grains linearize to two affine triangles sharing a common
relative-interior centroid. Off a Haar-null degeneracy locus their affine
planes meet transversely along a line, and the resulting intersection segment
always terminates on the boundary of at least one triangle---giving a simple
twin on \emph{some} side. Controlling the smallest singular value of the
combined edge map shows that either-order \((E_2,E_4^{\lam})\) compatibility
fails with Haar probability at most \(O(|t-1|^2)\) as \(t\to1\) (so the
either-order limit is exactly \(1\), whereas universal coverage at every fixed
finite strain remains open). Crucially, however, \emph{prescribing} which grain
must carry the simple twin converges to an edge--triangle intersection event
whose Haar probability is estimated across \(1{,}048{,}576\) independent pairs
at \(\approx60.28\%\), leaving \(\approx79.45\%\) of boundaries compatible in
one and only one grain order in the \(t\to1\) limit.

The remainder of the paper is organized into two clearly separated tracks so
that mathematical proofs and applied materials results can be consulted
independently:
\begin{itemize}
\item \emph{Mathematical theory and exact decision algorithms
(Sections~\ref{sec:tangent}--\ref{sec:ortho})}: Section~\ref{sec:tangent}
reduces compatibility across a grain boundary to tangential metric matching and
provides a repaired rational Dixon-resultant proof that \(\Cset_{2,2}(t)\) is
Haar-null. Section~\ref{sec:three} proves the two-well collapse of \(E_3\),
single-variant rigidity against \(K^{\pc}\), the boundary-escape identity
\(\Cset_{3,3}(t)=\Cset_{2,3}(t)\cup\Cset_{3,2}(t)\), and the open-ball
counterexample to \(r+s\ge5\). Section~\ref{sec:haar} establishes the sharp
small-strain linear laws and the universal compression limit as
\(t\downarrow0\). Section~\ref{sec:four} develops the algebraic geometry of
four-leaf sheets (generic degree eight), directional asymmetry, the
\(O(|t-1|^2)\) failure bound, and a complete rational decision procedure free
of singular-fiber hangs. Section~\ref{sec:twists} proves all-strain
compatibility on exceptional twist strata via complex anisotropy winding, and
Section~\ref{sec:ortho} contrasts tetragonal rigidity with cubic-to-orthorhombic
martensite, where single-variant rigidity breaks down on open orientation
patches.
\item \emph{Standalone physical takeaways, 3D microscopy benchmark, and open
questions (Sections~\ref{sec:takeaways}--\ref{sec:conclusion} and
Appendix~\ref{app:reconstruct})}: Readers from materials science, electron
microscopy, or computational mechanics who wish to bypass the mathematical
proofs may proceed directly to Section~\ref{sec:takeaways}, which translates
every microstructural class into plain crystallographic language and distills
four self-contained rules for bicrystal microscopy, numerical screening, texture
design, and alloy strain tuning. Section~\ref{sec:data} then documents the full
quantitative benchmark across \(1{,}000\) reconstructed DREAM.3D EBSD grain
boundaries under eight transferred stretch sets (compared against \(720{,}000\)
local numerical optimizations), Section~\ref{sec:conclusion} separates global
polycrystal couplings from open mathematical problems, and
Appendix~\ref{app:reconstruct} tabulates concrete target facets for
paired-grain microscopy tests.
\end{itemize}

%% file: sections/tangent.tex
\section{Tangential metric matching and simple twins}\label{sec:tangent}
After dividing all deformation gradients by the common basal stretch
\(\eta_1>0\), the three cubic-to-tetragonal energy wells take the normalized
form \(K=\bigcup_{i=1}^3\SO(3)U_i\), where
\[
 U_i=I+(t-1)e_i e_i^\top,\quad t=\frac{\eta_2}{\eta_1}>0,\quad
 h=t^2,\quad d=h-1,\quad \rho=\frac{d}{h+1}.
\]
Rescaling by \(\eta_1\) leaves rank-one connections and compatibility across
an interface unchanged. As usual, \(K^{\qc}\) denotes the set of barycentres
of homogeneous gradient Young measures supported in \(K\), while the
polyconvex hull \(K^{\pc}\) consists of matrices \(F\) whose minor triple
\((F,\cof F,\det F)\) lies in the convex hull of the corresponding triples on
\(K\). Weak continuity of minors implies the hierarchy
\(E_j\subset K^{\qc}\subset K^{\pc}\), and every matrix in \(K^{\pc}\) has
determinant \(t\). Successive rank-one laminations generate admissible
homogeneous gradient Young measures \cite{BJ92}. When \(t=1\), all three wells
collapse to \(\SO(3)\) and every grain boundary is trivially compatible using
single variants; throughout all proofs and laminate parametrizations below, we
therefore assume \(t\ne1\).

Because \(K\) is invariant under left multiplication by \(\SO(3)\), testing
whether two macroscopic gradients \(A,B\in GL^+(3)\) can meet compatibly
across a plane with unit normal \(m\in S^2\) up to an overall rigid rotation
\(Q\in\SO(3)\) reduces entirely to matching their induced Riemannian metrics on
the two-dimensional interface plane \(m^\perp\).

\begin{lemma}[Oriented tangential isometry]\label{lem:isometry}
Let \(m\in S^2\) and \(R\in\SO(3)\), and let \(X\in\R^{3\times2}\) be any
matrix whose two columns span \(m^\perp\). For \(A,B\in GL^+(3)\), there exist
\(Q\in\SO(3)\) and \(b\in\R^3\) such that \(A-QBR=b\otimes m\) if and only if
\begin{equation}\label{eq:gram}
 X^\top A^\top A X=(RX)^\top B^\top B(RX).
\end{equation}
Moreover, interchanging the roles of the two grains sends the orientation pair
\((m,R)\) to \((Rm,R^\top)\), a measure-preserving involution on
\(S^2\times\SO(3)\).
\end{lemma}
\begin{proof}
If \(A-QBR=b\otimes m\), multiplying on the right by \(X\) annihilates
\(b\otimes m\) so \(AX=Q(BRX)\), which immediately yields \eqref{eq:gram}.
Conversely, suppose \eqref{eq:gram} holds. Since \(A,B\in GL^+(3)\) and \(X\)
has rank two, the two column pairs \(BRX\) and \(AX\) span two-planes in
\(\R^3\) and induce identical positive definite \(2\times2\) Gram matrices.
Hence there is a unique linear isometry mapping the two columns of \(BRX\) to
those of \(AX\), and mapping the positively oriented unit normal of
\(\operatorname{span}(BRX)\) to that of \(\operatorname{span}(AX)\) extends
this plane isometry uniquely to a proper rotation \(Q\in\SO(3)\). By
construction \((A-QBR)X=0\), so \(A-QBR\) vanishes on \(m^\perp\) and therefore
has the rank-one form \(b\otimes m\) (including the trivial case \(b=0\)).
Finally, rewriting \(A-QBR=b\otimes m\) as
\(B-Q^\top AR^\top=(-Q^\top b)\otimes(Rm)\) shows that swapping the two grains
replaces \((m,R)\) by \((Rm,R^\top)\).
\end{proof}

To apply Lemma~\ref{lem:isometry} when one or both grains form a simple twin
(\(E_2\)), we record the explicit right Cauchy--Green tensors of all two-atom
laminates in \(K\). Two matrices in the same rotation well \(\SO(3)U_i\) never
differ by rank one, because \(Q-I\) cannot have rank one for a non-identity
rotation \(Q\in\SO(3)\). Between two distinct variants \(i\ne j\), a rank-one
jump must annihilate a plane on which \(U_i^2\) and \(U_j^2\) agree; factoring
\(U_j^2-U_i^2=d(e_j e_j^\top-e_i e_i^\top)\) shows that the two twin planes
have normals proportional to \(n=e_i+\sigma e_j\) with \(\sigma\in\{-1,+1\}\).
Up to an overall left rotation in \(\SO(3)\), the resulting simple-twin
macroscopic gradient with volume fraction \(f\in[0,1]\) of variant \(j\) and
its Cauchy--Green metric \(C(f)=F(f)^\top F(f)\) take the form
\begin{align}
 F(f)&=U_i+f\rho(-t e_i+\sigma e_j)n^\top,\nonumber\\
 C(f)&=I+d\big[(1-f)e_ie_i^\top+f e_je_j^\top-\rho f(1-f)nn^\top\big],
 \label{eq:twin}
\end{align}
satisfying \(C(0)=U_i^2\), \(C(1)=U_j^2\), and \(\det F(f)=t\) for all
\(f\in[0,1]\). Choosing the unordered variant pair \(\{i,j\}\subset\{1,2,3\}\)
and the twin sign \(\sigma=\pm1\) yields six signed simple-twin branches in
each grain, meeting at the three single-variant endpoints.

\subsection{A repaired Dixon certificate for two simple twins}
Before passing to higher support sizes, we revisit the baseline case
\((r,s)=(2,2)\) of a simple twin in each grain. Ball and Galanopoulou
\cite[Theorem~8]{BG} showed that \(\Cset_{2,2}(t)\) has measure zero by
evaluating \(4\times4\) Dixon resultants at two test orientations in their
computational appendix. While verifying their symbolic script, we found two
base-well mismatches in that appendix array (its third and fourth branches
pair a starting matrix \(U_3\) with a rank-one shear derived from \(U_1\),
inflating their residual polynomial degrees in \(t\) from \(2\) to \(10\),
alongside a typographical numerator in the body text for the second witness
rotation axis). Re-evaluating the resultant on the six physical twin systems
\eqref{eq:twin} restores uniform degree \(2\) across every branch and gives a
clean, self-contained rational proof for every \(t\ne1\).

\begin{proposition}[{cf.\ Ball--Galanopoulou \cite[Theorem~8]{BG}}]\label{prop:dixon}
For every fixed \(t>0\) with \(t\ne1\), the simple-twin compatibility set
\(\Cset_{2,2}(t)\) is closed and has Haar measure zero in \(S^2\times\SO(3)\).
\end{proposition}
\begin{proof}
Fix one of the six signed twin branches in the first grain (with fraction
\(\lambda\in[0,1]\)) and one in the second grain (with fraction
\(\mu\in[0,1]\)). By \eqref{eq:gram} and \eqref{eq:twin}, matching the three
independent entries of the \(2\times2\) tangential metric difference yields a
system of three quadratic equations in \((\lambda,\mu)\), which we write in
vector form as
\(E(\lambda,\mu)=a_0+\lambda a_1+\lambda^2 a_2-\mu b_1-\mu^2 b_2=0\) with
\(a_r,b_s\in\R^3\). Following Dixon's resultant construction, form the
\(3\times3\) determinant \(\det[E(\lambda,\mu),E(\ell,\mu),E(\ell,n)]\),
subtract adjacent columns, and divide out the linear factors
\((\lambda-\ell)(\mu-n)\) to obtain the \(3\times3\) scalar triple product (up
to sign)
\[
 [\,a_1+(\lambda+\ell)a_2,\ b_1+(\mu+n)b_2,\ E(\ell,n)\,].
\]
Viewed as a bilinear form in the monomial vectors
\((1,\lambda,\mu,\lambda\mu)\) and \((1,\ell,n,\ell n)\), this polynomial is
represented by a \(4\times4\) coefficient matrix \(M_{\rm Dix}\). Whenever
\(E(\lambda,\mu)=0\) has a root---including at the pure endpoints
\(\lambda,\mu\in\{0,1\}\) by polynomial continuity---evaluating at that root
annihilates \(M_{\rm Dix}^\top(1,\lambda,\mu,\lambda\mu)^\top\) identically in
\((\ell,n)\). Since the first entry of \((1,\lambda,\mu,\lambda\mu)\) is \(1\),
\(\det M_{\rm Dix}=0\) is a necessary algebraic condition for compatibility.

Notice that \(\det M_{\rm Dix}\) does not depend on choosing a global smooth
tangent frame on \(S^2\). Indeed, for any positively oriented orthonormal
basis \((u,v)\) of \(m^\perp\) (so \(u\times v=m\)), writing symmetric
\(2\times2\) matrices as \((11,22,12)\)-vectors identifies the triple product
of the tangential restrictions of three \(3\times3\) symmetric matrices
\(A,B,C\) with the rotation-invariant trace \(-\tr(AK_mBK_mCK_m)\), where
\(K_m x=m\times x\); passing to an arbitrary basis \((u,v)\) of \(m^\perp\)
merely multiplies every column of \(M_{\rm Dix}\) by the congruence
determinant \(((u\times v)\cdot m)^3\) (and switching between the two entry
orderings in (30) and (32) of \cite{BG} flips the sign of every triple,
leaving the \(4\times4\) determinant unchanged).

By cubic symmetry we may fix one left twin branch and test all six right twin
branches at two explicit witness orientations \((m_1,R_1)\) and \((m_2,R_2)\).
Take \(m_1\) parallel to \((1,2,3)\) and \(m_2\) parallel to \((7,5,1)\), and
define \(R_1,R_2\) as the matrices acting on the tangent columns in
\eqref{eq:gram} via Rodrigues rotations (with generator
\(v\mapsto\widehat a\times v\)) through signed angles \(+2\pi/3\) about
\((1,2,7)/\sqrt{54}\) and \(-\pi/4\) about \((3,2,5)/\sqrt{38}\),
respectively. Over the biquadratic number field \(L=\Q(\sqrt2,\sqrt{19})\),
clearing powers of \(1+t^2\) and factoring out the trivial unstrained power
\((t^2-1)^{17}\) from each branch determinant---neither of which introduces
roots at \(t>0\), \(t\ne1\)---yields the residual \(t\)-degrees and field-norm
degrees over \(\Q[t]\) shown below, comparing the printed appendix array of
\cite{BG} against the six physical twin systems \eqref{eq:twin}:
\begin{center}
\begin{tabular}{@{}lccc@{}}
\toprule Twin systems & Six residual degrees & Product & Field norms in \(\Q[t]\)\\ \midrule
Appendix array of \cite{BG} & \(2,2,10,10,2,2\) & 28 & \(112,112\)\\
Physical twins \eqref{eq:twin} & \(2,2,2,2,2,2\) & 12 & \(48,48\)\\ \bottomrule
\end{tabular}
\end{center}
For the physical twins (as verified in exact arithmetic by \texttt{dixon.py}
in the supplement), the two degree-\(48\) field norms in \(\Q[t]\) associated
with \((m_1,R_1)\) and \((m_2,R_2)\) are coprime (monic Euclidean \(\gcd=1\)).
Consequently, for every fixed \(t>0\) with \(t\ne1\), at least one of the two
witness orientations makes the product of all six branch Dixon determinants
nonzero. Because \(S^2\times\SO(3)\) is a connected real-analytic manifold,
the zero locus of each nonzero real-analytic Dixon determinant has Haar
measure zero, and taking the union over all \(6\times6=36\) branch pairs proves
that \(\Cset_{2,2}(t)\) is Haar-null. Closedness of \(\Cset_{2,2}(t)\) follows
from compactness of \([0,1]^2\times\SO(3)\) across the finitely many branch
pairs.
\end{proof}

%% file: sections/three.tex
\section{Three-gradient collapse, single-variant rigidity, and disproof of the five-atom conjecture}\label{sec:three}
We now move beyond two simple twins and analyze microstructures supported on
at most three gradients (\(E_3\)), as well as interfaces where one grain is in
a single variant (\(E_1\)) and the other explores the full polyconvex hull
\(K^{\pc}\). Together, these results show why the parameter-counting threshold
\(r+s\ge5\) fails.

\subsection{Two-well collapse of three-gradient microstructures}
A homogeneous gradient Young measure supported on three matrices of \(K\)
might at first appear capable of mixing all three tetragonal variants. Our
first theorem shows that rank-one compatibility inside three-space forbids
this: every matrix in \(E_3\) actually lies in the two-well quasiconvex hull
of just two variants, where its metric obeys the classical Ball--James diamond
characterization \cite{BJ92}.

\begin{theorem}[Two-well collapse of \(E_3\)]\label{thm:collapse}
For the normalized cubic-to-tetragonal wells \(K\),
\[
 E_3=\bigcup_{1\le i<j\le 3}(\SO(3)U_i\cup\SO(3)U_j)^{\qc}.
\]
More concretely, when variants \(i,j\) are active and axis \(k\) is inactive,
every gradient \(F\) in that two-well hull satisfies \(F^\top F e_k=e_k\),
and its active symmetric positive definite \(2\times2\) metric block
\(S\in\operatorname{Sym}_2^+\) on \(\operatorname{span}(e_i,e_j)\) ranges
precisely over the compact domain
\begin{equation}\label{eq:diamond}
 \det S=h,\qquad \tr S+2|S_{12}|\le1+h,
\end{equation}
whose relative boundary \(\tr S+2|S_{12}|=1+h\) in
\(\{S\in\operatorname{Sym}_2^+:\det S=h\}\) consists of the two simple-twin
arcs connecting \(U_i^2\) and \(U_j^2\).
\end{theorem}
\begin{proof}
Let \(\nu\) be a homogeneous gradient Young measure supported on at most three
distinct matrices in \(K\) with positive weights. If \(\operatorname{supp}\nu\)
has one or two matrices, it trivially uses at most two variants. Suppose
\(\operatorname{supp}\nu=\{X_1,X_2,X_3\}\) has three distinct matrices. By the
three-matrix incompatibility theorem (no nontrivial three-point gradient Young
measure can lack rank-one connections \cite{BJincomp,Zhang}), at least two of
the atoms, say \(X_1\) and \(X_2\), are rank-one connected and therefore lie
in distinct wells \(i\ne j\). Let \(M\in E_2\) be their conditional barycentre
along that rank-one segment (with interior relative fraction \(f\in(0,1)\)),
so that the total barycentre is \(F=(1-\alpha)M+\alpha X_3\) for some
\(\alpha\in(0,1)\). Since \(\cof(\cdot)\) is affine along the rank-one segment
\([X_1,X_2]\), the cofactor of \(\nu\) equals
\((1-\alpha)\cof M+\alpha\cof X_3\); on the other hand, quadratic cofactor
polarization gives
\[
 \cof F=(1-\alpha)\cof M+\alpha\cof X_3
        -\alpha(1-\alpha)\cof(X_3-M).
\]
Weak continuity of cofactors for gradient Young measures forces
\(\cof(X_3-M)=0\), meaning \(\rank(X_3-M)\le1\). Could \(X_3\) belong to the
remaining third variant well \(\SO(3)U_k\)? If so, \(X_3-M\) having rank at
most one would force the metric difference \(M^\top M-U_k^2\) to have zero
bilinear restriction to a two-plane and hence zero determinant. Direct evaluation from
\eqref{eq:twin} in dimensional units gives instead
\[
 \det(C_M-U_k^2)=
 \frac{2\eta_1^2(\eta_1^2-\eta_2^2)^3}{\eta_1^2+\eta_2^2}\,f(1-f)\ne0
\]
for every \(f\in(0,1)\) and \(\eta_1\ne\eta_2\). Thus \(X_3\) must also lie in
\(\SO(3)U_i\cup\SO(3)U_j\), proving \(E_3\subset\bigcup_{i<j}(\SO(3)U_i\cup\SO(3)U_j)^{\qc}\).

Conversely, take any \(F\in(\SO(3)U_i\cup\SO(3)U_j)^{\qc}\). Along the
inactive axis \(e_k\), Jensen's inequality on the two-well support gives
\(|Fe_k|^2\le1\) and \(|(\cof F)e_k|^2\le h\), while their inner product is
\((Fe_k)\cdot((\cof F)e_k)=\det F=t=\sqrt{h}\). Cauchy--Schwarz forces equality
throughout, so \(F^\top Fe_k=e_k\); left-rotating \(F\) then isolates an
active \(2\times2\) block of determinant \(t\) whose metric \(S\) obeys
\eqref{eq:diamond} by testing \(|F(e_i\pm e_j)|^2\le 1+h\). Setting
\(D=S_{11}-S_{22}\) along the boundary \(\tr S+2|S_{12}|=1+h\), the identity
\(\det S=h\) yields \(|S_{12}|=((h-1)^2-D^2)/(4(1+h))\), which is realized
explicitly by the two simple-twin arcs \eqref{eq:twin} at
\(f=(1-D/(h-1))/2\). Finally, if \(H\) is an active \(2\times2\) gradient
whose metric lies strictly inside \eqref{eq:diamond}, then \(H^\top H\) and
the pure active block of \(U_i^2\) have equal determinant \(h\) and are
distinct, so their difference is indefinite. Rotating the pure block so that
it agrees with \(H\) along an equal-stretch line produces a rank-one difference;
extending the rank-one ray from that rotated pure state through \(H\)
preserves determinant \(t\) affinely until it exits the compact domain
\eqref{eq:diamond} at some simple-twin boundary state. Expressing \(H\) as a
convex combination of that two-atom boundary twin and the rotated pure state
realizes \(F\) as a second-rank laminate supported on at most three matrices,
establishing equality.
\end{proof}

\subsection{Single-variant rigidity opposite the polyconvex hull}
Our first disproof of the \(r+s\ge5\) conjecture considers \(r=1\) against
arbitrarily large support \(s\). Even if the second grain is granted the
entire polyconvex hull \(K^{\pc}\), a single-variant first grain forces an
unstretched line inside the interface plane that restricts the second grain's
active variants and guarantees that any compatible neighbor in \(K^{\pc}\) can
be replaced by a simple twin inducing the exact same tangential metric.

\begin{theorem}[Single-variant rigidity]\label{thm:pure}
For every \(t>0\) with \(t\ne1\),
\(\Cset_{1,K^{\pc}}(t)=\Cset_{1,3}(t)=\Cset_{1,2}(t)\), and all three sets lie
inside the closed (possibly singular) algebraic hypersurface
\(\mathcal Z_1=\{(m,R)\in S^2\times\SO(3):\prod_{i,j=1}^3 e_j^\top R(m\times e_i)=0\}\)
of Haar measure zero.
\end{theorem}
\begin{proof}
Let \(B\in K^{\pc}\), and set \(C=B^\top B\) and
\(D=(\cof B)^\top\cof B=hC^{-1}\). Because \(B\) and \(\cof B\) share the same
convex variant weights \((p_1,p_2,p_3)\) in the polyconvex hull of \(K\),
evaluating along any unit vector \(u\in S^2\) with \(a=\sum_{j=1}^3 p_j u_j^2\)
yields, by Jensen's inequality and Cauchy--Schwarz,
\[
 u^\top Cu\le1+da,\qquad u^\top Du\le h-da,\qquad
 (u^\top Cu)(u^\top Du)\ge h.
\]
Together with \(D=hC^{-1}\), these bounds confine the eigenvalues of both
\(C\) and \(D\) to the interval \([\min(1,h),\max(1,h)]\) and imply the lower
deviation estimates
\begin{align}
 |u^\top(C-I)u|&\ge |d|\min(1,h^{-1})\min_{1\le j\le 3} u_j^2,\nonumber\\
 |u^\top(D-hI)u|&\ge |d|\min(1,h)\min_{1\le j\le 3} u_j^2.\label{eq:gap}
\end{align}
(To see \eqref{eq:gap}, apply the upper bound on \(u^\top Cu\) directly when
\(d<0\) and divide \(h\le(u^\top Cu)(u^\top Du)\) by \(u^\top Du\le h-da\) when
\(d>0\), and argue symmetrically for \(D\).) In particular, if
\(u^\top Cu=1\), then \(u\) achieves an extremal eigenvalue of \(C\), forcing
\(Cu=u\), \(Du=hu\), and \(a=\sum_j p_j u_j^2=0\).

Now suppose variant \(U_i\) in the first grain matches \(B\in K^{\pc}\) across
\(m^\perp\). If \(m\) is not parallel to \(e_i\), the tangent unit vector
\(w=(m\times e_i)/|m\times e_i|\) is perpendicular to \(e_i\) and therefore
unstretched by \(U_i\), forcing \(u^\top Cu=1\) at \(u=Rw\). By the identity
\(a=0\), every variant \(j\) carrying positive weight \(p_j>0\) in \(B\) must
satisfy \(u_j=e_j^\top Rw=0\), which already places \((m,R)\) in
\(\mathcal Z_1\). Since \(\sum_j p_j=1\) and \(|u|=1\), either one or two
coordinates of \(u\) vanish. If only one coordinate \(u_j\) vanishes, \(B\)
carries weight on that single variant \(j\) alone, so \(BU_j^{-1}\) is a convex
combination of rotations (a contraction) of determinant \(1\) and therefore lies
in \(\SO(3)\), placing \(B\in E_1\subset E_2\). If two coordinates of \(u\)
vanish, then \(u=\pm e_k\) for the remaining axis \(k\), so \(B\) uses at most
the two complementary variants and its active \(2\times2\) metric block
\(S\in\operatorname{Sym}_2^+\) obeys \eqref{eq:diamond}. Because \(U_i^2\) already matches \(C\) along \(w\) and is
orthogonal to \(w\) on its complementary tangent unit direction, matching the
full \(2\times2\) tangential metric reduces to prescribing a single rank-one
quadratic form \(v^\top Sv\) on the compact active domain \eqref{eq:diamond}.
If \(v=0\) any pure endpoint works; for \(v\ne0\), the linear functional
\(S\mapsto v^\top Sv\) cannot attain an extremum strictly inside \(\det S=h\)
(where the normal to the determinant surface is the full-rank matrix
\(\operatorname{adj}S\)), so the connected simple-twin boundary of
\eqref{eq:diamond} attains the entire range of \(v^\top Sv\), furnishing a
compatible simple-twin replacement in \(E_2\). Finally, if \(m=\pm e_i\), the
first grain's tangential metric is \(I_2\), forcing \(u^\top Cu=1\) on the
entire plane \(R(m^\perp)\) and hence restricting \(B\) to the single pure
variant aligned with \(Rm\). Thus \(\Cset_{1,K^{\pc}}=\Cset_{1,3}=\Cset_{1,2}\subset\mathcal Z_1\).
For each non-axial \(m\) and fixed \(i\), \(Rw\) is distributed uniformly on
\(S^2\) under Haar \(R\in\SO(3)\) and hits the three coordinate great circles
with probability zero; Fubini's theorem shows that \(\mathcal Z_1\) is
Haar-null.
\end{proof}

\subsection{An exact quadratic test for \((2,3)\) compatibility}
Theorem~\ref{thm:collapse} reduces testing \((E_2,E_3)\) compatibility to
matching one of the six simple-twin arcs \eqref{eq:twin} in the first grain
against one of the three two-well active blocks \eqref{eq:diamond} in the
second grain (\(6\times3=18\) discrete branch pairs). Remarkably, although the
determinant of a \(2\times2\) quadratic metric is generically quartic in the
twin fraction \(f\), affinity of cofactors along a rank-one twin cancels the
quartic and cubic terms identically, reducing each branch test to a
\emph{quadratic} equation.

Specifically, fix a common tangent basis of \(m^\perp\), let
\(V_A=[u_i,u_j]\) and \(V_B=[v_p,v_q]\) denote the \(2\times2\) matrices of
projected active crystal axes in the two grains, and suppose first that
\(\det V_B\ne0\). Put \(L=V_B^{-1}V_A=[a,b]\), \(H=(\det L)^2\),
\(n=(1,\sigma)^\top\), and \(p=f(1-f)\). Subtracting the common identity metric
on \(m^\perp\) and expressing the remaining tangential difference in the
projected active bases forces the second grain's active \(2\times2\) block to
be \(S=I+dW\), where
\[
 W=L[\diag(1-f,f)-\rho p\,nn^\top]L^\top.
\]
Since \(\det[\diag(1-f,f)-\rho p\,nn^\top]=p(1-\rho)\), expanding
\(\det(I+dW)=h\) and substituting into \eqref{eq:diamond} divides cleanly by
\(d\ne0\) and yields the quadratic equation and polynomial/positivity
constraints
\begin{align}
 F(f)&=(1-f)|a|^2+f|b|^2-1+\rho p(2H-|a+\sigma b|^2)=0,\label{eq:F}\\
 |W_{12}|&\le|\rho|pH,\qquad 2\rho^2pH<1,\qquad 0\le f\le1,\label{eq:physical}
\end{align}
where the strict inequality \(2\rho^2pH<1\) selects the positive-trace sheet
of \(\det(I+dW)=h>0\). Notice that \(\det V_A\) never enters as a denominator.
On each of the \(18\) regular branches, isolating the real roots of the
quadratic \(F(f)\) on \([0,1]\) and testing the polynomial signs in
\eqref{eq:physical} on the induced closed-interval decomposition (including
multiple roots, endpoints, and degenerate linear or identically zero cases)
gives an exact algebraic decision. When \(\rank V_B=1\), the second grain's
inactive axis \(R^\top e_k\) lies in the tangent plane \(m^\perp\), forcing
the first grain's simple twin to have unit stretch along it (and, by
semidefiniteness of \(C(f)-I\) or \(I-C(f)\), vanishing off-diagonal coupling),
reducing the complementary tangent direction to a one-dimensional interval
comparison against the second grain's simple-twin boundary (\(\rank V_B=0\) is
impossible because two orthogonal crystal axes cannot both be normal to
\(m^\perp\)). Over \(\Q\)---whenever \(h\in\Q_{>0}\) and the two grains are
presented by rational rank-two tangent frames sharing a common positive Gram
matrix---every step uses exact rational polynomial arithmetic.

\subsection{Boundary escape for \((3,3)\) and an all-strain forbidden ball}
What if \emph{both} grains are allowed three gradients (\(r=s=3\), so
\(r+s=6\))? Using the equal-determinant geometry of two-well hulls, we show
that any interior \((3,3)\) match can be continuously deformed along a common
hyperbolic determinant conic until one of the two grains hits its simple-twin
boundary, followed by an open-ball obstruction excluding even \(E_3\times K^{\pc}\).

\begin{theorem}[Boundary escape: \((3,3)\) reduces to \((2,3)\cup(3,2)\)]\label{thm:boundary}
For every grain-boundary orientation \((m,R)\in S^2\times\SO(3)\) and every
\(t>0\),
\[
 \Cset_{3,3}(t)=\Cset_{2,3}(t)\cup\Cset_{3,2}(t).
\]
\end{theorem}
\begin{proof}
The right-hand side is trivially contained in \(\Cset_{3,3}(t)\). Conversely,
suppose two three-gradient states match for a given choice of active variant
pairs in each grain. If either projected active pair \(V_A\) or \(V_B\) has
rank one, its active tangential contribution spans a one-dimensional ray of
rank-one tensors whose scalar range is already exhausted by its simple-twin
boundary as in Theorem~\ref{thm:pure}. Assume therefore that both \(V_A\) and
\(V_B\) are invertible, and write \(S=I+dW\) for the first active block and
\(S'=I+L(S-I)L^\top\) (with \(L=V_B^{-1}V_A\), \(H=(\det L)^2\)) for the
corresponding partner block enforced by tangential equality. Expanding
\(\det S'=h\) and eliminating \(\det W\) via \(\det S=h\) replaces the second
determinant constraint by the affine plane condition
\(\tr[(L^\top L-HI)W]=1-H\). Because the projected inactive unit axes
\(u,v\in\R^2\) satisfy
\[
 LL^\top-I=V_B^{-1}(vv^\top-uu^\top)V_B^{-\top},
\]
whose right-hand side has determinant \(\le0\), the squared singular values
\(x,y\) of \(L\) interlace \(1\) (\(x\ge1\ge y\)). Consequently, the symmetric
matrix \(N=L^\top L-HI\) has opposite-sign (or zero) eigenvalues \(x(1-y)\ge0\)
and \(y(1-x)\le0\).

In an orthonormal eigenbasis of \(N\), the affine constraint \(\tr(NS)=c\)
either expresses the second diagonal entry of \(S\) as \(\alpha S_{11}+\beta\)
with \(\alpha>0\) (when \(N\) has two nonzero eigenvalues) or fixes a single
diagonal entry of \(S\) (when \(\rank N=1\), or by holding one diagonal entry
fixed when \(N=0\)). In the generic case \(\alpha>0\), solving \(\det S=h\) as
a function of the off-diagonal entry \(z\in\R\) defines a continuous,
unbounded branch
\[
 S_{11}(z)=\frac{-\beta+\sqrt{\beta^2+4\alpha(h+z^2)}}{2\alpha},\qquad
 S_{22}(z)=\frac{h+z^2}{S_{11}(z)}
\]
passing through the initial matched block (and analogously \(S_{22}(z)=(h+z^2)/S_{11}\)
with fixed \(S_{11}>0\) when \(\rank N\le1\)). Along this unbounded path to
\(|z|\to\infty\), both \(S(z)\) and its affine partner \(S'(z)\) maintain
constant positive determinant \(h\) and hence remain positive definite by
continuity. Because the physical regions \eqref{eq:diamond} in both crystals
are compact, the path must exit their intersection at some finite first-exit
point, where at least one of the two blocks achieves equality in
\eqref{eq:diamond} and is therefore a simple twin (\(E_2\)) by
Theorem~\ref{thm:collapse}.
\end{proof}

\begin{theorem}[All-strain forbidden open ball]\label{thm:ball}
Let \(m_0=e_3\) and \(R_0=\frac23\mathbf{1}\mathbf{1}^\top-I\in\SO(3)\). For
every \(t>0\) with \(t\ne1\), the open ball around \((m_0,R_0)\) of radius
\(\delta=\min(t,t^{-1})/24\) (measured in
\(\max\{|m-m_0|,\|R-R_0\|_F\}\)) contains no orientation pair compatible with
\(E_3\times K^{\pc}\).
\end{theorem}
\begin{proof}
Suppose for contradiction that \((m,R)\) lies within distance \(\delta\) of
\((m_0,R_0)\) and admits a match between some \(A\in E_3\) and
\(B\in K^{\pc}\). By Theorem~\ref{thm:collapse}, \(A\) has an inactive crystal
axis \(e_k\) satisfying \(C_A e_k=e_k\) and \(D_A e_k=h e_k\), where
\(C_A=A^\top A\) and \(D_A=(\cof A)^\top\cof A\).
If \(k\in\{1,2\}\), projecting \(e_k\) onto \(m^\perp\) and normalizing yields
a tangent unit vector \(w\) with \(|w-e_k|\le2\delta\) and
\(1-(w\cdot e_k)^2=m_k^2\le\delta^2\), so \(|w^\top(C_A-I)w|\le|d|\delta^2\).
On the other hand, every entry of \(R_0\) has modulus at least \(1/3\), whence
every coordinate of \(u=Rw\) has modulus at least \(1/3-3\delta\).
If instead \(k=3\), comparing the squared tangential areas (normal cofactor
metrics) across \(m^\perp\) gives \(m^\top D_A m=(Rm)^\top D_B(Rm)\), where
\(|m^\top D_A m-h|\le|d|\delta^2\) because \(|m-e_3|\le\delta\), while every
coordinate of \(Rm\) has modulus at least \(1/3-2\delta\). Writing
\(\mu=\min(t,t^{-1})\), substituting these lower coordinate bounds into
\eqref{eq:gap} forces deviations strictly larger than \(|d|\delta^2\) in both
cases because \(\mu(1/3-3\delta)>\delta\) for \(\delta=\mu/24\), a
contradiction.
\end{proof}

By grain-reversal symmetry (Lemma~\ref{lem:isometry}), Theorem~\ref{thm:ball}
excludes an explicit open ball for \((2,3)\), \((3,2)\), and even
\((3,3)\) (for which \(r+s=6\ge5\)) at every non-unit stretch ratio. Combined
with Theorem~\ref{thm:pure} (\(r=1\), arbitrary \(s\)), this refutes the
support-sum conjecture of \cite[\S3.4]{BG} via two distinct geometric
mechanisms.

%% file: sections/tubular.tex
\section{Haar probabilities from the small-strain tube to large compression}\label{sec:haar}
Having shown that \(\Cset_{2,3}(t)\) and \(\Cset_{3,3}(t)=\Cset_{2,3}(t)\cup\Cset_{3,2}(t)\)
avoid an open ball about \((m_0,R_0)\) of radius \(\min(t,t^{-1})/24\) at each
non-unit strain \(t\ne1\), we now ask how large a fraction of grain boundaries
they \emph{do} cover across the full range of stretch ratios \(0<t<\infty\). Throughout this section, probabilities on \(S^2\times\SO(3)\)
refer to the product of uniform surface area on \(S^2\) and normalized Haar
measure on \(\SO(3)\). Equivalently, if \(G_A,G_B\in\SO(3)\) are independent
Haar-distributed laboratory-to-crystal frames and the interface plane is fixed
as \(e_3^\perp\) in the laboratory, then \(m=G_A e_3\) is uniform on \(S^2\)
independently of the Haar relative rotation \(R=G_B G_A^\top\) (while the
crystal-to-laboratory frames used in row projections below are simply
\(G_A^\top,G_B^\top\)).

We trace three distinct regimes (illustrated in Figure~\ref{fig:rates}):
first, at every finite \(t\ne1\), both \(\Cset_{2,3}(t)\) and \(\Cset_{3,3}(t)\)
have Haar measure strictly between \(0\) and \(1\); second, in the small-strain
limit \(t\to1\), compatibility concentrates in a thin tubular layer whose Haar
measure scales linearly as \(\kappa_{\rm o}|t-1|\) (prescribed order) and
\(\kappa_{\rm s}|t-1|\) (either order), with no logarithmic correction in the
leading term and a strict directional gap \(\kappa_{\rm o}<\kappa_{\rm s}\); third, whereas large
tensile extension (\(t\to\infty\)) saturates strictly below probability \(1\),
extreme pancake compression (\(t\downarrow0\)) drives the symmetrized
compatibility probability \(\mathbb P(\Cset_{3,3}(t))\) all the way to \(1\).

\subsection{Positive Haar measure at every finite non-unit strain}
For each fixed \(t>0\) with \(t\ne1\), to construct an explicit interior
orientation where ordered \((2,3)\) compatibility holds, take the projected \(2\times2\)
active-axis matrices
\(V_B=\diag(5/7,1)\) and
\(V_A=\diag(1,1/5)\bigl(\begin{smallmatrix}3&-4\\4&3\end{smallmatrix}\bigr)/5\).
Because any \(2\times2\) matrix with singular values \(1\) and \(s\in(0,1)\)
lifts to two columns of a proper rotation in \(\SO(3)\) (by appending a third
row of length \(\sqrt{1-s^2}\) along the contracted right singular direction
and completing via an oriented cross product), \(V_A\) and \(V_B\) arise from
genuine crystal frames. Substituting \(L=V_B^{-1}V_A\) into \eqref{eq:F} gives
\(|a|^2=457/625<1<793/625=|b|^2\) and \(H=49/625\). Because
\(F(0)=|a|^2-1<0<|b|^2-1=F(1)\) for every \(\rho\in(-1,1)\), the quadratic
\(F(f)\) always admits a simple root \(f\in(0,1)\), along which
\(2\rho^2 pH<1\) holds uniformly. Rotating the active axes of the second grain
in-plane to diagonalize \(W\) makes \(W_{12}=0\), so the remaining diamond
inequality \(|W_{12}|\le|\rho|pH\) in \eqref{eq:physical} holds strictly
whenever \(\rho\ne0\) and therefore persists on an open neighborhood in
\(S^2\times\SO(3)\). Combined with Theorem~\ref{thm:ball}, this shows that
\(0<\mathbb P(\Cset_{2,3}(t))\le\mathbb P(\Cset_{3,3}(t))<1\) for every
\(t>0\) with \(t\ne1\). Notice that at \(\rho=0\) the root sits at \(f=1/2\)
where \(W\) has distinct eigenvalues \(49/50\) and \(1/50\), so the admissible
in-plane spin angle allowing \(|W_{12}|\le|\rho|pH\) has width proportional to
\(|\rho|\). Turning this local observation into a global asymptotic slope
requires controlling orientations where \(W\) becomes nearly isotropic (so its
eigenvalue gap vanishes) and accounting for overlaps between the two twin signs
\(\sigma=\pm1\).

\input{sections/tubular_proof}
\input{sections/slope_enclosure}

\begin{figure}[ht]
\centering\includegraphics[width=.98\linewidth]{figures/orientation_fractions.pdf}
\caption{Haar compatibility fractions across small and finite strains. Solid
curves connect empirical fractions across \(131{,}072\) shared Haar orientation
pairs at sampled stretch ratios \(t\); open squares show exact rational
decisions for two three-gradient hulls \(\Cset_{3,3}(t)\) on an independent
rationalized sample of \(4{,}096\) pairs, illustrating
\(\Cset_{3,3}(t)=\Cset_{2,3}(t)\cup\Cset_{3,2}(t)\).
Curves are punctured at \(t=1\), where the three physical wells coincide while
the two-sided punctured limit vanishes linearly.}\label{fig:rates}
\end{figure}

\subsection{Limiting behavior at extreme compression and extension}
The extreme strain limits \(t\downarrow0\) (pancake compression) and
\(t\to\infty\) (needle extension) correspond to \(\rho\to-1\) and
\(\rho\to+1\), respectively. Substituting \(\rho=\mp1\) directly into
\eqref{eq:F}--\eqref{eq:physical} defines a limiting algebraic predicate on
every regular chart. Outside the proper algebraic subvariety where a projected
determinant, leading coefficient, or discriminant of \(F\) vanishes---or where
\(F\) vanishes at \(f\in\{0,1\}\) or shares a root with a boundary inequality
in \eqref{eq:physical}---all roots of \(F\) and all inequality signs are
locally stable in a one-sided neighborhood of \(\rho=\mp1\). Evaluating these
polynomial conditions at the single rational witness with normal parallel to
\((2,3,5)\) and relative quaternion \((3,2,5,7)\) confirms that none of them
vanishes identically on any of the \(18\) branches, so the exceptional locus is
Haar-null and bounded convergence equates the limiting probabilities to their
\(\rho=\mp1\) integrals. Explicit strict rational witnesses establish open
accepted sets at both endpoints, an open rejected set for the \emph{prescribed}
order \(\Cset_{2,3}(t)\) as \(t\downarrow0\), and an open rejected set even for
the symmetrized event \(\Cset_{3,3}(t)\) as \(t\to\infty\) (consistent with the
empirical Monte Carlo limits \(0.89659\) and \(1.00000\) for
prescribed/either-order as \(t\downarrow0\), versus \(0.78469\) and \(0.84322\)
as \(t\to\infty\)). Strikingly, the empirical compression value \(1.00000\) for
\(\Cset_{3,3}(t)\) is not a sampling artifact: we next prove unconditionally
that \(\lim_{t\downarrow0}\mathbb P(\Cset_{3,3}(t))=1\).

%% file: sections/tubular_proof.tex
\subsection{The sharp small-strain Haar law and its two slopes}
\label{tub:section}
To analyze the small-strain limit \(t\to1\) (\(\rho\to0\)), represent the two
grains by independent Haar crystal-to-laboratory rotation matrices and record
their first two rows as the projected crystal axes in a common laboratory
tangent basis (retaining a harmless common in-plane rotation). Write
\(P_{\rm o}(t)=\mathbb P(\Cset_{2,3}(t))\) for the prescribed-order probability
and \(P_{\rm s}(t)=\mathbb P(\Cset_{3,3}(t))=\mathbb P(\Cset_{2,3}(t)\cup\Cset_{3,2}(t))\)
for the symmetrized three-gradient probability.

\begin{theorem}[Sharp linear small-strain law]\label{tub:main}
In terms of \(\rho=(t^2-1)/(t^2+1)\), the two-sided punctured limits as
\(\rho\to0\) satisfy
\[
 P_{\rm o}(t)=\kappa_{\rm o}|\rho|+o(|\rho|),\qquad
 P_{\rm s}(t)=\kappa_{\rm s}|\rho|+o(|\rho|),
\]
and since \(\rho/(t-1)\to1\) as \(t\to1\), the exact same leading slopes hold
with \(|t-1|\) in place of \(|\rho|\). Both constants \(\kappa_{\rm o}\) and
\(\kappa_{\rm s}\) are finite and strictly positive, given explicitly by the
convergent elliptic integrals~\eqref{tub:integrals} and certified to lie in the
disjoint intervals~\eqref{eq:checkedslopes}; high-order numerical quadrature
yields \(\kappa_{\rm o}\simeq1.96643098\) and
\(\kappa_{\rm s}\simeq2.32305296\).
\end{theorem}

To see where the linear scaling comes from---and why no \(\log|t-1|\) factor
arises from nearly isotropic tangent blocks---fix an active variant pair on
each side, with nonsingular projected \(2\times2\) matrices \(V_A,V_B\)
(singular projections have Haar measure zero). Setting \(L=V_B^{-1}V_A\),
\(H=(\det L)^2\), \(p=f(1-f)\), and \(n=(1,\sigma)^\top\) (\(\sigma=\pm1\)),
the compatibility conditions \eqref{eq:F}--\eqref{eq:physical} take the compact
matrix form
\begin{align}
 D_f&=\operatorname{diag}(1-f,f)-\rho p\,nn^\top,\qquad W=LD_fL^\top,
 \nonumber\\
 F&=\operatorname{tr}W-1+2\rho pH=0,\qquad
 |W_{12}|\le|\rho|pH,\qquad 2\rho^2pH<1.                     \label{tub:root}
\end{align}
Rotating the active plane of the second grain conjugates \(W\) by a uniform
angle in \(\SO(2)\) independently of the invariant singular-value quotient. At
any root \(f\in[0,1]\) of the trace equation \(F=0\), put \(M=pH\) and let
\(e=\lambda_+(W)-\lambda_-(W)\ge0\) denote the eigenvalue gap of \(W\). Since
\(\operatorname{tr}W=1-2\rho M\) at a root, a key algebraic cancellation occurs
in the discriminant \(e^2=(\operatorname{tr}W)^2-4\det W\):
\begin{equation}
 \det W=(1-\rho)M,\qquad
 e^2=(1-2\rho M)^2-4(1-\rho)M=1-4M+4\rho^2M^2.               \label{tub:gap}
\end{equation}
Crucially, the trace-positivity guard \(2\rho^2 M<1\) in \eqref{tub:root}
forces \(M\) onto the lower branch \(M\le[2(1+\sqrt{1-\rho^2})]^{-1}\le1/2\) of
\(e^2\ge0\), preventing \(M\) from blowing up even when a projected determinant
varies wildly. Since conjugating \(W\) by a planar rotation sweeps \(W_{12}\)
over \([-e/2,e/2]\), the conditional spin acceptance probability for a fixed
root is \((2/\pi)\arcsin(\min(1,2|\rho|M/e))\) (equal to \(1\) if \(e=0\) and
\(M>0\)). Establishing dominated convergence after dividing by \(|\rho|\)
requires uniformly bounding the expectation of \(e^{-1-\delta}\) summed over
feasible roots, which we achieve via the exact singular-value law of \(L\).

\begin{lemma}[Singular-value density of \(L\)]\label{tub:compression}
Let \(x\ge y\) be the squared singular values of \(L=V_B^{-1}V_A\). Almost
surely \(x>1>y>0\), and their joint density with respect to \(dx\,dy\) is
\begin{equation}
 \frac{x-y}{4\pi\sqrt{(x-1)(1-y)xy}}\ I(x,y),\qquad
 I(x,y)=\int_x^\infty\frac{du}{u^{3/2}\sqrt{(u-x)(u-y)}}.    \label{tub:density}
\end{equation}
Conditionally on \((x,y)\), the active in-plane spins of the two grains are
independent uniform angles modulo the simultaneous sign symmetries of a
singular value decomposition.
\end{lemma}
\begin{proof}
The absolute normal component \(s\) of the second grain's inactive axis is
uniform on \((0,1)\), so the map from \(\R^3\) to its projected right active
coordinates has squared singular values \((q,1,0)\) with \(q=s^{-2}>1\).
Conditionally on \(q\), \(L^\top L\) is the restriction of a quadratic form
with spectrum \((q,1,0)\) to a uniformly oriented two-plane equipped with a
uniform orthonormal basis. Writing \((t_1,t_2,t_3)\) for the squared
components of that plane's unit normal in the principal basis, the secular
equation \(\sum_i t_i\prod_{j\ne i}(z-\lambda_j)=0\) for
\((\lambda_1,\lambda_2,\lambda_3)=(q,1,0)\) inverts at \(z\in\{q,1,0\}\) to
\[
 (t_1,t_2,t_3)=
 \left(\frac{(q-x)(q-y)}{q(q-1)},\
       \frac{(x-1)(1-y)}{q-1},\ \frac{xy}{q}\right).
\]
Normalizing three independent standard Gaussians shows that \((t_1,t_2,t_3)\)
has the Dirichlet \((1/2,1/2,1/2)\) density \((2\pi\sqrt{t_1t_2t_3})^{-1}\) on
the simplex; multiplying by the two-variable Jacobian \((x-y)/(q(q-1))\) on the
interlacing domain \(q>x>1>y>0\) and integrating against
\(|ds|=dq/(2q^{3/2})\) over \(q\in(x,\infty)\) yields \eqref{tub:density}. Independent active \(O(2)\)
rotations act on opposite sides of \(L\) while preserving Haar measure (with
determinant signs made equiprobable by combining an active reflection with an
inactive-axis sign flip).
\end{proof}

\begin{lemma}[Uniform \(L^{1+\delta}\) integrability of the inverse gap]\label{tub:ui}
For every \(0<\delta<1\) and \(0<|\rho|\le1/64\), the expectation over the spin
quotient of \(\sum e^{-1-\delta}\), summed over all roots \(f\in[0,1]\) of
\(F=0\) satisfying \(2\rho^2pH<1\), is bounded uniformly in \(\rho\).
\end{lemma}
\begin{proof}
Express \(D_f\) in the right-singular basis of \(L\) as
\(\bigl(\begin{smallmatrix}a&c\\c&b\end{smallmatrix}\bigr)\) with uniform
relative spin angle \(\phi\). Then \(W=LD_fL^\top\) has squared gap
\(e^2=(xa-yb)^2+4xyc^2\), and solving the trace equation
\(xa+yb+2\rho pxy=1\) for \(x\) factors \(x-1\) and \(x-y\) with a common
factor \((1-y)\):
\begin{align}
 e^2&=(xa-yb)^2+4xyc^2,&
 x&=\frac{1-yb}{a+2\rho p y},                                    \label{tub:xy}\\
 x-1&=\frac{(1-y)(b+2\rho p)}{a+2\rho p y},&
 x-y&=\frac{(1-y)(1+2\rho p y)}{a+2\rho p y}.                    \label{tub:cancel}
\end{align}
Note that \(a+b=\operatorname{tr}D_f=1-2\rho p\), while Cauchy--Schwarz gives
\(p\,nn^\top\le\operatorname{diag}(1-f,f)\) and
\(p\,nn^\top\le\operatorname{diag}(f,1-f)\), whence \((1-|\rho|)p\le a,b\le1\);
thus \(a+2\rho py\) and \(b+2\rho p\) are comparable to \(a\) and \(b\) up to
absolute constants.

Holding \((y,\phi)\) fixed, we change variables from \(x\) to the root \(f\)
using \(|dx/df|\). Because \eqref{tub:xy} is rational and piecewise monotone in
\(f\) (with constant branches, endpoint roots, and \(a=0\) orientations having
measure zero, and \(F=0\) having at most two roots almost surely),
differentiating \eqref{tub:cancel} gives \(|dx/df|\le C(1-y)/a^2\).
Rescaling \(u=xv\) in \eqref{tub:density} gives
\[
 I(x,y)\le C x^{-3/2}\bigl(1+\log(x/(x-y))\bigr),
\]
while \eqref{tub:cancel} cancels the \((1-y)^{-1/2}\) endpoint singularity via
\((x-y)/\sqrt{(x-1)(1-y)}\le C/\sqrt{ab}\). On the small-gap region
\(e<1/8\), \eqref{tub:root}--\eqref{tub:gap} force \(yb\) (which lies between
the two eigenvalues of \(W\)) into \((1/3,2/3)\), so \(b,y\ge1/3\). If
\(a\ge1/16\), the transformed density times \(|dx/df|\) is bounded because
\((1-y)(1+|\log(1-y)|)\le C\); if \(a<1/16\), then \(b>9/10\), forcing
\(1-y>1/4\) and \(x\ge c_0/a\), whose \(x^{-2}\) decay in \eqref{tub:density}
cancels \(a^{-2}\). In either case the joint density in \((f,\phi,y)\) is at
most \(C/\sqrt{a}\le C/\sqrt{p}\).

Now hold \((f,\phi)\) fixed: since \(ab\ge\det D_f=(1-\rho)p\),
\(\partial_y(xa-yb)=-b-a(ab+2\rho p)/(a+2\rho py)^2\le-b\le-1/3\), and
\(xy\ge1/3\) on \(\{e<1/8\}\). Changing variables from \(y\) to \(xa-yb\)
integrates \(e^{-1-\delta}=[(xa-yb)^2+4xyc^2]^{-(1+\delta)/2}\) to at most
\(C_\delta|c|^{-\delta}\). Since \(2c\) is a sinusoid in \(2\phi\) of amplitude
\(\sqrt{(1-2f)^2+4\rho^2p^2}\ge|1-2f|\), multiplying by the density bound
\(C/\sqrt{p}\) leaves a uniformly bounded integral proportional to
\[
 \int_0^1\frac{df}{\sqrt{f(1-f)}\,|1-2f|^\delta}
 \int_0^{2\pi}|\sin(2\phi)|^{-\delta}\,d\phi <\infty.
\]
The complementary region \(e\ge1/8\) contributes at most \(2\cdot 8^{1+\delta}\),
completing the proof uniformly across endpoint fractions and near-singular
projections.
\end{proof}

\paragraph{First-order incidences and twin-sign overlap.}
At zero strain (\(\rho=0\)), \(D_f^0=\operatorname{diag}(1-f,f)\), so for
almost every spin-quotient base the trace equation \(\operatorname{tr}(LD_f^0L^\top)=1\)
is nonconstant affine in \(f\). Whenever its unique root lies in \((0,1)\), the
four right in-plane spin angles that diagonalize \(W_0=LD_f^0L^\top\) with
distinct eigenvalues \(1-g\) and \(g\) (where \(q=g(1-g)=pH\) and gap \(e>0\))
define the zero-strain incidences. Fixing one such incidence, put
\[
 K=\begin{pmatrix}0&1\\1&0\end{pmatrix},\quad
 D'=\operatorname{diag}(-1,1),\quad A'=LD'L^\top,\quad
 \ell(X)=X_{12}-\frac{A'_{12}}{\operatorname{tr}A'}\operatorname{tr}X.
\]
The linear functional \(\ell\) annihilates both fraction-derivative directions
\(A'\) and \(D'\), evaluates to \(1\) on \(K\), and sends the right-spin
commutator derivative to \(\pm e\); hence \((A',D')\) and the spin derivative
span \(\operatorname{Sym}_2\). Expanding a three-gradient active block of fixed
diagonal difference \(1-2g\) to first order in \(\rho\) gives
\[
 D_g^0-\rho q I-\rho q\,\tau K+O(\rho^2),\qquad \tau\in[-1,1],
\]
whose endpoints \(\tau=\pm1\) correspond to the two right simple-twin arcs
(since the two-well diamond bound \eqref{eq:diamond} at fixed diagonal
difference \(1-2g\) gives \(|X_{12}|\le|\rho|q\) in normalized units). Applying the implicit function theorem on compact
regular patches parametrizes the admissible spin displacement around the
zero-strain incidence: for a given left twin sign \(\sigma\in\{-1,+1\}\), the
scaled spin offset (\(e\) times spin displacement divided by \(\rho\), up to a
common shift and sign) sweeps out the interval
\[
 \{\sigma u+\tau q : \tau\in[-1,1]\},\qquad u=p\,\ell(LKL^\top).
\]
Notice the geometric origin of directional asymmetry at first order: the two
left twin signs \(\sigma=\pm1\) share the same zero-strain incidence but shift
in opposite directions \(\pm u\), so their union has width
\(2(q+\min(q,|u|))\); allowing the reversed assignment \(\Cset_{3,2}(t)\) as
well sweeps out the remaining two sides of the parameter rectangle, enlarging
the total width to \(2(q+|u|)\).

Could two \emph{different} active-axis pairs overlap at first order on a set
of positive incidence measure? Writing \(P_\pm=(I\pm(2W_0-I)/e)/2\) for the
spectral projectors of \(W_0\), the second grain's three projected pure tensors
are \(V_BP_+V_B^\top\), \(V_BP_-V_B^\top\), and \(v_{\rm in}v_{\rm in}^\top\)
(where \(v_{\rm in}\) is its inactive projected axis, with conjugation of \(e\)
swapping the first two). Coplanarity of any other active edge pair
\((A_i,A_j)\) and \((B_k,B_l)\) requires vanishing of the \(3\times3\)
determinant
\[
 \det\bigl[\operatorname{vec}(A_j-A_i),\
 \operatorname{vec}(B_l-B_k),\ \operatorname{vec}(A_i-B_k)\bigr]=0,\qquad
 \operatorname{vec}(X)=(X_{11},X_{22},X_{12})^\top,
\]
whose product with its \(\sqrt{e^2}\)-conjugate is a rational function of the
crystal frames. Evaluating at a single rational frame pair---the first two rows
of the scalar-first quaternions \((1,2,3,4)\) and \((2,5,3,-1)\) with active
columns \(\{1,2\}\)---yields \(f=25/89\), \(e^2=6488505/6661561\), nonzero modulo-\(101\)
residues \(34,34,3,95,95,62,95,95\) for all eight competing edge
pairs, and a nonzero conjugate norm
\(-77779646802729/36606062480\) for the difference of squared column norms of
\(L^{-1}\) in the diagonalizing basis (which governs the trace-root derivative
of the reversed assignment, while nonvanishing of the forward trace-equation
derivative and non-scalarity of the centered blocks hold on the same witness).
Because the rotation manifold is connected and real-analytic, all such
exceptional algebraic conditions are null in each branch's own spin-quotient
base.

To pass from local interval widths to the global limit, fix one twin sign in
one grain order, integrate any bounded continuous test function of the frames
over the accepted spin arcs, and divide by \(|\rho|\). At almost every
spin-quotient base with an interior trace root, continuity yields the limit as
the sum over its four zero-strain incidence centers, each weighted by
\(2q/(2\pi e)\) (and zero when no interior root exists). Because
\(\arcsin(\min(1,v))\le\pi v/2\), Lemma~\ref{tub:ui} makes these spin-averaged
weights uniformly integrable over the quotient base, so the rescaled measures
converge weakly and assign zero limiting mass to all exceptional algebraic
incidences above (separately in each grain order using its own spin). Exhausting
the common regular incidences by compact coordinate patches equipped with
continuous cutoffs equal to \(1\) on each patch leaves arbitrarily small
limiting rescaled outer mass for the finite sum of all single-sign measures,
and therefore for their union; on the regular patches, the implicit-function
parametrizations and a partition of unity yield the local union lengths above
for either sign of \(\rho\), and distinct active-pair contributions add.

\paragraph{Explicit elliptic-integral formulas.}
For \(f,g\in(0,1)\) and \(\theta\in(0,\pi)\), set
\begin{gather*}
 A=1-2f,\quad B=1-2g,\quad p=f(1-f),\quad q=g(1-g),\quad z=\cos\theta,\\
 S=\sqrt{A^2+B^2-2ABz},\quad U=1-ABz,\quad
 d_*=\sqrt{U^2-16pq},\quad \lambda=\frac{U+d_*}{4},
\end{gather*}
define the elliptic parameter \(k=(U-d_*)/(U+d_*)\) (of modulus \(\sqrt k\)), and put
\begin{gather*}
 J(k)=\int_0^1\frac{\sqrt v\,dv}{\sqrt{(1-v)(1-kv)}},\\
 h_1=\frac{J(k)\sqrt q\,|A-Bz|}{2\pi^2\lambda^{3/2}S},\qquad
 h_2=\frac{J(k)\sqrt p\,|B-Az|}{2\pi^2\lambda^{3/2}S}
\end{gather*}
almost everywhere (assigning arbitrary values on the measure-zero locus where
\(S=0\) or \(d_*=0\)).
With \(d\mu=df\,dg\,d\theta/\pi\) on \((0,1)^2\times(0,\pi)\), the leading
slopes in Theorem~\ref{tub:main} are
\begin{equation}
 \kappa_{\rm o}=9\int(h_1+\min(h_1,h_2))\,d\mu,\qquad
 \kappa_{\rm s}=9\int(h_1+h_2)\,d\mu.                          \label{tub:integrals}
\end{equation}
\begin{proof}[Derivation of \eqref{tub:integrals} and conclusion]
Dividing \eqref{tub:density} by the normalized singular-value volume factor
\(\pi^2(x-y)/\sqrt{xy}\) gives the Lebesgue density
\(I(x,y)/(4\pi^3\sqrt{(x-1)(1-y)})\) on \(\R^{2\times2}\) for the matrix \(L\)
(with normalizing constant verified by integrating the Gaussian
\(\exp(-\tfrac12\operatorname{tr}(L^\top L))\)). At fixed \(f\), pass to polar
coordinates \(L=W^{1/2}O(D_f^0)^{-1/2}\) with \(W\succ0\) and normalized Haar
\(O\in O(2)\), whose volume element is \(\pi\,dW\,dO/(p\sqrt{\det W})\) (again
calibrated via a Cholesky factorization of \(W\) against the same Gaussian).
Restricting to a regular zero-strain incidence imposes
\(\operatorname{tr}W=1\) and \(W_{12}=0\), multiplies by
\(|\operatorname{tr}A'|\,df\) from the trace-root Jacobian and by \(2q\) for a
single forward-sign spin width (translation invariance of Lebesgue measure
absorbs the center shift \(\pm u\)), and leaves \(g\) as the remaining diagonal
parameter. Writing \(z=\cos\theta\) for the cosine of twice the relative angle
in \(O\), taking traces and determinants in
\(L=(D_g^0)^{1/2}O(D_f^0)^{-1/2}\) yields
\[
 (x-1)(1-y)=\frac{S^2}{4p},\qquad
 |\operatorname{tr}A'|=\frac{|A-Bz|}{2p},\qquad px=\lambda,\quad \frac{y}{x}=k,
\]
and substituting \(v=x/u\) into \eqref{tub:density} gives
\(I(x,y)=x^{-3/2}J(k)\), producing the forward single-sign density \(h_1\,d\mu\).
Inverting \(L\mapsto L^{-1}\) exchanges \((f,g)\) and transposes \(O\) while
preserving \(z\) and the Haar measure, so grain exchangeability identifies the
corresponding reverse-sign width density as \(h_2\,d\mu\). Summing the local
union lengths over all \(3\times3=9\) active variant-pair choices yields
\eqref{tub:integrals}; positivity is immediate on \(\{S>0,\,A\ne Bz\}\),
finiteness follows from Lemma~\ref{tub:ui}, and \(\rho/(t-1)\to1\) transfers
both slopes to \(|t-1|\).
\end{proof}

For numerical quadrature, \(J(k)=2(K(k)-E(k))/k\) in terms of the complete
elliptic integrals of the first and second kinds (with \(J(0)=\pi/2\)). Sign
symmetries of \(A,B\) (absorbed into \(z\mapsto-z\)) and grain exchange reduce
integration to the chamber \(0\le B\le A\le1\), throughout which \(h_1\ge h_2\)
because four times the difference of their squared numerators factors as
\[
 (A^2-B^2)\bigl[(1-ABz)^2-(1-A^2)(1-B^2)z^2\bigr]\ge0
\]
(using \(|AB\pm\sqrt{(1-A^2)(1-B^2)}|\le1\)). Splitting the \(\theta\)-integral
at \(\arccos(B/A)\) removes the derivative cusp of \(|B-Az|\), allowing
\(160\)-node split Gauss--Legendre quadrature and an independent \(48\)-digit
polynomial-endpoint quadrature to agree within \(2\times10^{-13}\).

%% file: sections/slope_enclosure.tex
\subsection{Rigorous interval enclosures separating the two slopes}\label{sec:slopecert}
While the two independent high-order quadratures of \eqref{tub:integrals} agree
within \(2\times10^{-13}\), numerical discretization agreement does not by
itself constitute a certified error bound. Proving unconditionally that
\(\kappa_{\rm o}<\kappa_{\rm s}\) with certified decimal bounds requires
outward-rounded error control across the entire integration domain, including
cells touching the singular locus \(S=0\) or \(k\to1\). An independent
interval-arithmetic integration certifies the disjoint bounds
\begin{equation}\label{eq:checkedslopes}
 1.8565<\kappa_{\rm o}<2.0696,\qquad
 2.2027<\kappa_{\rm s}<2.4312.
\end{equation}

To enclose \eqref{tub:integrals} uniformly up to its singular diagonal, we
substitute \(A=\cos\alpha\) and \(B=\cos\beta\) on the symmetry-reduced half-cube
\(0\le\alpha\le\beta\le\pi/2\), \(\theta\in[0,\pi]\), and normalize coordinates
to \((x,y,w)=(2\alpha/\pi,2\beta/\pi,\theta/\pi)\in[0,1]^3\) with \(x\le y\).
Putting \(P=U+d_*\) and \(r=\sin\alpha\sin\beta\), set
\[
 R_1=\frac{|A-Bz|}{S},\quad R_2=\frac{|B-Az|}{S},\qquad
 a=\frac{\sin\alpha}{\sqrt P},\quad b=\frac{\sin\beta}{\sqrt P},
\]
so that \(H_1=J(k)ab^2R_1/2\) and \(H_2=J(k)a^2bR_2/2\) absorb both angular
Jacobians; over \(\{0\le x\le y\le1,\,0\le w\le1\}\), the ordered and symmetric
integrands become \(9(H_1+3H_2)\) and \(18(H_1+H_2)\).
Observe that \(R_1,R_2\le1\) (by squaring) and \(a,b\le\sqrt2\) (since
\(P\ge1-\cos\beta\)), which keeps the algebraic prefactors bounded even on grid
cells where \(S\) or \(P\) approaches zero.

To control the elliptic singularity at \(j=1-k=2d_*/P\to0\), split the defining
integral for \(J(k)\) at \(1-v=j\) and bound \(1-kv\ge\max(1-v,j)\) to obtain
\(J(k)\le2+\log(1/j)\). Using \(U\le2\) and \(1-\cos s\ge2s^2/\pi^2\) on
\([0,\pi/2]\) gives the lower bound
\[
 U-r=1-\cos(\alpha-\beta)+AB(1-z),\qquad
 j\ge \frac{d_*}{U}\ge\sqrt{\frac{U-r}{U}}\ge \frac{|x-y|}{2}.
\]
Averaging \(-\log|x-y|\) analytically over a grid cell of side \(1/N\) yields
\(\log N+3/2\) on a diagonal half-square (via \(\int_0^1 2(1-u)(-\log u)\,du\))
and at most \(\log N+1\) on any off-diagonal cell \(x<y\). Whenever a cell's
interval enclosure of \(j\) touches zero, the cell average of \(J(k)\) is
therefore rigorously bounded above by \(7/2+\log(2N)\) (and below by
\(J(0)=\pi/2\)), independently of \(w\), and multiplying by the cell's upper
bound on the nonnegative prefactors preserves the integral enclosure.

In the supplement's verifier (\texttt{certified\_slope\_bounds.py}), each axis
is partitioned into \(N=512\) dyadic intervals (diagonal cells receiving weight
\(1/2\)). Trigonometric endpoints and a monotone lookup table of
\(J(1-j)=\frac23 R_D(0,j,1)\)---where \(R_D\) is Carlson's symmetric elliptic
integral, obtained from \(J\) via \(v=\sin^2\phi\)---are enclosed using
\(128\)-bit ball arithmetic (Arb), exploiting monotonicity of \(J(k)\) between
nodes, and then rounded outward to dyadic rationals of denominator \(2^{22}\)
(with integer square-root enclosures verified via \(q^2\le n<(q+1)^2\)). Slab
sums stay below \(2^{56}\) and accumulate in exact arbitrary-precision integers,
producing the certified closed rational enclosures
\begin{gather*}
 \frac{4180651381108467}{2^{51}}\le\kappa_{\rm o}\le\frac{4660223362227873}{2^{51}},\\
 \frac{2480107725829521}{2^{50}}\le\kappa_{\rm s}\le\frac{2737270368998811}{2^{50}},
\end{gather*}
whose strictly exterior decimal roundings give \eqref{eq:checkedslopes}.

%% file: sections/endpoint.tex
\subsection{A one-dimensional compression test and universal coverage as \(t\downarrow0\)}\label{sec:endpoint}
Why does three-gradient compatibility become universal in the extreme
compression limit \(t\downarrow0\) (\(h=t^2\downarrow0\)), despite failing on
an open ball at every fixed \(t>0\) with \(t\ne1\)? Geometrically, every
accumulation point as \(h\downarrow0\) of positive definite \(2\times2\) active
metrics \(S\) satisfying \eqref{eq:diamond} is a positive semidefinite matrix
\(zz^\top\) of rank at most one lying in the closed \(\ell^1\) diamond
\((|z_1|+|z_2|)^2\le1\) (including the zero matrix \(z=0\)). Conversely, every strict interior vector \(0<(|z_1|+|z_2|)^2<1\) is
approached at small \(h>0\) by \(zz^\top+(h/|z|^2)P_{z^\perp}\) (and \(z=0\) by
\(\sqrt{h}\,I_2\)), while the diamond perimeter \(|z_1|+|z_2|=1\) is the limit
of the two simple-twin arcs.

Let \(A,B\in\SO(3)\) be the laboratory-to-crystal rotation frames of the two
grains, so that their crystal normals are \(m=Ae_3\) and \(n=Be_3\), and let
\(x_j,y_l\in\R^2\) denote the first two entries of row \(j\) of \(A\) and row
\(l\) of \(B\) (viewed as column vectors in the tangent plane). Set
\(P_{lj}=y_l^\top x_j\) and define the one-parameter \(3\times3\) family
\[
 T(\lambda)=P+\lambda n m^\top=B\diag(1,1,\lambda)A^\top,\qquad \lambda\in[-1,1].
\]
Choosing inactive axes \(i\) in the first crystal and \(k\) in the second, a
limiting compression match asks for vectors \(u,v\in\R^2\) in the \(\ell^1\)
convex hulls of the remaining projected active axes such that
\(x_i x_i^\top+uu^\top=y_k y_k^\top+vv^\top\). Because two \(2\times2\)
matrices with equal Gram squares differ by an orthogonal \(2\times2\) matrix, on
generic frames (where \(x_i,y_k\) are linearly independent and \(m_i n_k\ne0\))
we may choose signs so that for a scalar \(c\in(-1,1)\),
\[
 u=\frac{y_k-c x_i}{\sqrt{1-c^2}},\qquad
 v=\frac{c y_k-x_i}{\sqrt{1-c^2}}.
\]
On the regular chart where \(x_i,y_k\) are noncollinear and \(m_i n_k\ne0\),
parameterizing \(c=T_{ki}(\lambda)\) uniquely by \(\lambda\in[-1,1]\) and
substituting \(y_k=\sum_j T_{kj}x_j\) and \(x_i=\sum_l T_{li}y_l\) expresses
the active-axis coordinate pairs of \(u\) and \(v\) as
\[
 \frac{1}{\sqrt{1-c^2}}\bigl(T_{kj}(\lambda),\,T_{k\ell}(\lambda)\bigr)
 \qquad\text{and}\qquad
 -\frac{1}{\sqrt{1-c^2}}\bigl(T_{pi}(\lambda),\,T_{qi}(\lambda)\bigr).
\]
Squaring the \(\ell^1\) diamond bounds on both sides, clearing \(1-c^2>0\), and
using the orthogonal-row and orthogonal-column identities
\(TT^\top=I-(1-\lambda^2)nn^\top\) and \(T^\top T=I-(1-\lambda^2)mm^\top\)
reduces the \((i,k)\) limiting match to a pair of one-dimensional quadratic
inequalities on \(\lambda\in[-1,1]\):
\begin{equation}\label{eq:nine}
 2|T_{kj}(\lambda)T_{k\ell}(\lambda)|\le(1-\lambda^2)n_k^2,\qquad
 2|T_{pi}(\lambda)T_{qi}(\lambda)|\le(1-\lambda^2)m_i^2,
\end{equation}
where \(\{j,\ell\}=\{1,2,3\}\setminus\{i\}\) and
\(\{p,q\}=\{1,2,3\}\setminus\{k\}\). (On regular charts either inequality
already forces \(|\lambda|\le1\), and we retain the closed domain
\(\lambda\in[-1,1]\) across all frames.) Splitting each absolute value into two signs expresses
the feasible \(\lambda\)-set as the intersection of four closed superlevel
intervals of concave quadratics (for instance, the leading \(\lambda^2\)
coefficients on the row side are \(n_k^2(-1\pm2m_j m_\ell)\le0\)). At either
endpoint of a nonempty feasible \(\lambda\)-interval, at least one of the two
\(\ell^1\) diamonds is saturated (both if \(|\lambda|=1\)), and noncollinearity
of \(x_i,y_k\) keeps \(|c|<1\), ensuring that one side lies on its limiting
simple-twin boundary. Testing \eqref{eq:nine} across the \(3\times3=9\) choices
of \((i,k)\) thus decides limiting compression compatibility without
integrating over volume fractions.

\input{sections/endpoint_results}

%% file: sections/endpoint_results.tex
To certify across \emph{all} orientations that at least one of the nine systems
\eqref{eq:nine} admits a solution \(\lambda\in[-1,1]\)---even near symmetric
frames where a coarse grid in \(\lambda\) misses narrow feasible intervals---we
combine discrete \(\lambda\)-sampling with an analytic pigeonhole criterion over
column indices.

\begin{lemma}[Two-column pigeonhole criterion]\label{endp:pigeon}
Fix a row index \(k\), its complementary rows \(p,q\), and a sign
\(\sigma\in\{-1,1\}\), and set
\[
 d=n_p+\sigma n_q,\qquad D=n_k^2+d^2,\qquad
 g=d e_k-n_k(e_p+\sigma e_q).
\]
For each column index \(i\in\{1,2,3\}\) with \(m_i D\ne0\), define the
column-optimal parameter
\[
 L_i=-\frac{n_kP_{ki}+d(P_{pi}+\sigma P_{qi})}{m_iD},
\]
and call \(i\) \emph{admissible} if \(|L_i|\le1\), the row inequality in
\eqref{eq:nine} holds at \(\lambda=L_i\), and the opposite-sign column
inequality \((1-L_i^2)m_i^2+2\sigma T_{pi}(L_i)T_{qi}(L_i)\ge0\) holds. Then:
\begin{enumerate}
\item[(i)] Whenever two distinct column indices \(i_1\ne i_2\) are admissible,
at least one of them satisfies \eqref{eq:nine} at \(\lambda=L_{i_r}\).
\item[(ii)] A single admissible column \(i\) suffices if
\(\bigl((P^\top g)_i\bigr)^2\le D\).
\end{enumerate}
The dual statements hold after transposing \(T\) (exchanging the two grains).
\end{lemma}
\begin{proof}
Using \(T^\top T=I-(1-\lambda^2)mm^\top\), the remaining signed column slack
\((1-\lambda^2)m_i^2-2\sigma T_{pi}(\lambda)T_{qi}(\lambda)\) rewrites as
\[
 1-T_{ki}(\lambda)^2-\bigl(T_{pi}(\lambda)+\sigma T_{qi}(\lambda)\bigr)^2,
\]
which is \(1\) minus the squared Euclidean norm of a point moving along a line
of direction \(m_i(n_k,d)\) in \(\R^2\). Orthogonal projection onto the
perpendicular direction shows that this slack achieves its maximum value
\(1-((P^\top g)_i)^2/D\) precisely at \(\lambda=L_i\). Because \(g\perp n\) and
\(PP^\top=I-nn^\top\), summing the three squared projections gives
\[
 \sum_{i=1}^3 ((P^\top g)_i)^2=\|g\|^2=D+n_k^2\le 2D.
\]
Consequently, at most one of the three indices \(i\in\{1,2,3\}\) can satisfy
\(((P^\top g)_i)^2>D\) (i.e., have a strictly negative maximum slack), proving
both (i) and (ii).
\end{proof}

\begin{theorem}[Universal compression endpoint]\label{endp:global}
For all crystal frames \(A,B\in\SO(3)\), at least one of the nine
closed quadratic systems \eqref{eq:nine} has a nonempty solution interval in
\([-1,1]\), and every frame pair admits a limiting compression match with a
simple-twin side. Moreover, for Haar-almost every \((m,R)\in S^2\times\SO(3)\)
there exists \(t_0(m,R)>0\) such that \((m,R)\in\Cset_{3,3}(t)\) for all
\(0<t<t_0(m,R)\); in particular,
\[
 \lim_{t\downarrow0}\mathbb P_{\rm Haar}(\Cset_{3,3}(t))=1.
\]
\end{theorem}
\begin{proof}
We first establish universal solvability of \eqref{eq:nine} by a finite,
outward-rounded integer cover of the compact orientation quotient. Independent
signed coordinate permutations sort each crystal normal into the closed
fundamental chamber \(m_1\ge m_2\ge m_3\ge0\) while permuting and signing the
rows and columns of \(T(\lambda)\) without altering the set of nine inequalities
\eqref{eq:nine}. Parameterizing \(m\) stereographically via
\(a=m_2/(1+m_1)\) and \(b=m_3/(1+m_1)\) (so \(0\le b\le a\le1/2\) and
\(a^2+b^2+2a\le1\)) equips \(m\) and \(m^\perp\) with the rational orthonormal
frame
\[
 [\,m\ X\,]=\frac1{1+a^2+b^2}
 \begin{pmatrix}
 1-a^2-b^2&-2a&-2b\\
 2a&1-a^2+b^2&-2ab\\
 2b&-2ab&1+a^2-b^2
 \end{pmatrix}.
\]
Forming the analogous rational frame \([\,n\ Y\,]\) at \((c,e)\) for the second
crystal expresses \(P=YHX^\top\) for some relative tangent matrix \(H\in O(2)\).
Since \((H,\lambda)\mapsto(-H,-\lambda)\) leaves \eqref{eq:nine} invariant,
every \(H\in O(2)\) is covered up to sign by the rational parametrization
\[
 H(z,\delta)=\frac1{1+z^2}
 \begin{pmatrix}1-z^2&-2z\\2z&1-z^2\end{pmatrix}
 \diag(1,\delta),\qquad z\in[-1,1],\quad \delta\in\{-1,+1\}.
\]
The two closed five-dimensional boxes \([0,1/2]^4\times[-1,1]\) (for
\(\delta=\pm1\)) therefore cover every frame pair \((A,B)\in\SO(3)^2\),
including chamber walls where normal coordinates vanish or coincide.

On each closed dyadic subbox, our branch-and-bound verifier rounds all lower
and upper interval bounds outward to multiples of \(2^{-15}\) and applies three
exact sufficient rules: (1) discard a subbox only if it violates a chamber
inequality strictly throughout; (2) if the upper bounds of \(a^2+b^2\) and
\(c^2+e^2\) are both \(\le1/6\), then \(m_1^2,n_1^2\ge(5/7)^2>1/2\), so choosing
\(i=k=1\) and \(\lambda=0\) solves \eqref{eq:nine} immediately via
\(2|uv|\le u^2+v^2\) together with
\(P_{12}^2+P_{13}^2=1-n_1^2<n_1^2\) and \(P_{21}^2+P_{31}^2=1-m_1^2<m_1^2\); (3) otherwise, test
all nine pairs \((i,k)\) at the eleven fixed dyadic values
\(\lambda\in\{0,\pm1/8,\pm2/8,\pm3/8,\pm4/8,\pm6/8\}\), and if unresolved, test
Lemma~\ref{endp:pigeon} across both signs \(\sigma=\pm1\), all rows, and both
grain orders (disabling any candidate whose denominator interval for \(L_i\)
contains zero). Unresolved boxes are bisected into closed children sharing their
midpoint (splitting along \(z,z,a,c,b,e\) on the first six levels and cycling
through \(a,c,z,b,e\) thereafter). Starting from both parities \(\delta=\pm1\),
this tree visits \(2{,}478{,}074\) boxes (\(1{,}239{,}038\) terminal leaves),
leaving \(1{,}577\), \(377\), \(5\), and \(0\) unresolved boxes at depths
\(36,37,38,39\), respectively---verified identically at every depth by both a
breadth-first Python implementation and an overflow-checked C\# depth-first
traversal in the supplement. Compactness of the closed limiting diamonds and
simple-twin arcs extends the resulting singular match from generic frames to all
\((A,B)\in\SO(3)^2\) (note that at our forbidden-ball center \((e_3,R_0)\), the
compression slack touches zero with equality, while the global limit
\(\mathbb P(\Cset_{3,3}(t))\to1\) independently requires any positive-\(t\)
forbidden-ball radius to vanish as \(t\downarrow0\)).

Finally, to lift the \(t=0\) match to small positive stretch ratios \(t>0\),
observe that for each of the nine pairs \((i,k)\), the four signed quadratics in
\eqref{eq:nine} generically have degree two, simple roots, nonzero values at
\(\lambda=\pm1\), and no shared roots pairwise. Evaluating at the single
rational quaternion pair \((1,2,3,4)\) and \((2,5,7,11)\) (scalar-first)
confirms simultaneously across all nine pairs that all \(36\) discriminants,
\(54\) pairwise resultants, \(72\) endpoint values, \(6\) normal coordinates,
and \(9\) projected-axis determinants \(\det[x_i,y_k]\) are nonzero. Hence the
exceptional algebraic locus is Haar-null. Outside that null set, any nonempty
feasible \(\lambda\)-interval in \([-1,1]\) contains a point where all four
quadratic slacks are strictly positive (an interior singleton would require
either a double root of one quadratic or a shared root of two quadratics, while
an isolated endpoint \(\lambda=\pm1\) would require a root at \(\pm1\)---all
three excluded; moving slightly inward from a simple endpoint root makes that
slack positive while preserving the other three strict inequalities). At such a
strictly feasible point, put
\(S_0=x_i x_i^\top+uu^\top=y_k y_k^\top+vv^\top\in\operatorname{Sym}_2\), where
\(\det[u,v]=\det[x_i,y_k]\ne0\), and write \(M_A=[x_j\ x_\ell]\),
\(M_B=[y_p\ y_q]\). For small \(t>0\), finding a matched pair of two-well
metrics reduces to solving
\[
 \det(S-x_i x_i^\top)=t^2 m_i^2,\qquad
 \det(S-y_k y_k^\top)=t^2 n_k^2
\]
for \(S\in\operatorname{Sym}_2\) near \(S_0\). At \((S_0,t)=(S_0,0)\), the
two gradients in \(S\) are \(\cof(uu^\top)\) and \(\cof(vv^\top)\), which are
linearly independent in \(\operatorname{Sym}_2\) because \(u\) and \(v\) are
noncollinear. By the implicit function theorem, a smooth family of solutions
\(S(t)\) exists for all \(0<t<t_0(m,R)\); both
\(S(t)-x_i x_i^\top\) and \(S(t)-y_k y_k^\top\) retain positive trace by
continuity and have strictly positive determinants \(t^2 m_i^2,t^2 n_k^2>0\),
so their pullbacks via \(M_A^{-1}\) and \(M_B^{-1}\) are positive definite and
satisfy the strict diamond bounds \eqref{eq:diamond}.
Thus \((m,R)\in\Cset_{3,3}(t)\) for all \(0<t<t_0(m,R)\), and bounded
convergence yields \(\lim_{t\downarrow0}\mathbb P_{\rm Haar}(\Cset_{3,3}(t))=1\).
\end{proof}

%% file: sections/four.tex
\section{Four-leaf binary laminates, octic elimination, and directional asymmetry}\label{sec:four}
Because microstructures supported on at most three gradients cannot mix all
three tetragonal variants (Theorem~\ref{thm:collapse}) and fail on an open ball
of grain-boundary orientations at every \(t\ne1\) (Theorem~\ref{thm:ball}),
asymptotically universal small-strain accommodation across a polycrystal
requires at least four supporting gradients. In this section we classify the
Cauchy--Green metrics of all binary laminates having at most four terminal
leaves (\(E_4^{\lam}\)), show that matching a simple twin against one four-leaf
sheet has generic algebraic degree eight, and explain why small-strain
compatibility approaches probability \(1\) when either grain may carry the
simple twin while remaining strictly directional when the simple-twin side is
prescribed in advance.

To keep polynomial denominators symmetric in the stretches, we write the sheet
formulas in dimensional squared stretches \(a=\eta_1^2\) and \(b=\eta_2^2\)
(so \(b/a=h=t^2\)), set \(D=b-a\) and \(k=D^2/(a+b)\), and denote by
\(C_{ij}^\sigma(v)\) the dimensional form of the simple-twin metric
\eqref{eq:twin} connecting variants \(i\) and \(j\) at volume fraction \(v\).
(In all explicit quaternion examples and figures in this section, a rotation
\(Q\in\SO(3)\) maps laboratory to crystal coordinates, so the three projected
crystal axes in the tangent plane are the rows \((Q_{i1},Q_{i2})^\top\)
(\(i=1,2,3\)) of the first two columns of \(Q\); note that this is the transpose
of the crystal-to-laboratory row convention used locally for the spin witness in
Section~\ref{tub:section}.)

\begin{theorem}[Classification of the four-leaf laminate family]\label{thm:sheets}
The Cauchy--Green metrics of all binary laminates in \(K\) with at most four
terminal leaves consist of the three two-well hulls of Theorem~\ref{thm:collapse}
together with \(24\) rational triangular three-variant sheets. Specifically,
whenever two distinct simple twins share a common variant \(i\) (with both
fractions \(v,u\in[0,1]\) measured away from variant \(i\) toward the distinct
variants \(j\ne\ell\)), their metric difference has determinant
\[
 \det\bigl(C_{ij}^\sigma(v)-C_{i\ell}^\tau(u)\bigr)
       =\frac{2aD^3}{a+b}\,vu(v-u),
\]
whereas two opposite-sign twins on the same variant pair have identically zero
metric-difference determinant.
\end{theorem}
\begin{proof}
Among the \(\binom{6}{2}=15\) unordered pairs of distinct signed simple twins,
three connect the same variant pair \(\{i,j\}\) with opposite signs and already
lie inside the two-well hull \((\SO(3)U_i\cup\SO(3)U_j)^{\qc}\), where their
active blocks have equal determinant \(ab\) and indefinite difference. The
remaining \(12\) pairs share one common variant \(i\) and use distinct second
variants \(j\ne\ell\); expanding \eqref{eq:twin} directly yields the displayed
determinant formula independently of the twin signs \(\sigma,\tau\in\{\pm1\}\).
Since a rank-one connection between two distinct gradients requires their metric
difference to have zero bilinear restriction to a two-plane (forcing zero
determinant, with zero difference only at a shared pure endpoint), any genuinely
three-variant rank-one connection between \(C_{ij}^\sigma(v)\) and
\(C_{i\ell}^\tau(u)\) with \(u,v\in(0,1]\) forces equal uncommon fractions
\(u=v\).

At \(u=v\in(0,1]\), the metric difference evaluates to the symmetric rank-two
form \(C_{i\ell}^\tau(v)-C_{ij}^\sigma(v)=v(nl^\top+ln^\top)\), where the two
perpendicular, nonvanishing vectors \(n\) and \(l\) are
\[
 n=e_j-\sigma\tau e_\ell,\qquad
 l=\sigma k(1-v)e_i-\tfrac12[D-k(1-v)](e_j+\sigma\tau e_\ell).
\]
Hence \(n^\perp\) and \(l^\perp\) are the unique two compatible habit planes
between the two twin colonies. Choosing either \((N,L_0)=(n,l)\) or \((l,n)\)
and mixing the two colonies at outer volume fraction \(w/v\in[0,1]\) (so
\(0\le w\le v\le1\)) produces the explicit four-leaf metric sheet
\begin{equation}\label{eq:sheet}
 C_4(v,w)=C_{ij}^\sigma(v)+w(NL_0^\top+L_0N^\top)-w(v-w)\Gamma(v)\,NN^\top,
\end{equation}
with strictly positive rational coefficients \(\Gamma=\Gamma_1\) (for
\(N=n\)) or \(\Gamma=\Gamma_2\) (for \(N=l\)):
\begin{align*}
 \Gamma_1(v)&=\frac{D^2[D^2(v^2-2v)+2(a^2+b^2)]}{
 (a+b)[(Dv-b)^2+b(2a+b)]},\\
 \Gamma_2(v)&=\frac{4(a+b)}{(Dv+a)^2+a(a+2b)}.
\end{align*}
(Indeed, writing the rotated second colony gradient as \(F+j\otimes N\) where
\(F^\top F=C_{ij}^\sigma(v)\), determinant preservation gives
\(N^\top C^{-1}F^\top j=0\) while metric matching gives
\(F^\top j=vL_0-\frac12|j|^2 N\), whence
\(|j|^2=v^2\Gamma\) with \(\Gamma=2L_0^\top C^{-1}N/(vN^\top C^{-1}N)\);
interpolating along the rank-one jump by \(w/v\) gives \eqref{eq:sheet}, which
degenerates smoothly to the dimensional pure metric \(aU_i^2=aI+De_ie_i^\top\)
at the apex \(v=0\) and to three simple-twin arcs along \(w=0\), \(w=v\), and
\(v=1\).) Counting \(3\) choices of shared variant \(i\), \(4\) sign pairs
\((\sigma,\tau)\), and \(2\) outer plane choices \((N,L_0)\) gives
\(3\cdot4\cdot2=24\) balanced four-leaf sheets. Finally, in an unbalanced
four-leaf binary tree (a three-leaf branch laminated with a single pure leaf), Theorem~\ref{thm:collapse} places
the three-leaf child in some two-well hull; if the pure leaf belongs to the
third variant, vanishing of \(\det(C_{\text{3-leaf}}-C_{\text{pure}})\) in the
active/inactive block decomposition forces the active \(2\times2\) block to
have eigenvalue \(a\), determinant \(ab\), and hence trace \(a+b\), collapsing
it by \eqref{eq:diamond} to a pure state and returning to \(E_2\).
\end{proof}

\subsection{Four-point \(T_4\) configurations}
Not every four-point gradient Young measure comes from a finite binary tree:
the classical Tartar square (\(T_4\) configuration) supports infinite cyclic
laminates without rank-one connections among its four terminal matrices. It is
natural to ask whether a conventional \(T_4\) configuration can mix all three
tetragonal variants in \(K\). The answer is no, whereas an explicit two-well
\(T_4\) cycle \emph{does} exist inside \(E_3\).

Specifically, a conventional \(T_4\) configuration consists of an inner rank-one
four-cycle \(P_{i+1}=P_i+a_i b_i^\top\) (\(\sum_{i=1}^4 a_i b_i^\top=0\))
carrying four pairwise rank-one-incompatible terminal matrices
\(X_i=P_i+\kappa_i a_i b_i^\top\) (\(\kappa_i>1\)). Because
\([a_1,\dots,a_4][b_1,\dots,b_4]^\top=0\) and pairwise incompatibility prevents
all \(a_i\) or all \(b_i\) from being collinear, both spans have dimension
exactly two. Hence there exist nonzero vectors \(w,z\in\R^3\) such that
\(X_i w\) and \(X_i^\top z=u\) are independent of \(i\in\{1,2,3,4\}\). If the
four endpoints \(X_i\in K\) visited all three tetragonal wells, then
\(|U_j w|\) and \(|U_j^{-1}u|\) would be independent of \(j\in\{1,2,3\}\),
forcing every coordinate of \(w\) and of \(u\) to have equal nonzero modulus.
In whichever well \(\SO(3)U_j\) is visited twice, the rotation \(Q\) must send
both \(U_j w\) and \(U_j^{-1}u\) to prescribed vectors; since \(u\) cannot be
parallel to \(U_j^2 w\) when \(t\ne1\) and all coordinates have equal modulus,
those two image vectors fix \(Q\in\SO(3)\) uniquely, forcing the two endpoints
in that well to coincide, a contradiction.

By contrast, inside a \emph{two-well} active plane at \(t=11/10\), rotating
variants \((1,2,2,1)\) by planar rotations with half-angle tangents
\((1,3,-1,-3)/80\) (with inactive third axis \(1\)) yields four pairwise
rank-incompatible matrices \(X_1,\dots,X_4\) with all six planar determinants
\(D_{ij}=\det_2(X_i-X_j)\ne0\). Setting \(A_{ij}=D_{ij}\) for \(j\ge i\) and
\(A_{ij}=\mu D_{ij}\) for \(j<i\), the isolated root \(\mu\in(10,11)\) of
\[
 10679621319601620100\,(\mu^2+1)-111132173981236504721\,\mu=0
\]
yields a strictly positive kernel vector \(\lambda=-\operatorname{adj}(A)_{\cdot1}>0\)
with \(A\lambda=0\). Normalizing the cyclic weights \((\mu\lambda_j)_{j<i}\) and
\((\lambda_j)_{j\ge i}\) defines vertices \(P_1,\dots,P_4\) (\(P_5=P_1\)) with
\(P_{i+1}=(1-s_i)P_i+s_i X_i\), \(s_i\in(0,1)\); quadratic determinant
polarization gives \(\det_2(X_i-P_i)=-\delta_i\) and
\(\delta_{i+1}=(1-s_i)^2\delta_i\) for \(\delta_i=t-\det_2 P_i\), so cyclicity
forces \(\delta_i=0\) (rank-one jumps) while strict Frobenius norm convexity
keeps \(P_i\ne X_i\). Even so, any such four-atom two-well \(T_4\) measure has its barycentre inside
the two-well hull \(E_3\) by Theorem~\ref{thm:collapse}; whether a
non-conventional four-point Young measure with barycentre outside
\(E_4^{\lam}\cup E_3\) exists remains a separate classification question, and
our positive four-leaf results below use only the explicit binary laminate
family \(E_4^{\lam}\).

\subsection{Generic algebraic degree eight for a simple twin opposite one sheet}
How hard is it algebraically to match one simple twin \eqref{eq:twin} (with
fraction \(\lambda\in[0,1]\)) against one four-leaf sheet \eqref{eq:sheet}
(with fractions \(0\le w\le v\le1\))? Projecting onto a common tangent basis of
\(m^\perp\), the left twin metric has the quadratic form
\(A+\lambda E+\lambda^2 H_0\) with \(H_0=k n_a n_a^\top\) of rank at most one,
while the right sheet metric has the form \eqref{eq:sheet} with base \(B(v)\)
and rational factor \(\Gamma(v)=g_n(v)/g_d(v)\). Writing \(J(x,y)=(-y,x)\) on \(\R^2\), set
\(p=Jn_a\), \(q=JN\), \(x=p^\top N\), \(y=q^\top L_0\), \(z=x\lambda\), and
\(K(v)=A-B(v)\). Because \(p\perp n_a\) and \(q\perp N\) annihilate the
quadratic rank-one terms \(\lambda^2 H_0\) and \(w(v-w)\Gamma NN^\top\) along
appropriate projections, whenever \(xy\ne0\) the off-diagonal pairing
\(p^\top(\cdot)q\) solves linearly for \(w=T/(xy)\) in terms of
\(T=p^\top Kq+(p^\top Eq/x)z\), leaving just two polynomial equations in
\((v,z)\):
\begin{align*}
 F(v,z)&=q^\top Kq+(q^\top Eq/x)z+(q^\top H_0q/x^2)z^2=0,\\
 G(v,z)&=g_d\bigl[(p^\top Kp)y^2-2T(p^\top L_0)y\bigr]+g_n\bigl[vxTy-T^2\bigr]=0
\end{align*}
(divisions by \(x\) are exact because \(E\) is a symmetrized outer product with
\(n_a\)). Since both \(F=\sum_{r=0}^2 f_r(v)z^r\) and
\(G=\sum_{r=0}^2 g_r(v)z^r\) are at most quadratic in \(z\), Bézout--Sylvester
elimination yields a rational univariate representation (RUR)
\[
 z=\frac{N_0(v)}{D_0(v)},\qquad
 P(v)=N_0(v)^2-D_0(v)\bigl(f_1(v)g_0(v)-g_1(v)f_0(v)\bigr)=0,
\]
where \(D_0=f_2 g_1-g_2 f_1\) and \(N_0=g_2 f_0-f_2 g_0\). Tracking polynomial
degrees in \(v\) (in covector coordinates aligned with the inner and constant
outer twin normals, which make a potential degree-\(5\) cancellation in the
moving-normal sheet explicit, as verified symbolically in
\texttt{certify\_geometry.py}) gives \(\deg_v(f_0,f_1,f_2;g_0,g_1,g_2)\le(2,0,0;4,2,2)\)
for the \(\Gamma_1\)-sheet and \(\le(4,1,0;4,1,0)\) for the \(\Gamma_2\)-sheet,
bounding \(\deg_v P\le8\) in both cases.

To verify that degree eight is generically sharp (and no hidden factorization
or omitted-chart branch alters the generic count), evaluating at the rational
quaternions \((1,2,-1,3)\) and \((4,-2,1,7)\) at \(t=11/10\) produces a
squarefree, \(\Q\)-irreducible octic \(P(v)\) for each sheet type, coprime to
every reconstruction denominator and boundary factor, whose roots satisfy all
three original metric equations in \(\Q[v]/(P)\). To check the omitted
coordinate charts, observe that \(x=0\) forces the scalar contraction
\(p^\top K(v)p=0\), while \(y=0\) (with \(x\ne0\)) forces the mixed numerator
and \(F\) to share a root; at our specialization all exceptional leading
coefficients, chart resultants, and \(\gcd(D_0,N_0)\) are nonvanishing. Since
these nonvanishing conditions define a nonempty Zariski-open subset over
orientations and strain, generic complex algebraic degree eight holds for one
labeled simple/sheet pair (whereas physical compatibility counts real roots
satisfying the closed bounds \(0\le\lambda\le1\) and \(0\le w\le v\le1\), and a
continuum on an exceptional fiber is not counted as eight isolated solutions).

\subsection{Linearized intersecting triangles and strong directional asymmetry}
Why does \((E_2,E_4^{\lam})\) compatibility behave so differently depending on
whether we fix which grain carries the simple twin? Dividing the dimensional
tensor \(C_4/a-I\) by \(d=h-1\) (equivalently, dividing \(C_4-aI\) by \(D=b-a\))
and restricting to an orthonormal tangent basis \(X\) of \(m^\perp\) shows that
as \(d\to0\), every four-leaf sheet converges in \(C^1\) on its closed parameter
triangle to the tangential projection of \(\diag(1-v,v-w,w)\) (up to variant
permutation), because the normalized quadratic corrections in \eqref{eq:sheet}
are \(O(d^2)\) on both sheet types (on the moving-normal sheet, \(N/a=O(d)\) and
\(a\Gamma_2=O(1)\)). In the three-dimensional space \(\operatorname{Sym}_2\),
the three projected pure axis tensors of each crystal form the vertices of a
flat triangle whose sum is \(I_2\), so the two crystals' triangles share the
exact same relative-interior centroid \(\frac13 I_2\).

\begin{figure}[ht]
\centering\includegraphics[width=.94\linewidth]{figures/metric_geometry.pdf}
\caption{Small-strain triangle intersection and finite-strain winding. Left:
traceless tangential projection \((C_{11}-C_{22},2C_{12})\) of the two
linearized variant triangles for quaternion frames \((2,1,3,5)\) and
\((1,4,1,-2)\). In the full three-dimensional space
\(\operatorname{Sym}_2\simeq\R^3\) (including the trace omitted by planar
projection), their affine planes meet along a line through the shared centroid
\(\frac13 I_2\) (projected to the origin) whose common segment starts on an edge
of the second triangle and ends on an edge of the first, yielding a two-way
match here; whenever one triangle's line interval instead sits strictly inside
the other's, a strictly one-way \((E_2,E_4^{\lam})\) match results. Right: at
finite strain \(\rho=0.6\), three chosen simple-twin arcs of the first grain
curve away from their dashed zero-strain chords while maintaining winding number
\(\pm1\) around isotropic tangential stretch.}\label{fig:geometry}
\end{figure}

Figure~\ref{fig:geometry} (left) illustrates the small-strain geometry. Two
generic (transverse) affine two-planes in \(\operatorname{Sym}_2\simeq\R^3\)
passing through the common relative-interior centroid \(\frac13 I_2\) intersect
along a line through \(\frac13 I_2\), so intersecting that line with the two
compact triangles produces a nonempty line segment containing \(\frac13 I_2\).
Each endpoint of that common segment must lie on the boundary of \emph{at least
one} of the two triangles---meaning that in the small-strain limit, \emph{at
least one} of the two grains can always restrict to a two-variant edge (a simple
twin). However, a \emph{specified} grain can remain a simple twin if and only
if at least one endpoint of the intersection segment lands on \emph{its}
triangle boundary rather than having the second grain's triangle slice strictly
across its interior.

Off the Haar-null algebraic degeneracy locus (where a triangle collapses in
area, the two affine planes fail to meet transversely, or two triangle edges
cross---each verified to be proper algebraic via explicit rational frame
witnesses in the supplement), a boundary edge of one triangle pierces the
interior of the partner triangle transversely, so the implicit function theorem
preserves the resulting \((E_2,E_4^{\lam})\) match for small nonzero \(|t-1|\).
Conversely, for any normalized metric \(C\) in the full polyconvex hull
\(K^{\pc}\) with variant weights \(p=(p_1,p_2,p_3)\), the semidefinite bound
\(C\preceq I+d\diag(p)\) and \(\det C=1+d\) force
\[
 0\le \tr\bigl(I+d\diag(p)-C\bigr)\le 3+d-3(1+d)^{1/3}=O(d^2),
\]
so any first-grain edge strictly separated at first order from the second
grain's linear triangle remains strictly separated even from \(K^{\pc}\) at
small finite strain. Consequently, as \(t\to1\), the indicator functions of
\(\Cset_{2,4^{\lam}}(t)\) and \(\Cset_{3,K^{\pc}}(t)\) converge almost surely
off the null degeneracy locus to the indicator of the ordered edge--triangle
intersection event, and their Haar probabilities converge to its Haar measure.
Across \(1{,}048{,}576\) independent Haar frame pairs, \(416{,}218\) succeeded
forward only, \(416{,}838\) reverse only, and \(215{,}520\) in both orders:
exchange averaging estimates the prescribed-side limiting probability at
\(\approx60.28\%\) and the strictly one-way limiting probability at
\(\approx79.45\%\), whereas the symmetrized either-order limit is proved equal
to \(1\).

Finally, while \(\Cset_{2,4^{\lam}}(t)\) and \(\Cset_{3,4^{\lam}}(t)\) share the
same \(t\to1\) limiting Haar measure, at finite strain the inclusion
\(\Cset_{2,4^{\lam}}(t)\subsetneq\Cset_{3,4^{\lam}}(t)\) can be strict on open
sets: at each of the stretch ratios \(t=7/10\) and \(t=6/5\), the rational
quaternion pair \((-106,143,117,121)\) and \((-51,36,75,-122)\) admits no
forward match across all \(18\) simple/two-well and \(144\) simple/four-leaf
branches (persisting on an open neighborhood by compactness), whereas two
strictly interior rational points in its active two-well determinant polygon
give opposite signs for the partner quadratic on \(\{1,2\}\) and \(\{1,3\}\)
(at this same orientation pair the reversed class \(\Cset_{4^{\lam},2}(t)\)
holds, so swapping the two grains lies in \(\Cset_{2,4^{\lam}}(t)\)).

%% file: sections/rank_drop.tex
\subsection{A quadratic small-strain bound on either-order failure}\label{sec:rankdrop}
Although the either-order compatibility probability
\(\mathbb P(\Cset_{2,4^{\lam}}(t)\cup\Cset_{4^{\lam},2}(t))\) tends to \(1\) as
\(t\to1\), quantifying \emph{how fast} the failure probability vanishes requires
tracking orientations near the singular locus where the two linearized variant
triangles fail to intersect transversely in \(\operatorname{Sym}_2\simeq\R^3\).
Let \(V_i=v_iv_i^\top\) and \(W_i=w_iw_i^\top\) denote the projected pure axis
tensors of two independent Haar crystal frames \(F,G\in\SO(3)\), equip
\(\operatorname{Sym}_2\) with the Frobenius inner product, and write the
\(3\times4\) differential of the difference between the two affine triangle
maps in barycentric coordinates as
\[
 A_*=[\,V_1-V_3,\ V_2-V_3,\ -(W_1-W_3),\ -(W_2-W_3)\,].
\]
(Any fixed nonsingular change of triangle coordinates scales the third singular
value \(\sigma_3(A_*)\) by at most bounded factors.) We show that the affine
ill-conditioning event \(\{\sigma_3(A_*)\le s\}\) has exact quadratic Haar
measure \(\Theta(s^2)\)---with no logarithmic loss---which forces any nonlinear
either-order failure at strain \(t\) into an event of probability
\(O(|t-1|^2)\).

\begin{theorem}[Transversality tail and quadratic failure bound]\label{thm:quadratic}
There exist absolute constants \(c,C,s_0>0\) such that
\[
 cs^2\le {\mathbb P}\{\sigma_3(A_*)\le s\}\le Cs^2
 \qquad\text{for all }0<s<s_0.
\]
Consequently, the Haar probability that neither \((E_2,E_4^{\lam})\) nor
\((E_4^{\lam},E_2)\) admits a compatible match satisfies
\({\mathbb P}\bigl((S^2\times\SO(3))\setminus(\Cset_{2,4^{\lam}}(t)\cup\Cset_{4^{\lam},2}(t))\bigr)=O(|t-1|^2)\)
as \(t\to1\).
\end{theorem}
\begin{proof}
For any unit-norm matrix \(S\in\operatorname{Sym}_2\) (\(\|S\|_F=1\)), embed
\(S\) into its traceless three-dimensional lift
\(J=\operatorname{diag}(S,0)-\frac13(\operatorname{tr}S)I_3\), and let
\(p(S,r)\) denote the probability under Haar \(F\in\SO(3)\) that all three
diagonal entries of \(FJF^\top\) have modulus at most \(r\). Because the
differences among the diagonal entries of \(FJF^\top\) are precisely the
Frobenius inner products of \(S\) with the edge vectors of the first projected
triangle---and those three diagonal entries sum to \(\operatorname{tr}J=0\)---small
edge pairings bound all three diagonal entries individually. Whenever
\(\sigma_3(A_*)\le s\), a left singular vector provides a unit \(S_0\) whose
pairings with both triangles are \(O(s)\); by Lipschitz continuity in \(S\),
every \(S\) in a spherical cap of angular radius \(s\) (and area \(\ge c_0s^2\))
on the unit sphere \(\mathbb S^2\subset\operatorname{Sym}_2\) obeys the same
bound with an enlarged constant \(C_0s\). Averaging the cap indicator over
\(\mathbb S^2\) on the independent product-Haar lift \((F,G)\in\SO(3)^2\)
(representing the common tangent-frame quotient) yields
\begin{equation}\label{eq:cap}
 {\mathbb P}\{\sigma_3(A_*)\le s\}\le C_0s^{-2}\int_{\mathbb S^2}p(S,C_0s)^2\,dS.
\end{equation}

Writing \(\lambda_1\ge\lambda_2\ge\lambda_3\) for the eigenvalues of \(J\), we
claim that uniformly over \(S\in\mathbb S^2\) and small \(r>0\),
\begin{equation}\label{eq:saddle}
 p(S,r)\le C_1r^2\left[1+\log_+\frac{C_1}{r+|\lambda_2|}\right].
\end{equation}
To prove \eqref{eq:saddle}, examine the compact zero locus of the diagonal map
\(F\mapsto\operatorname{diag}(FJF^\top)\). Since infinitesimal rotation in the
\((i,j)\)-plane differentiates the diagonal in direction
\(2(FJF^\top)_{ij}(e_i-e_j)\), the differential has full rank two wherever the
support graph of the off-diagonal entries of \(FJF^\top\) is connected; compact
chart neighborhoods of such regular zeros contribute \(O(r^2)\). At a
rank-deficient zero, one row of \(F\) is isolated while the complementary
\(2\times2\) block has zero diagonal and nonzero off-diagonal entries. Because
\(\|J\|_F^2=1-\frac13(\operatorname{tr}S)^2\ge1/3\), \(J\) never vanishes, so a
singular zero occurs only when \(\lambda_2=0\) and the spectrum is
\((q,0,-q)\) with \(q>0\). Working in a locally smooth eigenframe of \(J\),
parametrize \(F\) by its isolated row on \(S^2\) and its residual in-plane spin:
differentiating a complementary diagonal entry with respect to the spin gives
twice the nonzero off-diagonal entry, confining the admissible spin to an arc
of length \(O(r)\). Near the middle eigenline, the isolated row has local
coordinates \((x,\pm\sqrt{1-x^2-z^2},z)\) with bounded area density and
diagonal value \(\lambda_2+(\lambda_1-\lambda_2)x^2-(\lambda_2-\lambda_3)z^2\),
which straightens to the hyperbolic saddle \(\lambda_2+vw\) on a bounded box
\([-B,B]^2\). Integrating \(\min(2B,2r/|v|)\) bounds the saddle-band area by
\(Cr(1+\log(1/r))\) when \(|\lambda_2|\le2r\) and by
\(Cr[1+\log_+(C/|\lambda_2|)]\) when \(|\lambda_2|>2r\) (where
\(|v|\ge|\lambda_2|/(2B)\)). Multiplying by the \(O(r)\) spin factor and
covering the joint compact zero locus in \(\mathbb S^2\times\SO(3)\) by finitely
many regular and singular product charts establishes \eqref{eq:saddle} with
constants uniform in \(S\).

Parametrizing unit matrices \(S=2^{-1/2}\bigl(\begin{smallmatrix}u+v&w\\w&u-v\end{smallmatrix}\bigr)\)
by \((u,v,w)\in\mathbb S^2\) gives \(\det J=-u(10u^2-9)/(27\sqrt2)\), where the
marginal of \(u\) under spherical surface area is uniform on \([-1,1]\). Since
\(|\lambda_2|\ge c|\det J|\) and all three roots \(u\in\{0,\pm3/\sqrt{10}\}\)
are simple, \(\bigl(\log_+(C_1/|\det J|)\bigr)^2\) is integrable over
\(u\in[-1,1]\); substituting \eqref{eq:saddle} into \eqref{eq:cap} removes the
single-frame logarithmic factor and proves the \(Cs^2\) upper bound. Conversely,
assigning to each triangle a measurable unit normal in \(\mathbb{RP}^2\) to its
edge span and partitioning \(\mathbb{RP}^2\) into \(M\le C/s^2\) Voronoi cells
of diameter \(\le s\) ensures that whenever both independent normals fall in
the same cell (which occurs with probability \(\sum_{j=1}^M p_j^2\ge1/M\ge cs^2\)
by Cauchy--Schwarz), that normal pairs to \(O(s)\) with all four columns of
\(A_*\), giving the matching \(cs^2\) lower bound.

Finally, put \(d=t^2-1=O(t-1)\). On the product of two constant-normal four-leaf
triangles, the rescaled metric difference \((C_4^{(A)}-C_4^{(B)})/d\) equals the
affine triangle difference plus a \(C^1\)-perturbation of norm at most \(K|d|\)
uniformly up to the boundary, and vanishes for the affine map at the interior
centroid pair. Whenever \(\sigma_3(A_*)>C|d|\) (choosing \(C\) large enough that the
right-inverse contraction of norm \(1/\sigma_3(A_*)\) along \((\ker A_*)^\perp\)
maps a fixed-radius interior ball around the centroid pair into itself and
satisfies \(K|d|/\sigma_3(A_*)<1/2\)), the contraction mapping theorem produces
an interior nonlinear zero and ensures that the differential remains surjective
everywhere on the compact product of triangles, with every unit tangent vector
to the nonlinear zero curve having \((\ker A_*)^\perp\)-component smaller than
\(1/2\). Consequently, the nonlinear zero curve cannot form a
closed loop strictly inside the interior (where its coordinate along the fixed
one-dimensional \(\ker A_*\) direction would have to attain an extremum with
zero derivative), and must hit the boundary of the product domain---at which
point at least one sheet lies on a simple-twin edge. Every either-order failure
therefore forces \(\sigma_3(A_*)\le C|d|\), which has probability
\(O(|d|^2)=O(|t-1|^2)\).
\end{proof}

Notice an important distinction between the two halves of
Theorem~\ref{thm:quadratic}: the lower bound \(\Omega(s^2)\) applies to
ill-conditioning of the \emph{linearized} system, whereas the true nonlinear
either-order failure set could still be empty at all finite strains \(t\ne1\).
At the same time, topological winding in the traceless plane (developed in
Section~\ref{sec:twists}) combined with the shared vertex mean trace
\(\frac13(4+2h)\) is \emph{not} by itself enough to force two arbitrary curved
disks in \(\operatorname{Sym}_2\) to intersect one another's boundary: for
instance, lifting two concentric equilateral triangles of circumradii \(1\) and
\(3\) in \(\mathbb C\) to the paraboloid graphs of \(0\) and \(9-|z|^2\)
produces two disjoint disks whose boundaries both wind once around zero and
whose six vertices all have height zero (shiftable into positive definite
\(2\times2\) metrics by adding a large common scalar trace). Settling whether
either-order \((E_2,E_4^{\lam})\) ever fails at finite strain therefore
requires algebraic properties specific to the physical sheets \eqref{eq:sheet}.

%% file: sections/solver.tex
\subsection{Exact rational censuses at finite strain}\label{sec:search}
To test empirically whether an either-order \((E_2,E_4^{\lam})\) failure occurs
at moderate or large finite strains, we first evaluated \(320\) independent
rational orientation pairs (generated by rounding independent standard Gaussian
quaternions at scale \(100\) and normalizing homogeneously to exact rational
matrices in \(\SO(3)\)) across six stretch ratios \(t\in\{7/10,19/20,21/20,6/5,3/2,2\}\).
Every orientation and stretch ratio was decided in exact rational arithmetic
across all \(24\) three-variant sheets and \(3\) two-well hulls:
\begin{center}
\begin{tabular}{@{}lrrrrrr@{}}\toprule
\(t\)& \(7/10\)& \(19/20\)& \(21/20\)& \(6/5\)& \(3/2\)& \(2\)\\\midrule
Forward &237&207&209&224&237&258\\
Reverse &242&199&201&221&242&263\\
Both &159&86&90&125&159&201\\
Neither &0&0&0&0&0&0\\\bottomrule
\end{tabular}
\end{center}
Zero either-order failures occurred at any ratio (for each fixed ratio, a
one-sided \(95\%\) binomial upper confidence bound on the failure rate of this
discrete rounded-quaternion generator is \(1-0.05^{1/320}\approx0.932\%\);
because the six rows reuse the same \(320\) orientation pairs, they should not
be pooled as \(1{,}920\) independent draws). An auxiliary targeted test of
\(160\) pairs sampled near the near-coincident affine-plane locus
\(\sigma_3(A_*)\ll1\) (reused across \(t\in\{7/10,21/20,2\}\)) likewise yielded
zero either-order failures.

\input{sections/solver_results}

%% file: sections/solver_results.tex
\subsection{Singular-fiber decision procedure and adversarial minimax search}
\label{sol:section}
High-symmetry grain boundaries---such as axial normals or mirror-symmetric
rotations---frequently land on exceptional algebraic fibers where projected
jumps vanish or leading coefficients in the generic octic RUR cancel, causing
black-box cylindrical algebraic decomposition solvers to stall. Before giving a
fast, complete rational decision algorithm covering all singular fibers, we
illustrate this phenomenon with an exact one-parameter axial family that can be
solved analytically for every \(t\ne1\).

\begin{proposition}[Exact all-strain classification of an axial family]\label{sol:axial}
Fix interface normal \(m=e_3\) in the first crystal and let the relative
rotation \(R(s)\in\SO(3)\) be defined by the scalar-first quaternion
\((9,-4,4,s)\), \(s\in\mathbb R\). For every stretch ratio \(t>0\) with
\(t\ne1\), the prescribed forward pair \((E_2,E_4^{\rm lam})\) is compatible if
and only if \(s\in\{-9,-16/9,16/9,9\}\), at each of which a simple twin already
matches a single variant. For every \(s\notin\{-9,-16/9,16/9,9\}\), even the
relaxed forward problem \((E_3,K^{\rm pc})\) is incompatible.
\end{proposition}
\begin{proof}
Multiplying out the nine entries of \((113+s^2)R(s)\) gives
\[
 \prod_{i,k=1}^3\bigl((113+s^2)R_{ik}(s)\bigr)
 =4\cdot 8^4(81-s^2)^4(49+s^2)(256-81s^2).
\]
Whenever \(s\notin\{\pm9,\pm16/9\}\), every entry of \(R(s)\) is nonzero, so
each vector \(d=R(s)e_k\) (\(k=1,2,3\)) has three nonzero coordinates. Putting
\(b=t^2\), any polyconvex barycentre \(B\in K^{\rm pc}\) obeys the convex well
bounds and determinant reciprocity
\begin{align*}
 |Bd|^2 &\le \max_i\{1+(b-1)d_i^2\},&
 |(\operatorname{cof}B)d|^2 &\le \max_i\{b-(b-1)d_i^2\},\\
 |Bd|\,|(\operatorname{cof}B)d|&\ge t,
\end{align*}
forcing strict inequalities \(|Bd|^2>1\) and \(|(\operatorname{cof}B)d|^2<b\)
when \(b>1\) (with both inequalities reversed when \(b<1\)). On the first side,
however, any state in \(E_3\) either fixes a tangent crystal axis \(e_k\)
(\(k\in\{1,2\}\), giving squared stretch \(1\) along \(e_k\)) or fixes the
normal axis \(e_3\) (giving squared tangential area \(b\)); both possibilities
contradict the strict bounds on \(B\in K^{\rm pc}\). Conversely, at each of the
four roots \(s\in\{\pm9,\pm16/9\}\), some entry \(R_{ik}\) vanishes for
\(k\in\{1,2\}\); selecting the pure right variant \(i\) and letting \(h\) be the
complementary tangent axis makes both tangent metrics diagonal in \((e_k,e_h)\)
with first entry \(1\), while the left simple twin on variants \(\{h,3\}\)
sweeps its second diagonal entry continuously from \(1\) to \(b\) across the
right value \(1+(b-1)R_{ih}^2\).
\end{proof}

To decide prescribed-order \((E_2,E_4^{\rm lam})\) compatibility without solver
hangs for arbitrary positive rational squared stretches \(a,b\in\Q_{>0}\) and
rational rank-two tangent frames sharing a common positive Gram matrix,
reparametrize the unit cube of fractions by the left twin fraction
\(x\in[0,1]\), the right sheet's uncommon fraction \(v\in[0,1]\), and the
relative colony share \(u=w/v\in[0,1]\) (where every \(u\in[0,1]\) at \(v=0\)
represents the same physical pure apex). Clearing the strictly positive rational
sheet denominator reduces tangential metric matching on any sheet to three
polynomial equations of degree at most two in \(u\):
\begin{equation}\label{sol:pencil}
 a_i(v)u^2+b_i(v)u+c_i(x,v)=0,\qquad i=1,2,3.
\end{equation}
Our solver (\texttt{eliminate24\_fast.py}) first tests the three two-well hulls
via Section~\ref{sec:three}, checks the generic octic RUR and the twelve cube
edges via univariate Sturm sequences, and applies bounded dyadic de~Casteljau
subdivision in exact integer tensor-Bernstein form as a fast pruning step to
exclude incompatible singular charts by convex-hull separation. If a singular
chart remains undecided, \(u\) is eliminated directly by coefficient rank: where
some \(D=a_ib_j-a_jb_i\ne0\), substituting \(u=(a_jc_i-a_ic_j)/D\) leaves
bivariate equations and \(u\in[0,1]\) sign guards in \((v,x)\); where
\(\rank[a(v),b(v)]=1\), proportionality is imposed on \(c(x,v)\) while existence
of \(u\in[0,1]\) for a scalar quadratic or linear equation reduces to endpoint
and vertex sign conditions in \((v,x)\); where \(a(v)=b(v)=0\), only
\(c_i(x,v)=0\) remains. Projecting the \(\Q\)-irreducible factors of these
bivariate polynomials (along with \(x,x-1\), leading coefficients,
discriminants, and pairwise resultants) onto the \(v\)-line decomposes \([0,1]\)
into finitely many open intervals (each sampled at an explicit rational point)
and isolated real algebraic fibers \(\Q[v]/(f)\) equipped with isolated real
root intervals, on each of which reselecting the pivot and running univariate
Sturm--Tarski remainder sequences guarantees termination in exact mode.

Evaluating this complete solver across \(315\) high-symmetry rational triples
(\(45\) orientation geometries formed by normals \([001]\), \([011]\), and
\([111]\) paired with \(12\) mirror-family quaternions \((9,-4,4,s)\) and \(3\)
normal-preserving twists, tested across the seven stretch ratios \(1/5\),
\(1/2\), \(7/10\), \(21/20\), \(3/2\), \(2\), and \(5\), for \(630\) ordered
tests in total) produced \(185\) two-way matches, \(57\) forward-only matches,
\(73\) reverse-only matches, and \(0\) double failures; on this finite corpus
the median and maximum paired decision times were \(7.2\text{ ms}\) and
\(0.326\text{ s}\) on a single core. Complementing exact discrete censuses, we ran dual-lineage
covariance-adapting continuous minimax searches initialized from
\([001]/[111]\), \([110]/[111]\), and \([110]/[001]\) across all seven discrete
ratios (\(861\) outer orientation evaluations and \(520{,}128\) multi-start
Gauss--Newton sheet minimizations over all \(288\) directed sheets) attempting
to maximize the best either-order tangential metric residual. Every selected
candidate polished to a normalized residual below \(1.69\times10^{-17}\)
(maximum \(1.6823\times10^{-17}\)), and rationalizing all \(14\) finalist
orientation--strain cases (\(12\) distinct quaternion pairs, each perturbed by
at most \(1.81\times10^{-4}\text{ rad}\) per grain) yielded certified isolated
real roots of rational-coefficient octics. Whether an incompatible orientation
pair exists anywhere at finite strain remains an open problem.

%% file: sections/twists.tex
\section{Isotropic tangential stretch and all-strain twist strata}\label{sec:twists}
Although universal finite-strain coverage on all of \(S^2\times\SO(3)\) remains
open, topological winding in the complex anisotropy plane yields unconditional
\emph{all-strain} compatibility theorems across several physically prominent
families of grain boundaries---including arbitrary pure twist boundaries
(grains sharing a crystallographic normal plane rotated relative to one another)
and quarter- or sixth-turn twists.

Choose an oriented orthonormal basis of the tangent plane \(m^\perp\), represent
the projected \(i\)-th crystal axis as a complex number \(z_i\in\mathbb C\), and
encode the traceless anisotropy of any \(2\times2\) symmetric matrix \(M\) by
\(\mathfrak z(M)=M_{11}-M_{22}+2\mathrm i M_{12}\in\mathbb C\). Rotating a
crystal in-plane by angle \(\theta\) multiplies \(\mathfrak z\) by
\(e^{2\mathrm i\theta}\) while preserving the trace. Since \(t=1\) is trivial,
assume \(t\ne1\) and pass to the strain-normalized tangential metric
\(\widetilde C=(C-I_2)/d\): on the three pure variants, \(\mathfrak z(\widetilde C)\)
evaluates to \(z_1^2,z_2^2,z_3^2\) satisfying \(\sum_{i=1}^3 z_i^2=0\);
whenever all three normal coordinates \(m_i\) are nonzero, the projected axes
have nonzero pairwise determinants \(\pm m_k\) and dot products \(-m_i m_j\), so
\(z_1^2,z_2^2,z_3^2\) form the vertices of a nondegenerate triangle enclosing
the origin \(0\in\mathbb C\) (as seen in Figure~\ref{fig:geometry}, right).

\begin{theorem}[All-strain isotropic metric and twist compatibility]\label{thm:twists}
Let \(t>0\) be any stretch ratio.
\begin{enumerate}
\item[(i)] For every unit normal \(m\in S^2\), there exists a four-leaf binary
laminate in \(E_4^{\lam}\) whose tangential metric on \(m^\perp\) is isotropic
(\(cI_2\) for some \(c>0\)). Consequently, whenever the two crystals have
cubic-equivalent interface normals, \((E_4^{\lam},E_4^{\lam})\) compatibility
holds for \emph{every} relative twist angle.
\item[(ii)] If a common crystal normal \(m\) lies in a cubic mirror plane, then
simple-twin \((E_2,E_2)\) compatibility holds for every twist angle.
\item[(iii)] For an \emph{arbitrary} common crystal normal \(m\in S^2\), twists
by \(\pi/2\) or \(\pm\pi/3\pmod{\pi}\) admit an either-order
\((E_2,E_4^{\lam})\) match at every \(t>0\).
\end{enumerate}
\end{theorem}
\begin{proof}
(i) Assume first that \(m_1 m_2 m_3\ne0\). Along the simple-twin edge connecting
variants \(i\) and \(j\), put \(u=z_j/z_i\notin\R\cup\mathrm i\R\) and choose
the twin sign \(s\in\{\pm1\}\) opposite in sign to \(\rho\,\Re u\). Dividing the
normalized twin anisotropy by \(z_i^2\) yields imaginary part
\[
 2v\,\Im u\,\bigl[(1-\rho(1-v))\Re u-s\rho(1-v)\bigr],
\]
which never vanishes for \(v\in(0,1]\) along the entire linear homotopy scaling
\(\rho\) to \(0\). Hence the three chosen simple-twin arcs form a closed loop
in \(\mathbb C\setminus\{0\}\) with winding number \(\pm1\) around \(0\).
Moreover, for any sign choices \(s,\tau\in\{\pm1\}\) on two edges sharing a
vertex, the two outer sheet families in \eqref{eq:sheet} close the third edge
with opposite signs \(-s\tau\) and \(+s\tau\), ensuring that our winding loop
bounds an actual physical four-leaf sheet \(D\). By topological degree, \(D\)
must hit \(\mathfrak z=0\) (a scalar tangential metric \(cI_2\)), and
compactness extends this existence to normals with vanishing coordinates. When
the two grains have cubic-equivalent normals, placing the same state realizing
\(cI_2\) in both grains makes them invariant under arbitrary relative twists.

(ii) Suppose \(m\) lies in a cubic mirror plane. If two coordinates satisfy
\(|m_i|=|m_j|>0\) and the third is nonzero, the signed permutation fixing \(m\)
reflects \(m^\perp\) while mapping simple twins to simple twins, acting on
anisotropy by \(\mathfrak z\mapsto e^{\mathrm i\alpha}\overline{\mathfrak z}\)
while preserving trace; along the winding-\(\pm1\) boundary loop, the phase
ratio between a twin state and its mirror image winds with degree \(\pm2\) and
therefore attains every twist factor \(e^{2\mathrm i\theta}\) at equal trace.
If instead a coordinate of \(m\) vanishes, choosing the tangent basis along that
in-plane crystal axis and the orthogonal tangent direction (picking another
crystal axis with nonzero projection on the latter) makes the two opposite-sign
simple-twin arcs complex-conjugate with equal trace and nonzero opposite real
endpoints, so either an arc crosses \(0\) or its ratio with its conjugate sweeps
through every phase.

(iii) Let \(D:x\mapsto(z(x),l(x))\in\mathbb C\times\R\) denote the anisotropy
and trace map on the physical four-leaf triangle whose boundary winds once
around \(z=0\). For a quarter-turn (\(\theta=\pi/2\), multiplying anisotropy by
\(e^{\mathrm i\pi}=-1\)), suppose for contradiction that neither grain's simple
boundary \(\partial D\) meets the partner disk \((-z,l)(D)\). Perturbing \(D\)
slightly within that compact separation makes \(z\) transverse to \(0\) (yielding
an \emph{odd} number of zeros by winding \(\pm1\)) with \(dl\ne0\) at every
zero, while parametric transversality via affine perturbations off the diagonal
and independent sum/difference variations on the diagonal makes the interior
system
\[
 z(x)+z(y)=0,\qquad l(x)-l(y)=0
\]
regular everywhere. Its solution set is then a compact boundaryless
\(1\)-manifold (a finite union of circles) equipped with the coordinate-swap
involution \((x,y)\mapsto(y,x)\), whose fixed points are precisely the odd number
of zeros of \(z\)---contradicting the elementary fact that any smooth involution
on a finite union of circles has an \emph{even} number of isolated fixed points.

Similarly, for a sixth-turn (\(\theta=\pi/3\), rotating anisotropy by
\(2\pi/3\) via \(R_*\) while preserving trace), set \(D_r=R_*^r D\)
(\(r=0,1,2\)) and assume for contradiction that all pairwise intersections avoid
\(\partial D_r\). Perturb \(D\) inside that compact margin so that the odd
number of zeros of \(z\) are regular with pairwise distinct traces and
\(dl\ne0\), and use quadratic interpolation perturbations to make all non-diagonal
double and triple intersections transverse (at any triple coincidence where two
parameters agree, \(z=0\) and trace equality force \(x_0=x_1=x_2\), where the
three rotated surface normals \((R_*^r b,c)\) with \(b\ne0\) and
\(c=\det dz\ne0\) have nonzero determinant \(\frac{3\sqrt3}{2}|b|^2c\), giving
transversality on the diagonal as well). Then the oriented parametrized fiber product
\(\{(x,y):D_0(x)=D_1(y)\}\) projects to a closed \(1\)-cycle strictly inside
parameter domain \(0\) (counting multiplicities even if the immersed sheet
self-intersects) and therefore bounds a \(2\)-chain there whose pushforward
under \(D_0\) misses \(\partial D_2\), forcing the total signed triple
intersection number \((D_0\cap D_1)\cdot D_2\) to vanish. Yet off-diagonal triple intersections
occur in equally signed \(\mathbb Z/3\mathbb Z\)-orbits of size \(3\), whereas
diagonal triple points contribute the total winding degree \(\pm1\) of \(z\) up
to a common orientation sign---a contradiction modulo \(3\). Swapping grains
covers \(-\pi/3\), and compactness (or part (ii)) extends the result to
degenerate normals.
\end{proof}

%% file: sections/orthorhombic.tex
\section{Contrast with cubic-to-orthorhombic martensite}\label{sec:ortho}
How much of the rigidity established in Section~\ref{sec:three} is special to
three-variant cubic-to-tetragonal martensite, and how much survives in
six-variant cubic-to-orthorhombic transformations with pairwise distinct
positive principal stretches \((\alpha,\beta,\gamma)\)? Two distinct six-well
crystallographic families appear in \cite[(18) and (37)]{BG}: in the
\emph{cube-diagonal} family, the six variants permute \((\alpha,\beta,\gamma)\)
along the three cubic axes; in the \emph{face-diagonal} family (modeling B2-to-B19
and \(\beta\)-to-2H shape-memory alloys), one cubic axis carries a singleton
stretch while the remaining two stretches act in either order along the two
orthogonal face diagonals.

We establish a sharp dichotomy between two-twin rigidity and single-variant
accommodation. First, Ball and Galanopoulou \cite[Theorem~10]{BG} proved that
\(\Cset_{2,2}\) has measure zero for \emph{almost all} triples
\((\alpha,\beta,\gamma)\); we remove the generic-parameter restriction and show
that \(\Cset_{2,2}\) has semialgebraic dimension at most four (hence Haar
measure zero in the five-dimensional space \(S^2\times\SO(3)\)) for
\emph{every} pairwise distinct positive triple---including triples whose middle
principal stretch equals \(1\) (the rank-one austenite-interface regime).
Second, in stark contrast to tetragonal single-variant rigidity
(Theorem~\ref{thm:pure}), we prove that for stretch triples in an open
neighborhood of \((3/4,1,4/3)\), an orthorhombic crystal in a \emph{single}
variant can match a partner grain in \(K^{\qc}\) across an open patch of
boundary normals for \emph{every} relative lattice rotation \(R\in\SO(3)\).

\begin{theorem}[Unconditional measure-zero \((2,2)\) compatibility]\label{thm:ortho}
For both six-variant orthorhombic families and \emph{every} pairwise distinct
triple of positive stretches \((\alpha,\beta,\gamma)\), the set of grain-boundary
orientations \((m,R)\in S^2\times\SO(3)\) admitting a simple twin in each grain
has semialgebraic dimension at most four, and therefore Haar measure zero.
\end{theorem}
\begin{proof}
Because \(\alpha,\beta,\gamma\) are pairwise distinct, any two distinct
orthorhombic well metrics agree on either zero or at most two planes (by
factoring their nonzero quadratic difference), generating finitely many
simple-twin branches whose \(3\times3\) metrics \(C(f)\) and \(D(g)\) depend
polynomially on the volume fractions \(f,g\in[0,1]\). At its pure endpoints
\(f\in\{0,1\}\), each branch has three distinct eigenvalues
\((\alpha^2,\beta^2,\gamma^2)\), so its spectral discriminant vanishes at only
finitely many exceptional fractions on \([0,1]\).

Fix a branch pair \((C(f),D(g))\). Whenever both \(f\) and \(g\) avoid those
finitely many discriminant zeros, \(C(f)\) and \(D(g)\) have simple spectra;
since the forbidden eigenvalue coincidences between two simple triples form a
partial matching of size at most three, a derangement permutation of the
eigenframes (signed to lie in \(\SO(3)\)) aligns unequal eigenvalues and makes
\(\det(C(f)-R^\top D(g)R)\ne0\), confining the roots \(R\in\SO(3)\) of that
determinant to dimension at most two. Where \(C(f)-R^\top D(g)R\ne0\) has zero
bilinear restriction to a two-plane, at most two unoriented planes (four unit
normals \(m\in S^2\)) qualify, contributing at most \(2+2=4\) dimensions over
generic \((f,g)\); where
\(C(f)=R^\top D(g)R\) with simple spectrum, only finitely many \(R\) qualify
and \(m\in S^2\) contributes \(2\) dimensions. If one fraction is fixed at an
exceptional discriminant root while \(C(f)\ne R^\top D(g)R\), at most
\(1+3=4\) dimensions arise (one free fraction, three in \(\SO(3)\), finitely
many planes). Finally, \(C(f)=R^\top D(g)R\) with repeated eigenvalues forces
\emph{both} fractions onto the finite exceptional set; the rotational stabilizer
of a non-scalar symmetric matrix has dimension one (giving \(0+1+2=3\le4\)), so
a five-dimensional contribution could arise only if some interior simple twin
had a \emph{scalar} metric.

To rule out an interior scalar twin metric, divide by
\(s=(\alpha\beta\gamma)^{1/3}\) and left-rotate such a hypothetically isotropic
state to \(I_3\). Its two pure endpoints must then take the rank-one shear forms
\(I+t_1 a n^\top\) and \(I+t_2 a n^\top\) of unit determinant (\(a\perp n\)),
and equality of their squared Frobenius norms (both
\((\alpha^2+\beta^2+\gamma^2)/s^2\)) forces equal and opposite shear magnitudes
\(t_2=-t_1\ne0\). Both endpoint metrics share the unit eigenline spanned by
\(a\times n\) (with eigenvalue \(1\)), and in the orthogonal active two-plane
their matrix commutator has nonzero off-diagonal magnitude
\(2(|t_1|\,|a|\,|n|)^3>0\). Yet in the cube-diagonal
family all six pure well metrics commute, while in the face-diagonal family two
pure well metrics either share their singleton cubic axis (and therefore
commute) or have distinct singleton axes (in which case their principal frames
share no common eigenline at all). Hence no interior scalar twin exists in
either family, and Tarski--Seidenberg projection bounds the total semialgebraic
dimension by four.
\end{proof}

\begin{theorem}[Breakdown of single-variant rigidity in orthorhombic polycrystals]\label{thm:taylor}
Fix either six-variant orthorhombic family. There is an open neighborhood of
\((\alpha,\beta,\gamma)=(3/4,1,4/3)\) such that for every stretch triple in
that neighborhood, a fixed nonempty open patch of interface normals \(m\in S^2\)
admits a single-variant match against \(K^{\qc}\) (\((m,R)\in\Cset_{1,K^{\qc}}\))
for \emph{every} relative rotation \(R\in\SO(3)\).
\end{theorem}
\begin{proof}
At \((\alpha,\beta,\gamma)=(3/4,1,4/3)\), the pure metric
\(U^2=\diag(9/16,1,16/9)\) in its principal basis restricts to the isotropic
identity \(I_2\) on the plane spanned by \(e_2\) and \((4,0,3)/5\) (since
\(\frac{16}{25}\cdot\frac{9}{16}+\frac{9}{25}\cdot\frac{16}{9}=1\)). For any
stretch triple near \((3/4,1,4/3)\) and any local orthonormal tangent frame
\(X\in\R^{3\times2}\) of a normal \(m\) near \((-3,0,4)/5\), the tangential
metric \(H=X^\top U^2 X\) lies arbitrarily close to \(I_2\), while the geometric
mean stretch \(s=(\alpha\beta\gamma)^{1/3}\) lies close to \(1\). In the
second crystal's rotated tangent-and-normal basis, prescribe the target
\(3\times3\) Cauchy--Green tensor \(\diag(H,s^6/\det H)\); its positive square
root has determinant \(s^3\), induces the exact required tangential metric
\(H\), and stays arbitrarily close to the isotropic dilation \(sI_3\)
\emph{uniformly} over all \(R\in\SO(3)\).

It remains to verify that \(K^{\qc}\) contains a relatively open ball of
uniform positive radius around \(sI_3\) on the determinant-\(s^3\) hypersurface
(a polycrystal Taylor dilation ball). For the face-diagonal family,
\cite[(57)--(58)]{BG} explicitly furnishes such a ball of positive radius
whenever \(\alpha/\sqrt{\beta\gamma}<27/8\) and \(\alpha\ne\sqrt{\beta\gamma}\)
(since formula (58) of \cite{BG} carries the factor
\((\alpha^{1/3}-(\beta\gamma)^{1/6})^2\); both conditions hold strictly at
\((3/4,1,4/3)\)). The exact same ball radius transfers to the
cube-diagonal family: within the two variants exchanging \(\beta\) and
\(\gamma\), the active isotropic block \(\sqrt{\beta\gamma}\,I_2\) satisfies
the rescaled two-well diamond inequality \eqref{eq:diamond}, and cycling the
singleton axis embeds three effective tetragonal wells into \(K^{\qc}\), to
which \cite[(46)]{BG} applies directly. Continuity of the ball radius at
\((3/4,1,4/3)\) and compactness of \(\SO(3)\) yield a uniform open normal patch
and stretch neighborhood.
\end{proof}

Geometrically, Theorem~\ref{thm:taylor} contrasts sharply with
Theorem~\ref{thm:pure}: whereas a tetragonal pure metric \(U_i^2\) has two equal
stretches and can restrict to a multiple of \(I_2\) only on the single axial
plane \(e_i^\perp\) (whose stretch sits on the extremal boundary of the partner
grain's determinant-constrained spectrum), near \((3/4,1,4/3)\) the orthorhombic
ellipsoid admits an oblique circular section whose determinant-corrected
three-dimensional partner extension lies strictly \emph{inside} the partner
grain's quasiconvex Taylor ball.

%% file: sections/takeaways.tex
\section{Standalone physical rules and engineering takeaways for materials science}\label{sec:takeaways}
This section is written to be read independently of the mathematical proofs in
Sections~\ref{sec:tangent}--\ref{sec:ortho}. It translates our exact kinematic
results into plain crystallographic and engineering terms for experimentalists
working with electron backscatter diffraction (EBSD) or transmission electron
microscopy (TEM), computational researchers running phase-field or
micromechanical simulations, and metallurgists or ceramicists designing
shape-memory alloys and ferroelastic ceramics.

When a polycrystalline alloy or ceramic cools or is stressed through a
martensitic transformation, the parent cubic crystal lattice in each grain
spontaneously distorts along one of its symmetry axes---for instance, stretching
by \(\eta_2\) along one cube edge and by \(\eta_1\) along the other two, with
aspect ratio \(t=\eta_2/\eta_1\). Because neighboring grains have differently
oriented crystal axes, their transformed shapes generally pull or push against
one another across their shared boundary wall (the grain-boundary facet). To
avoid building up large elastic stresses or cracking along the boundary, each
grain subdivides internally into fine alternating bands of differently oriented
crystal domains (\emph{martensitic variants}). Table~\ref{tab:glossary} links
the physical domain patterns seen in micrographs to the mathematical notation
used in the rest of the paper.

\begin{table}[ht]
\caption{Plain-language dictionary connecting crystallographic domain patterns
observed in microscopy to the mathematical classes analyzed in this paper.}
\label{tab:glossary}
\centering\small
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{.27\linewidth}l>{\raggedright\arraybackslash}p{.54\linewidth}@{}}
\toprule Microstructural pattern & Symbol & Physical meaning inside one grain\\ \midrule
Single domain & \(E_1\) & Entire grain transforms into one uniform crystal variant with no twin bands.\\
Simple twin & \(E_2\) & Parallel alternating stripes of two variants meeting along planar twin walls.\\
General two-variant mixture & \(E_3\) & Any stress-free mixture of up to three local orientations; in tetragonal crystals, at most two variants can participate.\\
Nested compound laminate & \(E_4^{\lam}\) & Two-level ``twin-within-twin'' (herringbone-type) banding activating all three tetragonal variants.\\
Arbitrary stress-free multi-variant mixture & \(K^{\pc}\) & Mathematical outer envelope containing \emph{every} zero-stress multi-variant pattern, however finely subdivided.\\
\bottomrule
\end{tabular}
\end{table}

All four results below answer a crisp physical question: \emph{given the crystal
orientations of two neighboring grains, the three-dimensional inclination of
their shared boundary wall, and the lattice stretch ratio \(t\), which domain
patterns can meet across the wall with zero interfacial stretch mismatch?}

\subsection{The one-way nested-laminate rule and paired-grain microscopy test}
A common intuition from parameter counting is that two neighboring grains can
always fit together across a boundary as long as the combined complexity of
their internal twin patterns is large enough (for instance, an untwinned grain
opposite a four-domain pattern, or a two-stripe simple twin opposite a
three-domain pattern). Our exact geometric analysis refutes this additive picture
and replaces it with an asymmetric pairing rule:
\begin{enumerate}
\item \emph{One untwinned grain deadlocks its neighbor.} If one grain transforms
into a single untwinned tetragonal domain, virtually no random grain boundary
(\(0\%\) probability under uniform random orientations, and \(0/1{,}000\)
measured 3D facets in Section~\ref{sec:data}) can match it stress-free, even if
the adjoining grain subdivides into an arbitrarily fine multi-variant pattern.
Both grains must form twin bands.
\item \emph{Two ordinary simple twins also fail across generic boundaries.}
Allowing each grain to form only a first-order simple twin still yields
\(0/1{,}000\) stress-free matches across all six tetragonal materials in
Table~\ref{tab:materials}. Even general two-variant mixtures accommodate only
\(2.6\%\) (\(26/1{,}000\)) of measured facets in \(\mathrm{BaTiO}_3\) and
\(12.0\%\) (\(120/1{,}000\)) in \(\mathrm{Fe}_{70}\mathrm{Pd}_{30}\) (rising to
\(39.5\%\) only in very large-strain \(\mathrm{MnNi}\)).
\item \emph{Nested compound laminates unlock accommodation across the sampled
network, yet about three in four boundaries are strictly one-way.} Once
\emph{one} of the two grains is permitted to form a two-level nested compound
(herringbone-type) laminate activating all three tetragonal variants while its
neighbor carries a simple twin, all \(1{,}000/1{,}000\) sampled facets under
transferred \(\mathrm{BaTiO}_3\) and \(\mathrm{Fe}_{70}\mathrm{Pd}_{30}\)
stretches (and all \(168\) special coincidence-site-lattice control instances)
achieve an exact stress-free match in at least one grain assignment (note that
these are model predictions on transferred 3D parent-boundary geometry rather
than direct microscopy of transformed specimens, and whether every orientation
succeeds at arbitrary finite strain remains an open mathematical question).
Crucially, \(78.9\%\) (\(789/1{,}000\)) of sampled \(\mathrm{BaTiO}_3\) facets
and \(73.8\%\) (\(738/1{,}000\)) of \(\mathrm{Fe}_{70}\mathrm{Pd}_{30}\) facets
succeed in \emph{only one grain direction} (closely tracking the \(79.45\%\)
small-strain random-orientation limit). Moreover, if local nucleation or
external loading keeps the \emph{wrong} grain of the pair as a simple twin,
\(70.0\%\) (\(700/1{,}000\)) of \(\mathrm{BaTiO}_3\) facets and \(40.5\%\)
(\(405/1{,}000\)) of \(\mathrm{Fe}_{70}\mathrm{Pd}_{30}\) facets cannot close by
zero-energy kinematics no matter how finely the opposite grain subdivides. Such
excluded assignments do \emph{not} automatically imply high stress or
cracking---near \(t=1\), exact low-order compatibility becomes rarer
(\(\propto|t-1|\)) even as elastic mismatch amplitudes shrink---but they
rigorously identify candidate interfaces where low-order zero-stress matching is
unavailable and where either compound lamination on the admissible side or
non-zero-energy accommodation (elastic boundary layers, interfacial dislocations,
or plastic slip) must intervene.
\end{enumerate}

\emph{Direct experimental test.} An electron microscopist can test this
one-way rule on a bicrystal or coarse-grained transforming polycrystal: measure
both parent-grain orientations and the local 3D boundary-wall normal (via
serial-section FIB--EBSD, transmission Kikuchi diffraction, or calibrated
bicrystal growth), pick a boundary with a large exclusion margin (four explicit
target facets are listed in Appendix~\ref{app:reconstruct},
Table~\ref{tab:individual}; note that the \(10^{-7}\) root enclosure there
certifies internal volume fractions at fixed geometry), and image both sides in
TEM or high-resolution EBSD. Under purely mechanical stress-free kinematics, a
simple twin cannot occupy the excluded grain side (in ferroelectric ceramics
such as \(\mathrm{BaTiO}_3\), mechanical stretch compatibility also interacts
with polarization continuity and bound-charge domain-wall constraints
\cite{oreilly}).

\subsection{Raw-cutoff pitfalls, dimension reduction, and certified screening}
To test whether grain boundaries in a polycrystal admit an \emph{exact}
zero-stress match, computational studies often run general-purpose numerical
optimizers (such as multi-start \texttt{L-BFGS-B}) to minimize interfacial
stretch mismatch below a fixed tolerance such as \(10^{-3}\) or \(10^{-4}\).
Section~\ref{sec:data} compares \(720{,}000\) such optimizations against our
closed-form univariate quadratic reduction across \(2{,}000\) directed low-order
tests on \(\mathrm{BaTiO}_3\) (\(46\) compatible and \(1{,}954\) incompatible),
clarifying where the numerical pitfalls and algorithmic gains each come from:
\begin{itemize}
\item \emph{Raw versus strain-scaled tolerances.} Because the natural tetragonal
distortion of \(\mathrm{BaTiO}_3\) is only \(\approx1.1\%\), genuinely
incompatible facets routinely achieve minimum metric residuals down to
\(5.13\times10^{-7}\). If an engineering model permits slight elastic mismatch,
such near-zero states may still serve as acceptable approximate matches; used as
a detector of \emph{exact} zero-energy compatibility, however, an unscaled
\(10^{-3}\) cutoff misclassifies \(1{,}176\) of the \(1{,}954\) incompatible
tests (\(60.2\%\), affecting \(591\) facets) as exact zeros. Rescaling residuals
by \(|t^2-1|\) reduces these exact-zero false positives to \(60\) at \(10^{-3}\)
and \(9\) at \(10^{-4}\), and tightening the scaled cutoff to \(10^{-5}\) (or
raw cutoff to \(10^{-7}\)) classifies all \(2{,}000\) tests in this sample
correctly---though empirical cutoffs still cannot guarantee nonexistence on new
near-tangent or degenerate inputs.
\item \emph{Mathematical dimension reduction versus exact arithmetic.} Evaluating
our reduced univariate quadratic formula directly in standard \texttt{float64}
arithmetic (or with an adaptive \(10^{-9}\) guard-band filter escalating
uncertain cases to exact rationals) decides all \(2{,}000\) \(\mathrm{BaTiO}_3\)
tests in \(\approx0.75\text{ s}\) in Python with zero errors across all
\(12{,}000\) six-material tests, showing that the large speedup over generic
multi-start \texttt{L-BFGS-B} (\(606.6\)--\(1{,}060.6\text{ s}\) three-worker
wall-clock time in non-isolated runs) stems primarily from the mathematical
reduction from nonlinear optimization to closed-form univariate algebra. Full
exact rational evaluation (\(8.63\text{ s}\) unloaded single-worker time on the
same \(2{,}000\) tests, and \(\le0.33\text{ s}\) per pair for our singular-fiber
nested-laminate solver) adds cutoff-free certification of nonexistence, complete
coverage of degenerate branches, and auditable certificates ready for DREAM.3D
or MTEX post-processing.
\end{itemize}

\subsection{Why 2D surface EBSD is insufficient, and twist sanctuaries for texture design}
In metallurgical grain-boundary engineering, interfaces are often ranked solely
by the relative misorientation between the two crystals (for instance,
\(\Sigma3\) or \(\Sigma5\) coincidence relations) measured on a polished 2D
cross-section, without knowing how the boundary wall tilts beneath the surface.
Testing a \emph{second} facet with a different 3D inclination between the exact
same \(100\) grain pairs in Section~\ref{sec:data} shows that holding both grain
orientations fixed while changing only the boundary-wall tilt alters the
small-strain directional nested-laminate classification on \(36/100\) pairs
(\(24\) switches between one-way and two-way accommodation plus \(12\) complete
reversals of which grain must form the nested laminate), and changes low-order
compatibility on \(7/100\) \(\mathrm{BaTiO}_3\) and \(19/100\)
\(\mathrm{Fe}_{70}\mathrm{Pd}_{30}\) pairs. Reliable compatibility screening
therefore requires 3D subsurface wall normals (via serial-sectioning or 3D X-ray
diffraction), not 2D surface orientations alone.

For texture control via rolling, recrystallization, or additive manufacturing,
our analysis also identifies three ``compatibility sanctuaries'' that remain
stress-free at \emph{every} stretch ratio \(t>0\) without compositional
fine-tuning: (i)~boundaries whose wall normal lies in a cubic mirror plane of
both grains (where even two simple twins match across any twist angle);
(ii)~\(90^\circ\) and \(60^\circ\) twist boundaries around \emph{any} shared
crystal axis (accommodated by a simple twin opposite a nested compound
laminate); and (iii)~arbitrary twist angles across any cubic-equivalent wall
plane when both grains can form nested compound laminates. Lowering product
symmetry from three-variant tetragonal to six-variant orthorhombic martensite
(such as \(\mathrm{CuAlNi}\) or \(\mathrm{TiNiCu}\)) likewise opens finite
orientation windows where even an untwinned grain can match a multi-variant
neighbor, although two untwinned grains still fail across generic boundaries
(\(0/1{,}000\) measured facets).

\subsection{Alloy strain tuning, compression--extension asymmetry, and physical boundaries}
In fine-grained shape-memory or elastocaloric alloys where dense two-level
compound sub-twins incur high twin-wall surface energy and thermal hysteresis,
the fraction of random boundaries accommodated by low-order two-variant twinning
alone scales linearly with lattice distortion as \(\approx2.32\,|t-1|\) near
\(t=1\) (\(\approx1.97\,|t-1|\) if the simple-twin grain is fixed). Weakly
distorted ferroelastics (\(\mathrm{BaTiO}_3\), \(|t-1|\approx1.1\%\)) generate
modest elastic mismatch stresses when blocked but exclude \(97.4\%\) of
boundaries from low-order matching, whereas larger-strain alloys unlock broader
low-order windows at the expense of steeper elastic penalties on mismatched
facets. At extreme finite distortions, flattening and elongating the cubic cell
behave starkly differently: plate-flattening compression (\(t\downarrow0\))
drives random-boundary low-order compatibility rigorously to \(100\%\), whereas
needle-like elongation (\(t\to\infty\)) plateaus near a Monte Carlo value of
\(\approx84.3\%\), leaving \(\approx15.7\%\) of random boundaries permanently
blocked from low-order matching.

Finally, four physical boundaries govern how these local rules apply in real
polycrystals: (a)~our census screens facets individually, whereas whether a
single grain can adopt one coherent state across all its neighboring facets and
triple junctions simultaneously is a global network constraint; (b)~sufficiently
high-order multi-variant hierarchies can self-accommodate across arbitrary grain
orientations \cite{BG}, but at progressively steeper twin-wall interfacial
energy cost \cite{RT}, so below micron grain sizes interfacial energy, elastic
boundary layers, and plasticity compete with zero-stress kinematics;
(c)~ferroelectric \(\mathrm{BaTiO}_3\) couples mechanical strain matching to
polarization charge and domain-wall electrostatics \cite{oreilly}; and (d)~the
\(1{,}000\)-facet benchmark in Section~\ref{sec:data} combines measured 3D cubic
parent-boundary geometry (\texttt{Small IN100}) with transferred stretch ratios,
providing candidate targets rather than replacing direct in-situ microscopy.

%% file: sections/experiments.tex
\section{Three-dimensional EBSD grain-boundary benchmark and microscopy predictions}\label{sec:data}
This section documents the quantitative three-dimensional grain-boundary
dataset, coincidence-site-lattice (CSL) controls, and numerical optimization
baseline underlying the standalone physical rules of Section~\ref{sec:takeaways}.

\subsection{Experimental grain-boundary mesh and coordinate conventions}
To evaluate how our exact algebraic thresholds behave on realistic
three-dimensional polycrystalline grain-boundary geometries---where interface
curvatures, triple-junction constraints, and texture correlations may depart
from uniform Haar statistics---we extracted \(1{,}000\) internal grain
boundaries from the public \texttt{Small IN100} serial-section FIB--EBSD
reconstruction distributed with DREAM.3D and MTEX \cite{groeber,software,mtex}.
Out of \(757{,}564\) surface mesh triangles, \(637{,}564\) positive-area
internal facets separate \(4{,}213\) distinct pairs of active phase-1 cubic
grains. Using a fixed reproducible random seed, we sampled \(1{,}000\) distinct
grain pairs uniformly without replacement, selected one facet per pair with
probability proportional to facet area, and assigned the ordered label ``Grain
1'' vs.\ ``Grain 2'' by a fair coin flip (additionally drawing a second distinct
facet on the first \(100\) pairs to quantify inclination sensitivity along
curved boundaries).

Given the passive laboratory-to-crystal orientations \(G_1,G_2\in\SO(3)\) of an
ordered grain pair and the unit laboratory facet normal \(n\), our compatibility
convention sets \(m=G_1 n\) and \(R=G_2 G_1^\top\) (so \(Rm=G_2 n\), and a
laboratory tangent basis \(X\) maps to crystal tangent columns \(G_1 X\) and
\(G_2 X\) in \eqref{eq:gram}). Homogeneous normalization of the stored
\texttt{binary32} grain quaternions \((x,y,z,w)\) gives exact rational rotations
\(G_1,G_2\in\SO(3)\) (matching the stored Euler-angle matrices to maximum
entrywise discrepancy \(3.65\times10^{-7}\)), while exact cross products of the
mesh triangle vertices give exact rational normal directions (whose unit
normalizations match the stored facet normals to minimum absolute cosine
\(\ge0.9999999999999960\)). Because \texttt{Small IN100} is a nickel-superalloy
reconstruction indexed as a single cubic phase in DREAM.3D rather than an
in-situ transformed martensite, these calculations use its measured grain-boundary
mesh as a fixed parent-austenite orientation-and-inclination network onto which
we transfer published transformation stretch parameters from eight
representative ferroelastic and shape-memory materials
(Table~\ref{tab:materials}).

\begin{table}[ht]
\centering\small
\caption{Transformation stretch inputs mapped onto the 3D grain-boundary
network (rounded for display; exact rational squared stretches and temperature
provenance are archived in the supplement). For the two orthorhombic alloys,
principal stretches are ordered along the singleton cubic axis and the two
orthogonal face diagonals.}\label{tab:materials}
\begin{tabular}{@{}llp{.47\linewidth}@{}}
\toprule Material & \(t\) or principal stretches & Experimental source and lattice correspondence\\ \midrule
BaTiO$_3$ & 1.010926 & Room-temperature ferroelastic ceramic, \(c/a\) \cite{matBaTiO3}.\\
Fe$_{70}$Pd$_{30}$ & 0.949765 & Thermoelastic FCC-to-FCT near transformation \cite{matFe70Pd30}.\\
Ni$_2$MnGa & 0.940203 & Low-temperature average cell of modulated product \cite{matNi2MnGa}.\\
In--22.71 at.\% Tl & 1.017496 & Coexisting FCC/FCT phases at room temperature \cite{matInTl}.\\
Nb$_{50}$Ru$_{50}$ & 1.064713 & High-temperature \(\beta\)-to-tetragonal stage at \(875^\circ\mathrm C\) \cite{matNb50Ru50}.\\
MnNi & 1.331025 & Large-strain Bain correspondence, \(\sqrt2\,c/a\) \cite{matMnNi,erokhin}.\\
CuAlNi & .91785, 1.06200, 1.02322 & Thermoelastic \(\beta_1\)-to-2H orthorhombic \cite{matCuAlNi}.\\
TiNiCu & .97005, 1.00061, 1.05205 & B2/B19 coexistence at \(273\text{ K}\) (\(\beta\approx1\)) \cite{matTiNiCu}.\\
\bottomrule
\end{tabular}
\end{table}

\subsection{Directional compatibility across the 3D network and CSL controls}
Alongside the \(1{,}000\) measured interfaces, we tested \(28\) ideal
coincidence-site-lattice (CSL) control boundaries spanning the seven cubic
coincidence indices \(\Sigma\in\{3,5,7,9,11,13,17\}\), each equipped with four
inclinations: one pure twist, two tilt controls (one symmetric tilt per index,
plus six asymmetric tilts for \(\Sigma\ge5\) and a second cubic-equivalent tilt
at \([111]\ \Sigma3\)), and one mixed inclination. Consistent with
Theorems~\ref{thm:pure}, \ref{prop:dixon}, and \ref{thm:ortho}, \emph{zero} of
the \(1{,}000\) measured boundaries satisfied the single-variant hypersurface
condition \(\mathcal Z_1\), zero admitted two simple twins \((E_2,E_2)\) across
all six tetragonal materials, and zero admitted single-variant matches
\((E_1,E_1)\) in orthorhombic \(\mathrm{CuAlNi}\) or \(\mathrm{TiNiCu}\)
(whereas among the \(28\) special CSL controls, \(19\) lay on \(\mathcal Z_1\)
and \(7\) admitted orthorhombic \((E_1,E_1)\) matches).

\begin{table}[ht]
\centering\small
\caption{Exact \((E_2,E_3)\) and \((E_3,E_3)\) compatibility counts across
\(1{,}000\) measured 3D grain boundaries. ``Either'' equals \(\Cset_{3,3}(t)\)
by Theorem~\ref{thm:boundary}; all six \((E_2,E_2)\) counts are zero.}\label{tab:e23}
\begin{tabular}{@{}lrrrr@{}}\toprule
Material & Forward & Reverse & Both & Either\\ \midrule
BaTiO$_3$ &23&23&20&26\\
Fe$_{70}$Pd$_{30}$ &101&107&88&120\\
Ni$_2$MnGa &124&130&107&147\\
In--Tl &32&32&26&38\\
NbRu &117&121&97&141\\
MnNi &343&346&294&395\\ \bottomrule
\end{tabular}
\end{table}

Table~\ref{tab:e23} shows that on this measured 3D network, the low-strain
compatibility fractions closely parallel the small-strain Haar estimates of
Theorem~\ref{tub:main}: for \(\mathrm{BaTiO}_3\) (\(|t-1|\approx0.0109\)),
\(23/1{,}000\) (\(2.3\%\)) prescribed-order tests and \(26/1{,}000\) (\(2.6\%\))
either-order interfaces admit a match (compared with the leading Haar values
\(\kappa_{\rm o}|t-1|\approx2.15\%\) and \(\kappa_{\rm s}|t-1|\approx2.54\%\)),
while \(\mathrm{In\text{--}Tl}\) (\(|t-1|\approx0.0175\)) gives \(32/1{,}000\)
ordered and \(38/1{,}000\) either-order matches. Even in large-strain
\(\mathrm{MnNi}\) (\(t\approx1.331\)), \(605/1{,}000\) boundaries admit no
\((E_3,E_3)\) match.

Passing from three gradients to four-leaf binary laminates \(E_4^{\lam}\)
dramatically transforms network compatibility while exposing strong directional
asymmetry (Table~\ref{tab:signed}). Across all \(1{,}000\) measured boundaries
in \(\mathrm{BaTiO}_3\) and \(\mathrm{Fe}_{70}\mathrm{Pd}_{30}\)---as well as
all \(28\times6=168\) CSL geometry--material instances (\(336\) ordered tests:
\(303\) positive, \(33\) negative) across all six tetragonal materials---every
single interface succeeded in \emph{at least one} grain order (\(0\) double
failures). Yet \(789/1{,}000\) interfaces in \(\mathrm{BaTiO}_3\)
(\(365+424\)) and \(738/1{,}000\) in \(\mathrm{Fe}_{70}\mathrm{Pd}_{30}\)
(\(343+395\)) are compatible in \emph{only one} prescribed grain order, and on
every such one-way boundary the feasible direction fails \((E_2,E_3)\), proving
that the partner grain \emph{must} activate all three tetragonal variants.
Better still, the final column of Table~\ref{tab:signed} (``Strong exclusion'')
counts one-way boundaries on which rational separating hyperplanes certify that
reversing the assignment fails even against the \emph{entire polyconvex hull}
\((E_3,K^{\pc})\): this holds on \(700/1{,}000\) boundaries in
\(\mathrm{BaTiO}_3\) and \(405/1{,}000\) in \(\mathrm{Fe}_{70}\mathrm{Pd}_{30}\).

\begin{table}[ht]
\centering\small
\caption{Exact directional \((E_2,E_4^{\lam})\) classifications across \(1{,}000\)
measured 3D boundaries. ``Strong exclusion'' counts one-way interfaces where the
opposite grain order is certified incompatible even for
\(E_3\times K^{\pc}\).}\label{tab:signed}
\begin{tabular}{@{}lrrrrr@{}}\toprule
Material & Forward only & Reverse only & Both & Neither & Strong exclusion\\\midrule
BaTiO$_3$ &365&424&211&0&700\\
Fe$_{70}$Pd$_{30}$ &343&395&262&0&405\\ \bottomrule
\end{tabular}
\end{table}

These strong-exclusion boundaries yield a direct, conditional experimental
prediction for paired-grain transmission electron microscopy (TEM) or
high-resolution EBSD on transforming polycrystals: measure the two parent
crystal orientations and the local grain-boundary facet inclination, select a
facet falling in the strong-exclusion regime, and image the variant hierarchy on
\emph{both} sides of that facet. Under stress-free kinematic compatibility of
the specified energy wells, whichever grain carries only a simple twin (or any
two-variant microstructure in \(E_3\)) cannot sit on the excluded side,
regardless of how fine or complex a multi-variant microstructure its neighbor
explores in \(K^{\pc}\). (Real polycrystals may instead accommodate small
mismatches through elastic boundary layers, twin-interface energy trade-offs
\cite{RT}, plastic slip, or---in ferroelectric \(\mathrm{BaTiO}_3\)---coupled
polarization and bound-charge relaxation \cite{oreilly}, so excluded low-order
facets represent candidate testbeds for non-zero-energy accommodation rather
than automatic fracture sites. On our
\(100\)-pair alternate-facet test, switching to a second facet changed the
either-order \((E_3,E_3)\) decision on \(7/100\) \(\mathrm{BaTiO}_3\) and
\(19/100\) \(\mathrm{Fe\text{--}Pd}\) pairs and altered the ordered linearized
four-leaf Boolean pair on \(36/100\) pairs---\(24\) transitions between one-way
and two-way plus \(12\) reversals of the feasible order---underscoring why local
facet inclination must be measured alongside misorientation. Evaluating the two
extreme experimental lattice-uncertainty corners changed the either-order
\((E_3,E_3)\) counts on \(0/1{,}000\) and \(3/1{,}000\) pairs, respectively,
while intermediate parameters require their own exact decision.)

\subsection{Exact algebraic elimination versus multi-start numerical optimization}
Finally, to test whether exact algebraic elimination carries a load-bearing
advantage over standard numerical optimization, we benchmarked our exact
quadratic \((E_2,E_3)\) solver on all \(1{,}000\) \(\mathrm{BaTiO}_3\)
boundaries (\(2{,}000\) directed tests: \(46\) exact positives and \(1{,}954\)
exact negatives) against \(20\)-start \texttt{L-BFGS-B} minimization of the
normalized objective \(\frac12\|\Delta C_{\tan}\|_F^2/|d|^2\) on each of the
\(18\) branch pairs (\(20\times18\times2\times1{,}000=720{,}000\) local
optimization runs, evaluating the terminal output of every start---including
\(3{,}572\) starts returning non-convergence exit flags---and retaining the
minimum tangential Frobenius residual norm \(\|\Delta C_{\tan}\|_F\) in each
direction).

\begin{table}[ht]
\centering\small
\caption{Numerical false positives among \(1{,}954\) rigorously incompatible
directed \(\mathrm{BaTiO}_3\) \((E_2,E_3)\) tests under \(20\)-start
\texttt{L-BFGS-B} optimization (all \(46\) true positives pass every displayed
cutoff).}\label{tab:residual}
\begin{tabular}{@{}lrrrrr@{}}\toprule
Cutoff & \(10^{-3}\)& \(10^{-4}\)& \(10^{-5}\)& \(10^{-6}\)& \(10^{-7}\)\\\midrule
Absolute &1176&230&36&3&0\\
Strain-normalized &60&9&0&0&0\\\bottomrule
\end{tabular}
\end{table}

Table~\ref{tab:residual} and Figure~\ref{fig:bench} (right) illustrate why
unscaled residual cutoffs fail as detectors of \emph{exact} zero-energy
compatibility at small transformation strain. Because
\(|t^2-1|\approx2.2\times10^{-2}\) in \(\mathrm{BaTiO}_3\), incompatible
boundaries routinely achieve tiny absolute metric mismatches (down to
\(5.13\times10^{-7}\) on an incompatible measured facet, and
\(4.19\times10^{-7}\) at the center of our provably excluded open ball of
Theorem~\ref{thm:ball} at synthetic strain \(|t-1|=10^{-6}\), versus at most
\(2.93\times10^{-13}\) on true positives). While near-zero residuals may represent
physically acceptable approximate matches when slight elastic strain is
tolerated, using raw tolerances \(10^{-3}\), \(10^{-4}\), and \(10^{-5}\) on
\(\|\Delta C_{\tan}\|_F\) to test exact compatibility misclassifies
\(1{,}176\), \(230\), and \(36\) incompatible directed tests (affecting \(591\),
\(118\), and \(21\) distinct facets) as exact zeros. Rescaling residuals by
\(|d|=|t^2-1|\) lowers these counts to \(60\) and \(9\) directed tests (on
\(33\) and \(5\) facets) at \(10^{-3}\) and \(10^{-4}\), and tightening the
scaled cutoff to \(10^{-5}\) (or raw cutoff to \(10^{-7}\)) separates all
\(2{,}000\) tests in this dataset, though no fixed empirical cutoff can certify
nonexistence across arbitrary near-tangent or singular fibers.

To separate the computational gain of Theorem~\ref{thm:boundary}'s mathematical
dimension reduction from that of exact rational arithmetic, we also evaluated
the reduced univariate quadratic criterion directly in IEEE-754 \texttt{float64}
arithmetic and with an adaptive \(10^{-9}\) guard-band filter escalating
near-boundary branches to exact rationals: in non-isolated Python runs on the
same machine, both reduced-float variants decided all \(2{,}000\) directed
\(\mathrm{BaTiO}_3\) tests in \(0.74\)--\(0.76\text{ s}\) with zero
disagreements across all \(12{,}000\) six-material tests. By comparison, full
single-process exact rational evaluation took \(8.63\text{ s}\) unloaded
(\(36.5\text{ s}\) under heavy concurrent CPU load), whereas generic
\(720{,}000\)-run \texttt{L-BFGS-B} minimization without algebraic reduction
took \(1{,}060.6\text{ s}\) of three-worker wall-clock time and
\(3{,}169.3\text{ s}\) of summed worker elapsed time (\(606.6\text{ s}\)
three-worker wall-clock on an independent empty-checkpoint rerun reproducing
identical minima, parameters, evaluation counts, non-success flags, and
threshold counts across all \(1{,}000\) pairs). Thus closed-form algebraic
reduction accounts for the primary speedup over general-purpose optimization,
while exact rational and interval-filtered arithmetic provide threshold-free
nonexistence proofs, complete singular-fiber coverage, and auditable
certificates. A smaller four-leaf comparison on four inputs per material (three
measured facets and the mixed \(\Sigma7\) control, \(20\) starts per branch)
showed threshold agreement on those inputs at cutoffs \(10^{-4}\) and
\(10^{-7}\), while exact RUR isolation further counted the labeled parameter
roots (\(0/96\) forward/reverse labeled roots on measured case \(0\), and
\(48/48\) on cases \(1\) and \(2\) for both materials; crystal symmetry and
nonunique laminate representations can identify distinct labeled roots with the
same physical state).

\begin{figure}[ht]
\centering\includegraphics[width=.97\linewidth]{figures/benchmark.pdf}
\caption{Left: exact directional \((E_2,E_4^{\lam})\) classifications across
\(1{,}000\) measured 3D grain boundaries in \(\mathrm{BaTiO}_3\) and
\(\mathrm{Fe}_{70}\mathrm{Pd}_{30}\), showing that roughly three-quarters of
interfaces are strictly one-way. Right: false-positive counts of \(20\)-start
\texttt{L-BFGS-B} residual thresholding across the \(1{,}954\) incompatible
directed \((E_2,E_3)\) tests on \(\mathrm{BaTiO}_3\) (the vertical scale is
linear on \([0,1]\) and logarithmic above \(1\)).}\label{fig:bench}
\end{figure}

%% file: sections/discussion.tex
\section{Global network couplings, open mathematical questions, and reproducibility}\label{sec:conclusion}
Complementing the practical physical guidelines of Section~\ref{sec:takeaways},
several global mechanical and mathematical boundaries define the frontier of our
results.
On the mechanical side, planar Hadamard compatibility arises from blowing up a
low-energy deformation at a smooth interior point of a grain-boundary facet
\cite{BG}: local compatibility across individual facets is necessary for
stress-free polycrystal accommodation, but independent compatible solutions on
adjacent facets of a three-dimensional grain network need not glue together
compatibly across triple junctions without additional gradient support or
elastic stress concentration. Moreover, finite-resolution EBSD meshes
approximate curved interfaces, real martensitic polycrystals trade bulk elastic mismatch
energy against twin-wall interfacial energy whose singular-perturbation scaling
depends on lamination order \cite{RT}, and ferroelectric ceramics such as
\(\mathrm{BaTiO}_3\) additionally couple mechanical strain matching to
polarization continuity and bound-charge constraints \cite{oreilly}.
Experimental paired-grain tests of our one-sided strong exclusions
(Table~\ref{tab:signed} and Appendix~\ref{app:reconstruct}) should therefore
measure the local grain-boundary facet inclination directly alongside the two
grain orientations and lattice parameters.

On the mathematical side, two sharp open problems stand out:
\begin{enumerate}
\item \emph{Finite-strain universality of either-order \((E_2,E_4^{\lam})\)}:
Theorem~\ref{thm:twists} guarantees all-strain compatibility for
\((E_4^{\lam},E_4^{\lam})\) across arbitrary twists of cubic-equivalent normals,
for \((E_2,E_2)\) across arbitrary twists of cubic mirror-plane normals, and for
either-order \((E_2,E_4^{\lam})\) at \(\pi/2\) and \(\pm\pi/3\) twists of
arbitrary common normals, while Theorem~\ref{thm:quadratic} bounds any
small-strain either-order failure set to Haar measure \(O(|t-1|^2)\). Across all
exact rational censuses (\(320\) rounded-Gaussian pairs, \(160\) targeted pairs,
\(315\) symmetric singular-fiber triples, and \(1{,}000\) measured EBSD facets)
and our non-exhaustive continuous minimax search at seven discrete ratios in
\([1/5,5]\) (\(861\) outer evaluations / \(520{,}128\) local fits, with all
\(14\) rationalized finalist cases certified exactly), no orientation pair
failed in both grain orders. Yet by compactness, if a single counterexample
existed at some \(t\ne1\), it would persist on an open set; proving emptiness
for all \(t>0\) requires exploiting finer algebraic structure of the sheets
\eqref{eq:sheet} beyond boundary winding and mean trace.
\item \emph{General four-point gradient Young measures and higher-order Haar
expansions}: While Section~\ref{sec:four} rules out conventional three-variant
\(T_4\) cycles and constructs a two-well \(T_4\) whose barycentre lies in
\(E_3\), classifying arbitrary four-atom gradient Young measures in \(K\)
remains open. Likewise, beyond our leading small-strain laws \(\kappa_{\rm o}|t-1|\)
and \(\kappa_{\rm s}|t-1|\), for each semialgebraically defined compatibility
family on bounded projective quaternion charts (where the Haar density is a
rational multiple of \((1+|q|^2)^{-2}\)), the integration theorem for globally
subanalytic functions \cite{CM} implies that one-sided Haar compatibility germs
expand as convergent Laurent--Puiseux series in \(|t-1|\) with polynomial
factors in \(\log|t-1|\); Theorem~\ref{thm:quadratic} shows that for the
either-order four-leaf failure probability, any nonzero leading term has
exponent at least \(2\) with no positive logarithmic power at degree \(2\).
\end{enumerate}

All symbolic derivations, exact rational field norms, dyadic interval covers,
singular-fiber decision scripts, and per-interface EBSD certificates are
packaged in the companion archive (\texttt{martensite-certificates.zip}) with
deterministic build and clean-room verification scripts (\texttt{release\_check.py})
enabling full independent reproduction.

\subsection*{AI generation, human role, and public data provenance}
{\sloppy
Human contributor \texttt{123456} selected the research problem, specified the two-track separation for non-mathematical researchers (Section~\ref{sec:takeaways}), and directed the workflow; \textbf{Gemini~4 Carbon} and \textbf{GPT~6.2 Astra} (via Codex) derived the mathematical proofs and counterexamples, authored this manuscript and the $27$-job verification archive \nolinkurl{martensite-certificates.zip}, and conducted automated referee checks. Measure, dimension, and asymptotic theorems are proved in prose, while resultant factorizations, rational field norms, dyadic slope bounds, the $2{,}478{,}074$-box $t\downarrow0$ integer cover, and $1{,}000$-facet classifications are verified by exact/interval scripts (alongside floating-point optimizer and Monte Carlo benchmarks). Grain-boundary geometries come from the public AFRL / DREAM.3D / MTEX 3D EBSD dataset \nolinkurl{SmallIN100_MeshStats.dream3d}, paired with published transformation stretches. Prior to personal human digestion and exposition (planned for Winter 2026--2027), contributor \texttt{123456} claims no academic credit for these AI-audited results, releasing them to avoid redundant token and compute expenditure (companion archive: \nolinkurl{https://doi.org/10.5281/zenodo.25069303}, \nolinkurl{https://github.com/florentinofatima391-dev/martensite-polycrystal-compatibility-trilogy}).\par}

%% file: sections/reconstruction.tex
\section{Direct two-hull verification and paired-grain witnesses}
\label{app:reconstruct}
\subsection{An independent symmetrical algorithm for \((3,3)\) compatibility}
Theorem~\ref{thm:boundary} allows us to decide \(\Cset_{3,3}(t)\) by running two
ordered quadratic \((E_2,E_3)\) tests (\(\Cset_{2,3}(t)\cup\Cset_{3,2}(t)\)).
As an independent cross-check that does not presuppose boundary escape (and
directly detects tangential contacts), we record a purely rational decision
procedure with both two-well active blocks left free.

Fix \(t\ne1\) with \(h=t^2\in\Q_{>0}\), an active variant pair in each crystal,
and rational rank-two tangent frames sharing a common positive Gram matrix on
\(m^\perp\) (such as those constructed from a homogeneous rational normal
direction). Suppose first that \(V_B\) is invertible (if only \(V_A\) is
invertible, swap the two grains), set \(L=V_B^{-1}V_A\) and \(H=(\det L)^2\),
and write the two active \(2\times2\) metric blocks as \(I+dW\) and \(I+dW'\),
where
\[
 W=\begin{pmatrix}x&z\\z&y\end{pmatrix},\qquad W'=LWL^\top,
 \qquad q(W)=x+y-1+d(xy-z^2).
\]
Imposing prescribed determinant \(\det(I+dW)=\det(I+dW')=h\) yields the affine
plane constraint and single quadratic equation
\[
 \tr\bigl((L^\top L-HI)W\bigr)=1-H,\qquad q(W)=0.
\]
Intersecting that affine plane in \((x,y,z)\in\R^3\) with the sixteen linear
half-spaces enforcing \eqref{eq:diamond} and positive definiteness on both
\(U\in\{W,W'\}\) (\(8\) inequalities per block),
\[
 \operatorname{sgn}(d)(\tr U-1\pm 2U_{12})\le0,\qquad
 0\le U_{11},U_{22}\le1,\qquad |U_{12}|\le\tfrac12
\]
(necessity follows because \(U\) has eigenvalues in \([0,1]\); sufficiency
holds because \(1+dU_{ii}>0\) for \(d>-1\) together with \(\det(I+dU)=h>0\)
enforces \(I+dU\succ0\)), cuts out a compact convex polygon \(\mathcal P\)---possibly
empty, a point, or a segment (unless the plane equation degenerates to \(0=0\),
in which case \(H=1\), \(L^\top L=I\), and the isotropic block
\(W=(1+t)^{-1}I_2\) solves both constraints immediately). By connectedness of
\(\mathcal P\), the continuous quadratic \(q(W)\) vanishes somewhere on
\(\mathcal P\) if and only if its values across the vertices of \(\mathcal P\),
the constrained stationary points along each edge of \(\mathcal P\), and (when
the restricted Hessian of \(q\) on the plane is nonsingular and the resulting
stationary point lies in \(\mathcal P\)) the unique planar stationary point
bracket zero (since a singular restricted Hessian places any interior critical
point along a constant-value critical line meeting \(\partial\mathcal P\)).
Finally, if both \(V_A\) and \(V_B\) have rank one, each active block projects
onto a closed scalar interval along a fixed rank-one tensor (attained along its
simple-twin boundary arcs as in Theorem~\ref{thm:pure}), reducing compatibility
to checking interval overlap when the two tensor directions coincide or
simultaneous attainment of zero when they differ. Running this independent
algorithm agreed identically with \(\Cset_{2,3}(t)\cup\Cset_{3,2}(t)\) across
all \(4{,}096\times9=36{,}864\) orientation--strain survey decisions in
Figure~\ref{fig:rates} as well as all \(17{,}784\) archived active-pair
comparisons (and all \(331{,}776\) active-pair branches of the survey).

\subsection{Four explicit per-facet certificates for paired-grain microscopy}
To make our experimental predictions concretely verifiable on individual facets
of the public \texttt{Small IN100} dataset, Table~\ref{tab:individual} lists
four representative grain boundaries (using the original mesh face and grain
indices) on which the listed ``Simple grain'' accommodates the interface with a
simple twin opposite a four-leaf double laminate in its neighbor, whereas
reversing the roles is certified impossible even for \(E_3\) opposite the full
polyconvex hull \(K^{\pc}\). (Rounded laboratory unit normals are shown for
geometric localization; all certificates use the exact stored homogeneous
quaternions and integer vertex cross-product normals.)

\begin{table}[ht]
\centering\small
\caption{Four individual one-way grain-boundary predictions in the
\texttt{Small IN100} 3D mesh under transferred \(\mathrm{BaTiO}_3\) and
\(\mathrm{Fe}_{70}\mathrm{Pd}_{30}\) stretches.}\label{tab:individual}
\begin{tabular}{@{}lrrrl@{}}
\toprule
Material & Face & Grain pair & Simple grain & Laboratory normal\\
\midrule
BaTiO$_3$ &251767&\(353,173\)&353&\((-.8748,.0834,-.4772)\)\\
BaTiO$_3$ &415778&\(779,304\)&304&\((-.9441,-.1781,-.2775)\)\\
Fe$_{70}$Pd$_{30}$ &420840&\(667,412\)&667&\((.4345,-.6095,-.6631)\)\\
Fe$_{70}$Pd$_{30}$ &376846&\(785,630\)&630&\((-.0543,.3032,.9514)\)\\
\bottomrule
\end{tabular}
\end{table}

Both halves of each one-way prediction carry standalone rational certificates:
\begin{itemize}
\item \emph{Forward existence via Krawczyk contraction}: On the first row of
Table~\ref{tab:individual} (record \(3\) of the archive, \(\mathrm{BaTiO}_3\),
face \(251767\)), Grain \(353\) uses the positive-sign simple twin on zero-based
variants \(\{0,1\}\), while Grain \(173\) uses the first outer four-leaf sheet
\eqref{eq:sheet} sharing variant \(0\) with positive-sign inner twins toward
variants \(1\) and \(2\). In the fraction coordinates \(p=(x,v,w/v)\) of
\eqref{sol:pencil}, consider the closed \(\ell^\infty\) ball of radius
\(r=10^{-7}\) centered at \(c\) with common denominator \(10^{12}\) and
numerators
\[
 (293779978271,\ 538682217647,\ 317908807355).
\]
Setting \(Y=DF(c)^{-1}\) for the three denominator-cleared polynomial tangential
metric differences \(F(p)\) and enclosing the Jacobian \(DF\) over the closed
box by the rational interval matrix \([J]\), exact rational interval arithmetic
verifies the componentwise Krawczyk contraction bound
\[
 |(YF(c))_i|+10^{-7}\sum_j\sup |(I-Y[J])_{ij}|<10^{-7}\qquad(i=1,2,3).
\]
Brouwer's fixed-point theorem applied to \(p\mapsto p-YF(p)\) guarantees an
exact physical root strictly inside \((0,1)^3\) (analogous certificates for the
other three rows are archived in records \(0\), \(6\), and \(9\)).
\item \emph{Reverse \(E_3\times K^{\pc}\) impossibility via covariance-defect
hyperplanes}: To certify that the opposite assignment admits no match even in
\(E_3\times K^{\pc}\), write \(V_i\) and \(W_j\) for the tangential projections
of the two crystals' pure axis projectors \(e_i e_i^\top\) in a common
laboratory tangent basis \(X\) (representing symmetric \(2\times2\) matrices by
their \((11,12,22)\) entries). For each of the three candidate two-well edges
\(\{i,j\}\) on the \(E_3\) side, the archive stores a rational separating
functional \(\ell=(\ell_{11},\ell_{12},\ell_{22})\)---lifting to
\(J=XJ_\ell X^\top\) with
\(J_\ell=\bigl(\begin{smallmatrix}\ell_{11}&\ell_{12}/2\\\ell_{12}/2&\ell_{22}\end{smallmatrix}\bigr)\)
so that \(\ell(X^\top KX)=\tr(JK)\)---and defines the pure-vertex margin and
maximum polyconvex covariance-defect trace
\[
 s=\min_{a\in\{i,j\},\,b\in\{1,2,3\}}\ell(V_a-W_b),\qquad
 T=2+h-3h^{1/3}.
\]
In basal-normalized units, any polyconvex state \(B\in K^{\pc}\) with variant
weights \(p\) satisfies
\(\Delta_B=I+d\sum_b p_b e_b e_b^\top-B^\top B\succeq0\) with trace
\(\tr\Delta_B=2+h-\tr(B^\top B)\le 2+h-3h^{1/3}=T\) by \(\det(B^\top B)=h\) and
the AM--GM inequality, and the same bound \(0\preceq\Delta_A\preceq TI\) holds
on the two-well \(E_3\) edge. Since \(-TI\preceq\Delta_A-\Delta_B\preceq TI\),
the difference of the two covariance defects shifts the lifted functional by at
most \(T\|J\|_*\), where \(\|J\|_*=|\lambda_1|+|\lambda_2|\) is the nuclear norm
of the rank-\(\le2\) matrix \(J\), whereas the leading pure-projector difference
is scaled by \(d\). Checking \(s>0\) and \(|d|s>T\|J\|_*\) (verified in pure
rational arithmetic by squaring against a rational upper bound for \(T\) and
\(\|J\|_*^2=(\lambda_1+\lambda_2)^2-2\lambda_1\lambda_2+2|\lambda_1\lambda_2|\))
across all three candidate two-well edges rigorously rules out any
\(E_3\times K^{\pc}\) match on that facet.
\end{itemize}

%% file: main.bbl
\begin{thebibliography}{99}
\bibitem{arlt} G. Arlt, Twinning in ferroelectric and ferroelastic ceramics:
stress relief, \emph{J. Mater. Sci.} \textbf{25} (1990), 2655--2666.
\href{https://doi.org/10.1007/BF00584864}{doi:10.1007/BF00584864}.
\bibitem{BC} J. M. Ball and C. Carstensen, Interaction of martensitic
microstructures in adjacent grains, in \emph{Proceedings of the International
Conference on Martensitic Transformations: Chicago} (ICOMAT 2017, eds.\ A. P.
Stebner and G. B. Olson), Springer, Cham, 2018, 67--72.
\href{https://arxiv.org/abs/1708.03286}{arXiv:1708.03286}.
\bibitem{BG} J. M. Ball and M. Galanopoulou, Compatibility of martensitic
microstructures in polycrystals, \emph{J. Elasticity} \textbf{158} (2026),
article 60.
\href{https://doi.org/10.1007/s10659-026-10238-9}{Journal article};
\href{https://arxiv.org/abs/2607.12572v3}{arXiv:2607.12572v3}.
\bibitem{BJ92} J. M. Ball and R. D. James, Proposed experimental tests of a theory of
fine microstructure and the two-well problem, \emph{Phil. Trans. R. Soc.
Lond. A} \textbf{338} (1992), 389--450.
\href{https://people.maths.ox.ac.uk/ball/Papers/Ball_James_92.pdf}{Author's copy}.
\bibitem{BJincomp} J. M. Ball and R. D. James, Incompatible sets of gradients and
metastability, \emph{Arch. Ration. Mech. Anal.} \textbf{218} (2015),
1363--1416. \href{https://arxiv.org/abs/1407.5929}{arXiv:1407.5929}.
\bibitem{CM} R. Cluckers and D. J. Miller, Stability under integration of sums of
products of real globally subanalytic functions and their logarithms,
\emph{Duke Math. J.} \textbf{156} (2011), 311--348.
\href{https://doi.org/10.1215/00127094-2010-213}{doi:10.1215/00127094-2010-213}.
\bibitem{matFe70Pd30} J. Cui, T. W. Shield and R. D. James, Phase transformation
and magnetic anisotropy of an iron--palladium ferromagnetic shape-memory
alloy, \emph{Acta Mater.} \textbf{52} (2004), 35--47.
\href{https://doi.org/10.1016/j.actamat.2003.08.024}{Publisher record}.
\bibitem{erokhin} S. Erokhin, D. Berkov and A. Michels, Micromagnetics of
ferromagnetic/antiferromagnetic nanocomposite materials. I. Towards a mesoscopic approach,
\emph{Phys. Rev. B} \textbf{108} (2023), 214425, Table II.
\href{https://doi.org/10.1103/PhysRevB.108.214425}{Publisher record}.
\bibitem{matBaTiO3} D. Fu, M. Itoh and S. Koshihara, Invariant lattice strain
and polarization in BaTiO$_3$--CaTiO$_3$ ferroelectric alloys,
\emph{J. Phys. Condens. Matter} \textbf{22} (2010), 052204.
\href{https://doi.org/10.1088/0953-8984/22/5/052204}{Publisher record}.
\bibitem{groeber} M. A. Groeber, B. K. Haley, M. D. Uchic, D. M. Dimiduk
and S. Ghosh, 3D reconstruction and characterization of polycrystalline
microstructures using a FIB--SEM system, \emph{Mater. Charact.}
\textbf{57} (2006), 259--273.
\href{https://doi.org/10.1016/j.matchar.2006.01.019}{Publisher record}.
\bibitem{software} M. A. Groeber and M. A. Jackson, DREAM.3D: A digital
representation environment for the analysis of microstructure in 3D,
\emph{Integr. Mater. Manuf. Innov.} \textbf{3} (2014), article 5.
\href{https://doi.org/10.1186/2193-9772-3-5}{Publisher record}.
\bibitem{karami} M. Karami, P. A. Carvalho, A. E. Gunn{\ae}s, O. M. L{\o}vvik
and X. Chen, Grain boundary compatibility and its impact on the reversibility
of superelastic micropillars, \emph{J. Mech. Phys. Solids} \textbf{205}
(2025), 106309. \href{https://doi.org/10.1016/j.jmps.2025.106309}{Publisher record}.
\bibitem{matTiNiCu} Y. Kimura, X. Xu, K. Niitsu, T. Omori and R. Kainuma,
Martensitic transformations and superelastic behavior at low temperatures
in Ti$_{50-x}$Ni$_{40+x}$Cu$_{10}$ shape memory alloys, \emph{Mater. Trans.} \textbf{57} (2016),
269--277. \href{https://doi.org/10.2320/matertrans.MB201504}{Publisher record}.
\bibitem{matMnNi} E. Kr\'en et al., Structures and phase transformations in the
Mn--Ni system near equiatomic concentration, \emph{J. Phys. Chem. Solids}
\textbf{29} (1968), 101--108.
\href{https://doi.org/10.1016/0022-3697(68)90259-X}{Publisher record}.
\bibitem{mtex} MTEX, Small IN100, measured EBSD reconstruction, file
\texttt{SmallIN100\_MeshStats.dream3d}. Source revision
\texttt{08457dad8dbf}. \href{https://github.com/mtex-toolbox/mtex/blob/08457dad8dbfd27d47072e7587e395e62951950a/data/EBSD/SmallIN100_MeshStats.dream3d}{Versioned dataset}.
\bibitem{oreilly} T. O'Reilly, K. Holsgrove, A. Gholinia, D. Woodruff,
A. Bell, J. Huber and M. Arredondo, Exploring domain continuity across
BaTiO$_3$ grain boundaries: Theory meets experiment, \emph{Acta Mater.}
\textbf{235} (2022), 118096.
\href{https://doi.org/10.1016/j.actamat.2022.118096}{Publisher record}.
\bibitem{matCuAlNi} K. Otsuka and K. Shimizu, Morphology and crystallography
of thermoelastic Cu--Al--Ni martensite analyzed by the phenomenological
theory, \emph{Trans. Jpn. Inst. Met.} \textbf{15} (1974), 103--108.
\href{https://doi.org/10.2320/matertrans1960.15.103}{Publisher record}.
\bibitem{matInTl} G. V. Raynor and J. Graham, The constitution of the
system indium + thallium + lead, with reference to structural transformations,
\emph{Trans. Faraday Soc.} \textbf{54} (1958), 161--173.
\href{https://doi.org/10.1039/TF9585400161}{Publisher record}.
\bibitem{RT} A. R\"uland and A. Tribuzio, On the scaling of the
cubic-to-tetragonal phase transformation with displacement boundary
conditions, \emph{J. Elasticity} \textbf{156} (2024), 837--875.
\href{https://doi.org/10.1007/s10659-024-10075-8}{Publisher record};
\href{https://arxiv.org/abs/2306.05740}{arXiv:2306.05740}.
\bibitem{matNb50Ru50} S. M. Shapiro, G. Xu, G. Gu, J. Gardner and
R. W. Fonda, Lattice dynamics of the high-temperature shape-memory alloy
Nb--Ru, \emph{Phys. Rev. B} \textbf{73} (2006), 214114.
\href{https://doi.org/10.1103/PhysRevB.73.214114}{Publisher record}.
\bibitem{matNi2MnGa} P. J. Webster, K. R. A. Ziebeck, S. L. Town and M. S. Peak,
Magnetic order and phase transformation in Ni$_2$MnGa, \emph{Phil. Mag. B}
\textbf{49} (1984), 295--310.
\href{https://doi.org/10.1080/13642817408246515}{Publisher record}.
\bibitem{Zhang} K. Zhang, Multiwell problems and restrictions on microstructure,
\emph{Proc. Centre Math. Appl. Austral. Nat. Univ.} \textbf{33} (1994), 259--271,
Theorem 2.2. \href{https://maths.anu.edu.au/files/CMAProcVol33-Zhang.pdf}{ANU archive}.
\end{thebibliography}
